\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
  colorlinks,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!75!black},
  pdftitle={Yangians, Kac polynomials and the BPS Lie algebra},
  pdfauthor={}
}

\newtheorem{theorem}{Theorem}[section]
\renewcommand{\thetheorem}{\ifnum\value{section}>0 \thesection.\fi\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\numberwithin{equation}{section}
\allowdisplaybreaks
\newcommand{\C}{\mathbb C}
\newcommand{\s}{\mathfrak s}
\newcommand{\n}{\mathfrak n}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Q}{\mathbb Q}
\begin{document}
\title[Yangians and Kac polynomials]{Yangians, Kac polynomials and the BPS Lie algebra}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}
\date{}
\begin{abstract}
We prove the Poincar\'e--Birkhoff--Witt (PBW) theorem for the Yangian of the derived algebra of a simply laced Kac--Moody algebra of finite rank. In the classical limit the multiplicity of a negative root in mode degree $k$ is the sum of the first $k+1$ coefficients of its Kac polynomial. The kernel of mode lowering on the negative half is isomorphic to the BPS Lie algebra of the tripled quiver. For arbitrary finite quivers, two bounds on the order of vanishing along cuts give the Kac and absolutely cuspidal polynomials. We classify the finitely presented current algebras of derived Kac--Moody algebras with symmetric Cartan matrix of finite size. For loopless quivers we present the nilpotent cohomological Hall algebra by divided differences and determine the center of the full Yangian for all arrow weights at $\hbar=1$. On cycles with weight sum zero in one direction, two commuting derivations lift all classical central generators. We also prove the PBW theorem for the centrally extended Yangian double at arbitrary charge.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

For a finite-dimensional simple Lie algebra the classical
limit of its Yangian is the enveloping algebra of the
polynomial current algebra. In simply laced affine type a
central extension already appears. What replaces the current
algebra in indefinite type?

For each root, the constant term of its Kac polynomial gives
the ordinary root multiplicity. We show that the coefficient
of $q^k$ for $k>0$ gives the increase in multiplicity from
mode degree $k-1$ to degree $k$. On the negative half we
realize all these coefficients in the kernel of a single
derivation.

We work over $\C$. Let $\Gamma$ be a finite simple graph with
vertex set $I$. We call the vertices \emph{colors} and write
$i\sim j$ for adjacency. The symmetric generalized Cartan
matrix $A$ has diagonal entries $2$, entries $-1$ for adjacent
vertices and zeros elsewhere. Let $\mathfrak g$ be the
corresponding Kac--Moody algebra and
$\mathfrak g'=[\mathfrak g,\mathfrak g]$ its derived algebra.

We use the Yangian $Y_\hbar$ of $\mathfrak g'$ in the
presentation of Guay, Regelskis and Wendlandt
\cite[Definitions~2.1 and~2.5]{GRW}. Its generators over
$\C[\hbar]$ are $x_{i,r}^\pm$ and $h_{i,r}$, with $i\in I$
and $r\ge0$. We call $r$ the \emph{mode degree} of the
generator. Filtering words by the sum of their mode degrees
gives a filtration on the specialization $Y_1$ at $\hbar=1$.
At $\hbar=0$ the relations become Lie relations. They present
a graded Lie algebra $\s$ with $Y_0=U(\s)$. Taking leading
terms gives a canonical surjection $U(\s)\to\gr Y_1$.

Guay, Regelskis and Wendlandt conjectured that this map is
injective \cite[discussion after Proposition~2.8]{GRW}. They
proved it in simply laced affine type by vertex representations
\cite[Theorems~6.9 and~6.10]{GRW}. Yang and Zhao gave an
independent proof in affine type using a shuffle algebra and
its double \cite[Theorem~A and Corollary~A]{YZ}. For finite
type see Levendorskii \cite{Lev} and the proof of Finkelberg
and Tsymbaliuk \cite[Theorems~B.2 and~B.3]{FT}.

\begin{theorem}\label{thm:pbw}
For every finite simple graph $\Gamma$ the canonical map
$U(\s)\longrightarrow\gr Y_1$ is an isomorphism.
The Yangian $Y_\hbar$ over $\C[\hbar]$ identifies with the Rees
algebra of $Y_1$ and is free over $\C[\hbar]$.
\end{theorem}

To describe $\s$, choose an orientation $Q$ of $\Gamma$.
For a nonzero dimension vector $d\in\Z_{\ge0}^I$, the
\emph{Kac polynomial} $A_{Q,d}(q)$ counts, at each prime
power $q$, the isomorphism classes of absolutely indecomposable
representations of $Q$ of dimension $d$ over the field $\F_q$
with $q$ elements \cite{Kac,Hua}.

Let $\s^-$ be the Lie subalgebra generated by the images
$F_{i,r}$ of the $x^-_{i,r}$ at $\hbar=0$. A word in these
generators has \emph{content} $d$ if it contains $d_i$ letters
of color $i$ for each $i$. Write $\s^-_{d,k}$ for the
component of content $d$ and mode degree $k$. Differentiating
translation of the spectral parameter gives the
\emph{mode-lowering derivation} $\partial$ of $\s^-$, with
$\partial F_{i,r}=rF_{i,r-1}$ for $r>0$ and
$\partial F_{i,0}=0$.

\begin{theorem}\label{thm:char}
For every nonzero content $d$ and $k\ge0$ the sequence
\[ 0\longrightarrow\ker\partial\cap\s^-_{d,k}\longrightarrow\s^-_{d,k}\xrightarrow{\ \partial\ }\s^-_{d,k-1}\longrightarrow0 \]
is exact, with $\s^-_{d,-1}=0$. The graded dimensions are
\[ \sum_{k\ge0}\dim\s^-_{d,k}\,q^k=\frac{A_{Q,d}(q)}{1-q},\qquad \sum_{k\ge0}\dim(\ker\partial\cap\s^-_{d,k})\,q^k=A_{Q,d}(q). \]
\end{theorem}

Thus $\dim\s^-_{d,k}$ is the sum of the first $k+1$
coefficients of $A_{Q,d}$ and stabilizes at $A_{Q,d}(1)$.
For example, take the complete graph on four vertices and
$d=(1,1,1,1)$. A representation is absolutely indecomposable
precisely when the edges with nonzero maps form a connected
spanning subgraph. There are $16,15,6,1$ such subgraphs with
$3,4,5,6$ edges, respectively. For a fixed subgraph with $b$
edges, normalizing the maps on a spanning tree to one leaves
$(q-1)^{b-3}$ isomorphism classes. Thus
$A_{Q,d}(q)=6+6q+3q^2+q^3$ and the successive multiplicities
are $6,12,15,16,16,\ldots$.

\subsection{Mode lowering and the BPS Lie algebra}

To describe the bracket on $\ker\partial$, let $Q$ be a
finite quiver with arrow set $Q_1$. We form the
\emph{tripled quiver} by adjoining a reverse arrow
$\alpha^*$ for each $\alpha\in Q_1$ and a loop $\omega_i$ at
each vertex. The \emph{canonical potential} is the cyclic class
of $(\sum_i\omega_i)\sum_{\alpha\in Q_1}[\alpha,\alpha^*]$
in the path algebra, where the brackets are commutators.
We use the \emph{BPS Lie algebra} of this quiver with potential,
with the bracket on BPS cohomology induced by the Hall
commutator \cite{DHS,JN}. The initials BPS stand for
Bogomol'nyi--Prasad--Sommerfield. We grade by dimension vector
and assign degree $k$ to cohomological degree $-2k$.

\begin{theorem}\label{thm:bpsintro}
For any orientation $Q$ of a finite simple graph,
$\ker(\partial:\s^-\to\s^-)$ is isomorphic to the BPS Lie
algebra of the tripled quiver with its canonical potential.
The isomorphism respects content and degree.
\end{theorem}

Theorem~\ref{thm:allmodes} extends Theorems~\ref{thm:char}
and~\ref{thm:bpsintro} to a Lie algebra of modes for any
finite quiver. At a vertex with loops we introduce one family
of modes for each positive integer. The isomorphism with the
BPS Lie algebra uses a choice of simple generators. The two
abelianizations admit a natural perfect pairing in each content
and degree (Corollary~\ref{cor:simcut}).

Kac polynomials also give the graded root multiplicities of
the Maulik--Okounkov Lie algebra by the work of Schiffmann
and Vasserot \cite[Corollary~1.2]{SVY}. Botta and Davison
identified this Lie algebra with the one constructed from
BPS cohomology \cite[Theorem~B]{BD}. In the nilpotent setting,
Hennecart and Jindal describe the Heisenberg action and the
associated graded Hall algebra \cite[\S\S5.1--5.3 and
Corollary~8.1]{HJ}. We recover the BPS Lie algebra directly from
the classical mode relations.

For loopless $Q$ the constant term of $A_{Q,d}$ is a root
multiplicity of $\mathfrak g$ \cite{KacRoot,Hausel}. For $Q$
with loops, the lowest nonzero coefficient is a root
multiplicity for a loopless quiver obtained by compression
\cite{FeiLow}. Recording a partition at each vertex with loops
expresses $A_{Q,d}$ as a sum of graded dimensions of polynomial
spaces on graphs \cite{Fei}. These spaces also distinguish
the simple generators from brackets.

Divide such a polynomial by the product of the differences of
variables along the edges. When we translate the variables
on one side of a nontrivial cut by $u$, the resulting fraction
is $O(u^{-1})$ at infinity. The coefficient of $u^{-1}$ is
dual to the bracket on $\ker\partial$. Thus the stronger bound
$O(u^{-2})$ at every cut selects the dual of the abelianization.
This gives a positive partition refinement of the
\emph{absolutely cuspidal polynomial} of Bozec and Schiffmann
\cite{BS}, whose coefficients count independent simple generators
by degree (Theorem~\ref{thm:cuspidal}). For a connected
graph $G$ with dimension one at each vertex,
the two bounds give the evaluations $T_G(1,q)$ and $T_G(0,q)$
of its Tutte polynomial (Corollary~\ref{cor:tutte}). For a
quiver with a loop, Example~\ref{ex:loopedleaf} compares the
contributions of the individual partitions to both polynomials.

\subsection{Current algebras}

We return to a finite simple graph $\Gamma$. For a commutative
unital $\C$-algebra $B$ the \emph{current algebra}
$\mathfrak g'\otimes_\C B$ has bracket
$[x\otimes a,y\otimes b]=[x,y]\otimes ab$. We write
$\mathfrak g'[t]$ when $B=\C[t]$. Sending a mode of index
$r$ to the corresponding Chevalley generator or simple coroot
times $t^r$ gives a surjection $\varphi:\s\to\mathfrak g'[t]$.
Let $K=\ker\varphi$ and write $[q^j]$ for the coefficient
of $q^j$.
In Corollary~\ref{cor:kernel} we prove
\[ \dim(K\cap\s^-_{d,k})=\sum_{j=1}^k[q^j]A_{Q,d}(q). \]

In simply laced affine type $K$ is central \cite[\S4]{GRW}.
For a connected diagram of indefinite type it meets the center
trivially. In this case the component of mode degree one
generates $K$ as an ideal, but no finite set suffices. Indeed,
this component is an infinite direct sum of irreducible
$\mathfrak g'$-modules. Each summand in the negative half has
a countably infinite basis that freely generates a Lie
subalgebra of $K$ (Proposition~\ref{prop:abel} and
Theorems~\ref{thm:ideal} and~\ref{thm:generate}). We prove
these assertions for loopless multigraphs and deduce the
following criterion.

\begin{samepage}
\begin{theorem}\label{thm:introfinite}
Let $\mathfrak g$ be a Kac--Moody algebra with a nonempty
symmetric generalized Cartan matrix of finite size.
Let $B$ be a nonzero commutative unital $\C$-algebra.
Then $\mathfrak g'\otimes_\C B$ is finitely presented if
and only if one of the following conditions holds.
\begin{enumerate}
\item $\mathfrak g$ is of finite type and $B$ is finitely
generated, has Krull dimension at most one and has
finite-dimensional nilradical.
\item Some component of $\mathfrak g$ has infinite type and
$B$ is a finite product of copies of $\C$.
\end{enumerate}
In particular $\mathfrak g'[t]$ is finitely presented if
and only if $\mathfrak g$ is of finite type.
\end{theorem}
\end{samepage}

In infinite type the obstruction already occurs over the dual
numbers $\C[t]/(t^2)$. The Lie algebra $\s$ itself is finitely
presented for every finite loopless multigraph. We prove these
assertions in Section~\ref{sec:finite}, where we also show
that finite presentation of $\mathfrak g'\otimes_\C B$ is
equivalent both to finite presentation of its enveloping
algebra and to the homological finiteness property
$\mathrm{FP}_2$.

\subsection{Arrow weights and the center}

For a finite loopless quiver $Q$ the nilpotent cohomological
Hall algebra occurs as the negative half of a Yangian
$\mathbf D_Q$ (Sections~\ref{sec:hall}--\ref{sec:hallfull}).
Parallel arrows are allowed. Each arrow $e$ has a parameter
$\varepsilon_e$, which we call its \emph{weight}. The reverse
arrow has weight $\hbar-\varepsilon_e$. On a simple graph
the choice $\varepsilon_e=\hbar/2$ gives $Y_\hbar$. Write
$D_\varepsilon$ for the specialization at $\hbar=1$ and
fixed complex weights. The associated graded algebra
$U(\s)$ is independent of the weights by
Theorem~\ref{thm:fullHall}. Its central elements need not
all lift to $D_\varepsilon$.

Consider a cycle of length $n\ge2$, with two parallel edges
when $n=2$. Let $\sigma$ be the sum of the weights around
the cycle in one direction, using reverse arrows where needed.
The sum in the other direction is $n-\sigma$. If
$\sigma\notin\{0,n\}$, the center is a polynomial algebra on
two Cartan elements of mode degrees zero and one. We call the
cycle \emph{exceptional} if the sum is zero in either direction.
In that case every classical central element lifts, so that
$\gr Z(D_\varepsilon)=Z(U(\s))$. There is one polynomial
generator in degree zero. In each positive mode degree there
is one for every integral multiple of the null root
$\delta=(1,\ldots,1)$ (Theorem~\ref{thm:cyclecenter}).

Give the positive and negative generators at vertex $i$
root degrees $\alpha_i$ and $-\alpha_i$, respectively, where
$\alpha_i$ is the $i$th simple root. Cartan generators have
root degree zero. We construct two commuting derivations of
root degrees $\pm\delta$, each lowering the mode filtration by
one. Each derivation is obtained by dividing an inner
derivation by $\sigma(\hbar-\sigma/n)$ over the parameter
ring. Since we divide before specializing, the derivations
are defined even where this factor vanishes
(Proposition~\ref{prop:cyclederiv}). They are inner after we
invert the factor and outer at the exceptional weights.
Applying them repeatedly to central Cartan elements gives all
the generators of nonzero root degree.

For a general loopless quiver the center is the tensor product
of the centers of the connected components. Thus it lies in
the Cartan subalgebra precisely when no component is an
exceptional cycle (Corollary~\ref{cor:weightedcycle}).
Proposition~\ref{prop:weightcenter} describes the Cartan
part for all weights.

\subsection{Proofs and further results}

In Sections~\ref{sec:pair}--\ref{sec:tri} we prove the PBW
and character theorems from the defining relations. We follow
\cite{AKS,Naoi,Fei} in realizing linear functionals as Laurent
coefficients taken in a prescribed order. Giving each letter
a distinct label allows us to prove that the pairing is perfect
by deletion and contraction. We then lift the functionals
to the Yangian using the shuffle factors of Muthiah and Weekes
\cite[\S5]{MW}. Their limit of quantized zastava algebras gives
the related plethystic exponent $qA_{Q,d}(q^{-1})/(1-q)$
\cite[Corollary~1.11]{MW}.

In Sections~\ref{sec:cuts}--\ref{sec:residue} we identify the
kernel of mode lowering. For the comparison with BPS cohomology
we use the generalized Kac--Moody presentation of Davison,
Hennecart and Schlegel Mejia \cite{DHS}. The description of the
kernel leads to the results on current algebras in
Sections~\ref{sec:comparison} and~\ref{sec:finite}. We return
to BPS cohomology in Section~\ref{sec:simultaneous}, where
simultaneous evaluation on all partitions gives an explicit
formula for the bracket.

For loopless quivers we compare two presentations of the
negative half. Divided differences present the nilpotent
cohomological Hall algebra over the entire equivariant
coefficient ring (Theorem~\ref{thm:integralHall}).
Section~\ref{sec:parallel} determines when the cubic relations
fail to present this half. Inside the full Yangian, the mixed
relations recover all divided differences from the Serre
relations, even at those parameters (Theorem~\ref{thm:mixedserre}).
The full Yangian is finitely presented over the parameter ring
(Corollary~\ref{cor:finiteD}). We also obtain the identification proposed
in \cite[Conjecture~II.6.5]{DPSSV} with the conventions
specified after Corollary~\ref{cor:hallmixed}.

Section~\ref{sec:center} computes the centers and the
centralizers of the standard Levi subalgebras. In
Section~\ref{sec:double} we allow all integer modes. For a
finite simple graph, the stable root multiplicity $A_{Q,d}(1)$
of Theorem~\ref{thm:char} then occurs in every mode degree
of the classical double. We prove the PBW theorem for the
central extension and show that the Yangian embeds in the
double at every charge (Theorem~\ref{thm:centraldouble}
and Corollary~\ref{cor:doubleembedding}).

Appendix~\ref{sec:stability} gives stabilization bounds for
the absolutely cuspidal polynomials as arrow multiplicities
grow.

\section{The Yangian and a pairing on graphs}\label{sec:pair}

To study the negative half of the Yangian, we give the letters
of a word distinct labels. At $\hbar=0$ a graph on the labels
encodes the quadratic relations. We pair words with rational
functions so that a commutator of two letters corresponds to
a residue along the diagonal of their variables.

\subsection{Defining relations}

Let $c_{ij}=A_{ij}/2$ and let $\delta_{ij}$ denote the Kronecker
delta. We write $[a,b]=ab-ba$, $\ad a=[a,-]$ and
$\{a,b\}=ab+ba$. Following \cite[Definition~2.1]{GRW}, we
define $Y_\hbar$ over $\C[\hbar]$ by generators
$x_{i,r}^\pm,h_{i,r}$ and the relations below. The colors
$i,j$ range over $I$ and the indices $r,s,t$ over the
nonnegative integers. We first impose
\begin{align*}
 [h_{i,r},h_{j,s}]&=0,&[h_{i,0},x_{j,s}^\pm]&=\pm A_{ij}x_{j,s}^\pm,\\
 [x_{i,r}^+,x_{j,s}^-]&=\delta_{ij}h_{i,r+s}.
\end{align*}
We also impose the two difference relations
\begin{align*}
 [h_{i,r+1},x_{j,s}^\pm]-[h_{i,r},x_{j,s+1}^\pm]
   &=\pm\hbar c_{ij}\{h_{i,r},x_{j,s}^\pm\},\\
 [x_{i,r+1}^\pm,x_{j,s}^\pm]-[x_{i,r}^\pm,x_{j,s+1}^\pm]
   &=\pm\hbar c_{ij}\{x_{i,r}^\pm,x_{j,s}^\pm\}.
\end{align*}
For distinct nonadjacent colors $i,j$ we require
$[x_{i,r}^\pm,x_{j,s}^\pm]=0$. For $i\sim j$ we impose
the \emph{Serre relation}
\begin{equation}\label{eq:Serre}
 [x_{i,r}^\pm,[x_{i,s}^\pm,x_{j,t}^\pm]]
 +[x_{i,s}^\pm,[x_{i,r}^\pm,x_{j,t}^\pm]]=0.
\end{equation}
The mode degree of a generator with index $r$ is $r$. Giving
$\hbar$ degree one makes these relations homogeneous. Specializing
$\hbar$ to one gives the filtered algebra $Y_1$.

At $\hbar=0$ these relations present $U(\s)$
\cite[Definition~2.5 and Proposition~2.6]{GRW}. Indeed, the
first difference relation gives
$[h_{i,r},x_{j,s}^\pm]=\pm A_{ij}x_{j,r+s}^\pm$. The second,
which we call the \emph{shift relation}, makes a bracket of
two generators of the same sign depend, for fixed colors,
only on the sum of their indices. For equal colors the bracket
therefore vanishes by skew symmetry. The two outer adjoint
operators in \eqref{eq:Serre} commute, so the shift relation
allows us to transfer both indices to the innermost generator.
Thus \eqref{eq:Serre} reduces to the relation with $r=s=0$
and $t$ replaced by $r+s+t$.

We will use the \emph{shift automorphisms} of $Y_\hbar$
\cite[\S2.2, (2.15)]{Wen}. For $c\in\C$ they act on each
family $X_r=x_{i,r}^\pm$ or $h_{i,r}$ by
\[ \sigma_c(X_r)=\sum_{j=0}^r\binom rj c^{r-j}X_j. \]
Differentiating at $c=0$ gives the locally nilpotent derivation
$\partial X_r=rX_{r-1}$, with $\partial X_0=0$. Both the shifts
and their derivative preserve the relations of each half and
specialize at $\hbar=0,1$.

We first treat the negative generators on their own. Let $\n$
be the Lie algebra presented by the negative relations at
$\hbar=0$, and $\Y^-$ the associative algebra presented by
the negative relations at $\hbar=1$. We use $F_{i,r}$ also
for the abstract generators of $\n$. Taking leading terms gives
a surjection $U(\n)\to\gr\Y^-$, which we prove to be injective
in Section~\ref{sec:half}. Section~\ref{sec:tri} establishes
the embeddings of both halves in the full algebra.

\subsection{Ordered moments}

Let $G$ be a loopless multigraph on a set $V$ of $n$ labels,
and write $m_{ab}$ for the number of edges joining $a$ and $b$.
Give each variable $t_a$ degree one. We define $V_G$ as the
graded $\C[t_a:a\in V]$-module generated in degree zero by
the linear orders $\sigma$ of $V$. Whenever $\sigma'$ is
obtained from $\sigma$ by exchanging consecutive labels $a,b$,
we impose the relation
\[ (t_a-t_b)^{m_{ab}}(\sigma-\sigma')=0. \]

Let $\cL_G$ be the space of rational functions in the variables
$x_a$, $a\in V$, with poles only at $x_a=0$ and $x_a=x_b$.
We allow poles of arbitrary order at zero and of order at
most $m_{ab}$ at $x_a=x_b$. We require the following
\emph{translation bound}. For each nonempty subset of $V$,
adding $u$ to all variables in the subset gives a function
that is $O(u^{-1})$ at infinity for generic values of the
original variables. If $f$ is homogeneous of ordinary degree
$\deg f$ under simultaneous dilation, its degree in $\cL_G$
is $-n-\deg f$.

For $r\in\Z_{\ge0}^V$ write $t^r=\prod_a t_a^{r_a}$.
The \emph{moment} of $f$ at $t^r\sigma$ is the coefficient
of $\prod_a x_a^{-r_a-1}$ in the Laurent expansion for
$|x_{\sigma(1)}|\gg\cdots\gg|x_{\sigma(n)}|$.
Equivalently, we integrate $f\prod_a x_a^{r_a}$ on nested
positively oriented circles centered at zero and divide by
$(2\pi\mathrm i)^n$. A homogeneous $f$ can have a nonzero
moment only if $\sum_a r_a=-n-\deg f$. For $V=\varnothing$
we take the unique empty order and pair constants by
multiplication.

We shall also need an explicit spanning set. Adjoin to $G$ a
vertex $0$ with coordinate $x_0=0$ and allow arbitrarily many
edges from $0$ to each label. By a \emph{reciprocal product}
we mean a product of $(x_a-x_b)^{-1}$ over the edges of a finite
connected spanning subgraph of this enlarged graph. Choose either
orientation for each factor. Every such product lies in $\cL_G$,
since a nonempty set of labels has at least one edge to its
complement, which contains $0$.

\begin{lemma}\label{lem:perfect}
The reciprocal products span $\cL_G$. In each degree the
moments give a perfect pairing of $\cL_G$ with $V_G$.
\end{lemma}
\begin{proof}
Multiplication by $(x_a-x_b)^{m_{ab}}$ removes the pole
between $x_a$ and $x_b$. We may then interchange adjacent
circles, so the pairing is well defined.

We prove both assertions by induction on the number of edges.
If $G$ is edgeless, all orders agree in $V_G$. The translation
bound in each variable forces every exponent in the Laurent
polynomial $f$ to be negative. Thus the reciprocal products
$\prod_a x_a^{-r_a-1}$ form the basis dual to the monomials
$t^r$.

Choose $a,b$ with $c=m_{ab}>0$. Let $G'$ be obtained by deleting
one copy of $ab$ and $G''$ by contracting $a,b$ to a label $p$,
discarding loops and adding multiplicities. With the convention
$M\langle s\rangle[k]=M[k-s]$ for grading shifts, we have an
exact sequence
\[ 0\longrightarrow\cL_{G'}\longrightarrow\cL_G \xrightarrow{\ \pi\ }\cL_{G''}\langle c-1\rangle\longrightarrow0,\qquad \pi f=\left.(x_a-x_b)^cf\right|_{x_a=x_b=x_p}. \]
To test a translation on $G''$ we move $a,b$ together or
leave both fixed. Clearing their mutual pole and specializing
preserves the bound, since every other denominator has nonzero
leading coefficient at a generic point of the diagonal.
The kernel is $\cL_{G'}$ by the pole bound. Each reciprocal
product for $G''$ lifts by distributing the edges incident to
$p$ among their preimages at $a,b$ and inserting all $c$ copies
of $ab$. By induction for $G''$ this proves surjectivity. By
induction for $G'$ the lifts together with reciprocal products
for $G'$ span $\cL_G$.

On orders we have a right exact sequence
\[ V_{G''}\langle c-1\rangle\xrightarrow{\ \iota\ } V_G\longrightarrow V_{G'}\longrightarrow0. \]
On a generator the map $\iota$ replaces the letter $p$ by
$(t_a-t_b)^{c-1}(ab-ba)$, where $ab$ and $ba$ denote the
two orders of the new letters. We let $t_p$ act by either
$t_a$ or $t_b$, since their difference annihilates this
expression. To check the relation exchanging $p$ and $j$,
we represent $(t_p-t_j)^{m_{aj}+m_{bj}}$ on the image by
$(t_a-t_j)^{m_{aj}}(t_b-t_j)^{m_{bj}}$. These factors allow
us to move $j$ past both $a$ and $b$ in either order.
The image of $\iota$ is the submodule of $V_G$ generated
by the additional relations that define $V_{G'}$.

The two sequences are adjoint. Subtracting the two moments
in $\iota$ takes the residue at $x_a=x_b$ in the variable
$x_a$ after multiplication by $(x_a-x_b)^{c-1}$. This gives
$\pi$ with the two indices added at $p$. Since $\pi$ is
surjective and the pairing for $G''$ is perfect, $\iota$ is
injective. The pairings at both ends of the resulting short
exact sequences are perfect by induction, so the middle
pairing is perfect.
\end{proof}

\subsection{Colors and the Serre relations}

Fix a content $d$ and take $d_i$ labels of color $i$ for
each $i$, so $n=\sum_i d_i$. Write $i_a$ for the color of
$a$ and join two labels by a single edge precisely when
their colors are adjacent in $\Gamma$. In the coinvariants
of $V_G$ under permutations within each color, $t^r\sigma$
corresponds to the word with letters $F_{i_a,r_a}$ in order
$\sigma$. The relations in $V_G$ impose commutativity for
equal or nonadjacent colors and the shift relation for
adjacent colors. Thus the coinvariants describe the component
of content $d$ before we impose the Serre relations.
By Lemma~\ref{lem:perfect} their graded dual is the space of
invariants in $\cL_G$.

Suppose $x,x'$ have color $i$ and $y$ has neighboring color $j$.
Insert $[F_{i,r},[F_{i,s},F_{j,t}]]$ anywhere in a word.
Taking residues first at $x'=y$ and then at $x=y$ gives the
moment of $\left.(x-y)(x'-y)f\right|_{x=x'=y}$ with index
$r+s+t$ at the merged variable. There is no pole at $x=x'$.
Since the two outer adjoint operators commute,
\eqref{eq:Serre} at $\hbar=0$ gives twice this moment.
The specialization belongs to the space for the contracted
graph by the proof of Lemma~\ref{lem:perfect}. Every index
and position of the merged variable occurs, so the same
lemma shows that a functional annihilates the Serre ideal
if and only if all these specializations vanish.

Fix a total order on $I$ and write
$D=\prod_{i_a<i_b,\,i_a\sim i_b}(x_a-x_b)$.
For $f$ of degree $k$ in $\cL_G$, the reciprocal products
of that degree have exactly $n+k$ factors. We can therefore
clear the poles at zero by multiplying by $\prod_a x_a^m$
with $m=n+k$. It follows that the graded dual of $U(\n)$
in content $d$ and mode degree $k$ consists of the moments
of fractions
\begin{equation}\label{eq:rational}
 f=\frac{P}{D\prod_a x_a^m},\qquad \deg f=-n-k,
\end{equation}
satisfying the translation bound. Here $P$ is a polynomial
symmetric within each color and vanishing whenever two
variables of one color and one of an adjacent color coincide.
We call this vanishing the \emph{classical wheel condition}.

\section{Lifting the moment functionals}\label{sec:half}

We now lift the moment functionals from $U(\n)$ to $\Y^-$.
To impose the Serre relations we deform the numerator in
\eqref{eq:rational} so that it vanishes on two translates
of each triple diagonal. Only the leading term of the
deformed fraction needs to satisfy the translation bound.

\subsection{The shifted wheel condition}

The following \emph{shifted wheel condition} appears in
Tsymbaliuk's shuffle realization of the Yangian in type $A$
\cite[\S6.2, (6.9)--(6.10)]{Tsy}. We show that every classical
numerator admits a lift satisfying this condition.

\begin{lemma}\label{lem:wheel}
Let $P$ be a homogeneous polynomial, symmetric within colors,
that satisfies the classical wheel condition. There is a
polynomial $\widehat P$, symmetric within colors, with highest
homogeneous part $P$, such that
\[ \widehat P\big|_{x=y+1/2,\ x'=y-1/2}=0 \]
whenever $x,x'$ have the same color and $y$ has an adjacent color.
\end{lemma}

\begin{proof}
We first verify that the classical wheel condition is
equivalent to the divisibilities of \cite[(1.6)--(1.7)]{Fei}.
Take two groups of variables of adjacent colors, of sizes
$a\ge b$, and denote their common values after specialization
by $X,Y$, respectively. For each variable $y$ of the second
group, expand $P$ in the $a$ differences $x_i-y$ of the first
group. Every monomial involves at least $a-1$ of these differences,
since setting any two to zero makes $P$ vanish. After we set
all $x_i=X$, the factors $(X-y)^{a-1}$ for distinct $y$ are
pairwise coprime. Setting all $y=Y$ now gives the factor
$(X-Y)^{ab-b}$. For simultaneous specializations the factors
from distinct pairs of groups are also pairwise coprime,
so their product divides the specialization. Conversely,
the case $a=2$, $b=1$ gives the classical wheel condition.

We use the construction in the proof of
\cite[Proposition~2.2]{Fei} for a graph without loops.
Arrange the variables of each color in a Young diagram,
one per box. Number the columns of each diagram from left
to right, starting at one, and let $c(x)$ be the column
number of $x$. Take the squared Vandermonde in the variables
of each column of each diagram. For each pair $x,y$ of
adjacent colors with $c(x)<c(y)$ include the factor $x-y$.
Multiply the resulting product by a homogeneous polynomial
symmetric in the variables of each column of each diagram,
then symmetrize within colors.

These symmetrizations of degree $\deg P$ span the space
of possible $P$. Indeed, group the variables of each color
according to a partition and identify the variables in each
group. Order the tuples of partitions by a linear extension
of dominance, with larger tuples first. The cited construction
lifts each successive evaluation by symmetrizations vanishing
under all earlier evaluations. Subtracting these lifts in
order leaves zero, since the last evaluation, with all
groups singletons, is the identity.

We deform each product using the shuffle factors of
\cite[(5.2)--(5.3)]{MW}, with arrow parameters zero.
Introduce a variable $h$ of degree one. In the squared
Vandermondes replace each $(x-x')^2$ by $(x-x')^2-h^2$.
For $c(x)<c(y)$ use the factors
\[ \frac{x-y-h}{x-y}\quad\text{for equal colors},\qquad x-y+\frac h2\quad\text{for adjacent colors}. \]
We absorb any fixed signs in the polynomial multiplier.
Symmetrization again gives a polynomial. Indeed, multiplying
the symmetrized expression by the product of the Vandermondes
within colors clears the denominators. The resulting polynomial
is alternating within each color, hence divisible by that
product.

Now set $x=y+h/2$ and $x'=y-h/2$ for the three variables
in the statement, with $h$ and the remaining variables generic.
If $c(y)<c(x)$, the factor $y-x+h/2$ vanishes. If
$c(x')<c(y)$, the factor $x'-y+h/2$ vanishes. We can thus
assume $c(x)\le c(y)\le c(x')$. If $c(x)=c(x')$, the
deformed square vanishes. Otherwise the factor
$(x-x'-h)/(x-x')$ vanishes.
Thus the symmetrized sum vanishes under this specialization
for all $h$. At $h=0$ we recover $P$ before specialization.
Homogeneity in all variables, including $h$, gives the
desired leading term at $h=1$.
\end{proof}

\subsection{Ordered expansions and the Serre relation}

We use ordered expansions as in Enriquez's pairing for
quantum current algebras \cite[\S1.2, (11)]{Enr}.
For a word of content $d$ with labeled order $\sigma$,
write $a\prec b$ if $a$ precedes $b$. Given $f$ as in
\eqref{eq:rational} and a lift $\widehat P$ as in
Lemma~\ref{lem:wheel}, define
\begin{equation}\label{eq:moment}
 \widehat f_\sigma=
 \frac{\widehat P}{D\prod_a x_a^m}
 \prod_{a\prec b}
 \frac{x_a-x_b}{x_a-x_b+c_{i_ai_b}} .
\end{equation}
We take the same Laurent coefficient as in Section~\ref{sec:pair},
now on nested circles with innermost radius greater than two
and each successive radius more than twice the preceding one.
Symmetry within colors makes the moment independent of the
labeling. We extend the functional by zero to all other contents.

\begin{proposition}\label{prop:lift}
The moments of $\widehat f_\sigma$ define a linear functional
on $\Y^-$. If $f$ has degree $k$ in $\cL_G$, the functional
vanishes on words of mode degree less than $k$ and agrees with
the original moment functional on words of mode degree $k$.
\end{proposition}

\begin{proof}
Under simultaneous dilation, the expansion of
\eqref{eq:moment} starts with $f$ and continues in strictly lower
total degrees. A word of mode degree $l$ tests total degree $-n-l$.
This proves the filtration assertion once the defining relations
have been checked.

For consecutive variables $x,y$ of colors $i,j$, the
negative quadratic relation compares the order $x,y$ after
multiplication by $x-y+c_{ij}$ with the order $y,x$ after
multiplication by $x-y-c_{ij}$. Both products give the same
function with no pole between $x$ and $y$. Each other
circle lies either outside or inside both of these circles,
so we can exchange the radii of $x$ and $y$ without crossing
a pole. For distinct nonadjacent colors the exchange requires
no multiplier.

It remains to check \eqref{eq:Serre} in every surrounding word.
Take consecutive variables $x_1,x_2$ of color $i$ and $y$ of
color $j\sim i$ in the six orders of the bracket. Set
$a=\tfrac12$, $p_b=x_b-y$ for $b=1,2$ and $\Delta=p_1-p_2$.
Write $A_b^\epsilon$ for the expansion of $1/(p_b-\epsilon a)$,
with $x_b$ outside $y$ for $\epsilon=+1$ and inside $y$ for
$\epsilon=-1$. Let $C_{12}$ be the expansion of
$\Delta/(\Delta+2a)$ with $x_1$ outside $x_2$, and define
$C_{21}$ by interchanging the labels. Collecting the three
pair factors for these letters gives the sum
\[
 \begin{aligned}
 \cS&=C_{12}L_{12}+C_{21}L_{21},\\
 L_{12}&=A_1^+A_2^+-2A_1^+A_2^-+A_1^-A_2^-.
 \end{aligned}
\]
Here $L_{21}$ is obtained by the same interchange. For instance,
in the order $x_1,y,x_2$ the two factors in $D$ involving $y$
and the $x_b$ cancel the corresponding numerators in
\eqref{eq:moment}, leaving $A_1^+A_2^-$.

For either sign $\epsilon$, the identity
$(p_b-\epsilon a)A_b^\epsilon=1$ gives
\begin{align*}
 (p_1+\epsilon a)(p_2+\epsilon a)L_{12}
 &=2a(A_2^\epsilon-A_1^\epsilon+2aA_1^\epsilon A_2^\epsilon)\\
 &=2a(\Delta+2a)A_1^\epsilon A_2^\epsilon.
\end{align*}
Since $(\Delta+2a)C_{12}=\Delta$, the result after multiplying
by $C_{12}$ changes sign on interchanging the labels. Thus both
symmetric multipliers annihilate $\cS$.

They generate the ideal $(p_1+p_2,p_1^2-a^2)$. Indeed their
difference is $2a(p_1+p_2)$ and both reduce to $a^2-p_1^2$
at $p_2=-p_1$. By Lemma~\ref{lem:wheel} the specialization
of $\widehat P$ at $p_2=-p_1$ vanishes at $p_1=\pm a$. Hence
$\widehat P$ belongs to this ideal and $\widehat P\cS=0$.

Since the three letters are consecutive, every factor
involving an outside variable has the same Laurent expansion
in all six orders. The geometric series converge absolutely
and uniformly on the chosen circles in each order. We can
therefore integrate term by term and group the six contributions
for each common Laurent monomial. Each group vanishes by the
coefficient identity $\widehat P\cS=0$.
\end{proof}

By Lemma~\ref{lem:perfect} and Proposition~\ref{prop:lift},
every functional on a fixed bidegree of $U(\n)$ factors
through the corresponding component of $\gr\Y^-$. Hence
$U(\n)\to\gr\Y^-$ is injective. The same conclusion holds
for the positive half, since the map sending each generator
of index $r$ to $(-1)^r$ times the corresponding generator
of the opposite sign interchanges the two presentations.

\section{The PBW theorem and graded multiplicities}\label{sec:tri}

\subsection{Triangular decomposition}

At $\hbar=1$ write $e_{i,r}=x^+_{i,r}$ and $f_{i,r}=x^-_{i,r}$.
Let $\Y^+$ be the algebra presented by the positive relations
and $\mathcal H$ the polynomial algebra on the $h_{i,r}$.
As Guay, Nakajima and Wendlandt suggest in \cite[\S5]{GNW},
we adapt Hernandez's proof for quantum affinizations
\cite[\S3.3]{Her}. We first order words using only the
mixed and Cartan relations. We then show that quotienting
by the relations in either half affects only the corresponding
factor of the ordered tensor product.

\begin{proposition}\label{prop:tri}
With the tensor product filtration on the left, multiplication
induces a filtered vector space isomorphism
\[ \Y^-\otimes\mathcal H\otimes\Y^+\ \longrightarrow\ Y_1. \]
\end{proposition}
\begin{proof}
Let $\mathcal A$ be the algebra obtained by omitting the
relations involving only positive or only negative generators.
Write $\mathcal T^\pm$ for the free associative algebras on
the respective sets of root generators. For an occurrence
$X=x_{j,s}^\pm$ in a word let $S_X$ raise its index by one
and leave the other letters unchanged. In terms of the
\emph{Cartan current} $H_i(z)=1+\sum_{r\ge0}h_{i,r}z^{-r-1}$,
the mixed Cartan relations read
\begin{equation}\label{eq:exchange}
 H_i(z)X=\frac{z-S_X\pm c_{ij}}{z-S_X\mp c_{ij}}\,XH_i(z).
\end{equation}
Indeed, clearing the denominator gives the relation with $h_{i,0}$
in the constant term and the other relations in successive powers
of $z^{-1}$. In the expansion at infinity each coefficient involves only
finitely many shifts.

We order the negative letters before the Cartan letters and
the Cartan letters before the positive ones. Fix a total order
on the Cartan letters. To order a word, use \eqref{eq:exchange}
and its inverse, together with
$e_{i,r}f_{j,s}=f_{j,s}e_{i,r}+\delta_{ij}h_{i,r+s}$.
Each reduction, in any surrounding word, decreases the
lexicographically ordered triple consisting of the length,
the number of inversions among the three classes of letters,
and the number of inversions within the Cartan letters. Hence
the partial order generated by reductions in all contexts
is compatible with concatenation and satisfies the descending
chain condition.

Overlaps involving at least two Cartan letters resolve because
these letters commute and the scalar series in a shift commute.
In an overlap $e_{i,r}H_j(z)f_{k,s}$ the terms in which both
root letters survive agree, since their shifts act independently.
A commutator term occurs only for $i=k$. The factor for moving
$e_{i,r}$ to the right is then the same function of its shift as
the factor for moving $f_{i,s}$ to the left. Either shift increases
$r+s$ in $h_{i,r+s}$ by one. These terms agree as well.
Bergman's diamond lemma \cite[Theorem~1.2]{Bergman} now gives
$\mathcal A=\mathcal T^-\otimes\mathcal H\otimes\mathcal T^+$
as vector spaces.

Let $I^\pm\subset\mathcal T^\pm$ be the ideals generated by
the relations within each half. By \cite[Lemma~3.5]{Her}
it suffices to prove
\[ \mathcal A I^-\subseteq I^-\mathcal A,\qquad I^+\mathcal A\subseteq\mathcal A I^+. \]
Indeed, these inclusions make $I^-\mathcal A+\mathcal A I^+$
a two-sided ideal. Under the ordering isomorphism its summands
are $I^-\otimes\mathcal H\otimes\mathcal T^+$ and
$\mathcal T^-\otimes\mathcal H\otimes I^+$. Quotienting
therefore replaces each $\mathcal T^\pm$ by
$\mathcal T^\pm/I^\pm$. This argument works over any
commutative coefficient ring.

Label the occurrences in a negative relation, including those
of the same color and index. Moving a Cartan current to the
right multiplies every term by the same product of series in
the labeled shifts. Each coefficient is thus a sum of relations
with shifted indices, also for the symmetrized Serre relation.
This proves $\mathcal H I^-\subseteq I^-\mathcal H$.

It remains to commute a positive letter past a negative relation.
For $F=f_{i,r}$ and $G=f_{j,s}$ the quadratic relation reads
\begin{equation}\label{eq:Fquad}
 (S_F-S_G)[F,G]+c_{ij}\{F,G\}=0.
\end{equation}
Commuting $e_{k,t}$ through the left side replaces each
letter of color $k$ in turn by a Cartan letter with the
indices added. For $k=i$ the contribution from $F$ is
\[ [h_{i,r+t+1},G]-[h_{i,r+t},f_{j,s+1}]+c_{ij}\{h_{i,r+t},G\}=0 \]
by the mixed Cartan relation. The contribution from $G$
vanishes by the same calculation with $F,G$ interchanged.
For the commutativity relation at distinct nonadjacent
colors, we use $[h_{i,r+t},G]=0$, which follows from the
Cartan relations since $c_{ij}=0$.

For the Serre relation let $i\sim j$, let $F,F'$ be two
negative letters of color $i$, and let $G$ have color $j$.
For a positive letter of color $j$, the commutator with
the Serre relation is a coefficient of
$[F,[F',H_j(z)]]+[F',[F,H_j(z)]]$. Write $p=z-S_F$
and $v=z-S_{F'}$. Moving $H_j(z)$ to the right by
\eqref{eq:exchange} gives
\[ \frac{(v-p)[F,F']+\{F,F'\}}{(p-\tfrac12)(v-\tfrac12)} H_j(z). \]
The numerator is the left side of \eqref{eq:Fquad} for
equal colors. Here and below we expand fractions in the
shifts at infinity and let the shifts act on the labeled
letters in the numerator.

For a positive letter of color $i$, replacing $F'$ by a
Cartan letter gives a coefficient of
$[H_i(z),[F,G]]+[F,[H_i(z),G]]$. The other contribution
is obtained by interchanging $F$ and $F'$.
With $p=z-S_F$, $v=z-S_G$, the two factors from
\eqref{eq:exchange} are $(p-1)/(p+1)$ and
$(v+\tfrac12)/(v-\tfrac12)$. We get
\[ \frac{-2\big((v-p)[F,G]-\tfrac12\{F,G\}\big)} {(p+1)(v-\tfrac12)}H_i(z), \]
which belongs coefficientwise to $I^-\mathcal H$ by
\eqref{eq:Fquad}. All other colors commute with every letter
in the relation.

It follows that $[e_{i,r},I^-]\subseteq I^-\mathcal H$.
Indeed, for a product $uRv$ of negative words $u,v$ and a
defining relation $R$, both $[e_{i,r},u]$ and $[e_{i,r},v]$
lie in $\mathcal T^-\mathcal H$. Expanding by the Leibniz
rule and using $\mathcal H I^-\subseteq I^-\mathcal H$
gives the claim. This proves the first ideal inclusion.
The anti-involution fixing $h_{i,r}$ and interchanging
$e_{i,r}$ and $f_{i,r}$ gives the second. All reductions
preserve or lower the total mode degree, so multiplication
and its inverse respect the filtration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pbw}]
Let $\n^+$ be the positive analogue of $\n$. The relations at
zero allow us to order words, giving a surjection
$U(\n)\otimes\mathcal H\otimes U(\n^+)\longrightarrow U(\s)$.
By Section~\ref{sec:half} and Proposition~\ref{prop:tri},
the composite with $U(\s)\to\gr Y_1$ is an isomorphism.
Thus both maps are isomorphisms. In particular the abstract
Lie algebra $\n$ identifies with $\s^-$.

For the assertion over $\C[\hbar]$, write $F_kY_1$ for the
span of words of mode degree at most $k$. Map $Y_\hbar$ to
the Rees algebra $\bigoplus_{k\ge0}\hbar^k F_kY_1$ by
multiplying each generator of index $r$ by $\hbar^r$.
The map is onto and induces the isomorphism just proved
modulo $\hbar$. Each homogeneous element of the kernel is
therefore divisible by $\hbar$, and the quotient lies in
the kernel because the Rees algebra has no $\hbar$-torsion.
Induction on degree proves injectivity. A basis of $Y_1$
adapted to the filtration gives a free $\C[\hbar]$-basis
of the Rees algebra after each basis vector of filtration
degree $k$ is multiplied by $\hbar^k$.
\end{proof}

Theorem~\ref{thm:pbw} and Proposition~\ref{prop:tri} also
supply the PBW property used in the straightening argument
of Gautam and Toledano Laredo \cite[\S1.6]{GTL}. Their
construction of a homomorphism from the quantum affinization
to the completed Yangian requires $A_{ij}A_{ji}\le3$ for
$i\ne j$, which holds here. To include a complement to the
span of the simple coroots in the Cartan subalgebra, one
uses the semidirect product of \cite[Proposition~3.2]{Wen}.

\subsection{The character of the negative half}

Write $|d|=\sum_i d_i$ and use a tuple $X=(X_i)_{i\in I}$
of commuting variables to record content by $X^d=\prod_i X_i^{d_i}$.
We let $q$ record mode degree. For a partition $\lambda$
write $|\lambda|$ for its size and $m_l(\lambda)$ for the
multiplicity of the part $l\ge1$. For partitions $\lambda,\mu$,
an integer $l\ge0$ and a formal variable $t$ we use the notation
\[ (\lambda,\mu)_0=\sum_{a,b\ge1}m_a(\lambda)m_b(\mu)\min(a,b), \qquad (t;t)_l=\prod_{j=1}^l(1-t^j). \]
For a tuple of partitions $\pi=(\pi_i)_{i\in I}$ write
$|\pi|=(|\pi_i|)_i$. The \emph{unframed Hua series} of the
graph with edge set $E(\Gamma)$ is
\[ Z(X;q)=\sum_\pi X^{|\pi|} \frac{q^{-\sum_i(\pi_i,\pi_i)_0+ \sum_{\{i,j\}\in E(\Gamma)}(\pi_i,\pi_j)_0}} {\prod_{i\in I,\,l\ge1}(q^{-1};q^{-1})_{m_l(\pi_i)}}. \]

\begin{proposition}\label{prop:series}
The Hilbert series of $U(\s^-)$, graded by content and by mode
degree, is $Z(X;q)^{-1}$.
\end{proposition}
\begin{proof}
Fix $d$ and bound the pole order at each $x_a=0$ in
\eqref{eq:rational} by a common integer $m\ge1$.
In the framed formula \cite[Proposition~5.1]{Fei}, take at
each vertex the partition $(N^m)$ with $m$ parts of size $N$,
where $N\ge1$ and $N\ge d_i$ for all $i$. The framing vertex
has $m$ edges to each label. We set its coordinate to zero
and divide the numerator by the product of the edge differences,
choosing signs to obtain $D\prod_a x_a^m$ in the denominator.
Conversely, we recover the translation-invariant numerator by
subtracting the framing coordinate from every label variable.

The cut criterion \cite[Lemma~1.1]{Fei} imposes exactly our
translation bound. Indeed, simultaneous translation allows
us to test each cut on the side away from the framing vertex.
For a group of $b$ variables of one color, the framing
requires vanishing to order $m\max(b-N,0)$ at zero.
This order is zero since $b\le N$. The other diagonal
conditions give the classical wheel condition by the proof
of Lemma~\ref{lem:wheel}. If the framed graph has $M$ edges,
a numerator of degree $j$ contributes in mode degree
$M-|d|-j$, in agreement with the framed formula.

For $|\pi_i|\le d_i$ we have $((N^m),\pi_i)_0=m|\pi_i|$.
Consequently the Hilbert series in content $d$ with this
pole bound is
\[ [X^d]\frac{Z(q^m X;q)}{Z(X;q)},\qquad q^m X=(q^m X_i)_{i\in I}. \]
In mode degree $k$ the bound is automatic for $m\ge |d|+k$
by Lemma~\ref{lem:perfect}. Expand the coefficients of the
ratio at $q=0$. Only finitely many contents $e\le d$ from
the numerator contribute. For $e\ne0$ the factor $q^{m|e|}$
shifts every exponent to infinity as $m$ increases. Thus
the coefficientwise limit is $[X^d]Z(X;q)^{-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:char}]
For a formal series $B$ in $X$ with coefficients in
$\Q((q))$ and zero constant term in $X$, define the
\emph{plethystic exponential} by
$\Exp(B)=\exp(\sum_{r\ge1}B(X^r;q^r)/r)$, where $X^r=(X_i^r)_i$.
In Hua's product formula \cite[Theorem~4.9]{Hua}, the exponent
of $1-q^{i+j}X^d$ indexed by $i,j\ge0$ is the coefficient of
$q^j$ in $A_{Q,d}(q)$. Taking the reciprocal and summing over
$i$ gives
\[ Z(X;q)^{-1}=\Exp\left(\sum_{d\ne0}\frac{A_{Q,d}(q)}{1-q}X^d\right). \]
By the ordinary Poincar\'e--Birkhoff--Witt theorem the series of
$U(\s^-)$ is the plethystic exponential of that of $\s^-$.
The plethystic exponential is injective, as we see by
comparing terms of least total $X$-degree where two series
differ. Proposition~\ref{prop:series} therefore gives the
claimed series for $\s^-$.

Define a derivation $T$ of $\s^-$ by $TF_{i,r}=F_{i,r+1}$.
It is well defined since applying $T$ to a relation gives
the sum of the relations obtained by increasing one index
at a time. On the component $\s^-_d$ of nonzero content
$d$ we have $[\partial,T]=|d|\operatorname{Id}$, as follows
by checking generators. This gives the decomposition
(cf.~\cite[Lemma~5.2]{DFR})
\[ \s^-_d=\bigoplus_{j\ge0}T^j(\ker\partial\cap\s^-_d). \]
Indeed, if $\partial^{l+1}v=0$, subtracting
$T^l\partial^lv/(l!\,|d|^l)$ leaves a vector killed by
$\partial^l$. Induction gives the sum, and applying the
highest power of $\partial$ in a proposed dependence proves
directness. On $T^j(\ker\partial\cap\s^-_d)$ for $j>0$ the
map $\partial$ removes one power of $T$ and multiplies by
$j|d|$. This proves surjectivity in the stated sequence and
gives the second series.
\end{proof}

\section{Two cut conditions on a graph}\label{sec:cuts}

We now turn to the Lie algebra $\ker\partial$ in
Theorem~\ref{thm:char}. We use the graph formula for Kac
polynomials to construct a Lie coalgebra. Its cobracket
extracts the coefficient of $u^{-1}$ when the variables on
one side of a cut are translated by $u$. Strengthening each
cut inequality by one describes the kernel of the cobracket.
In Section~\ref{sec:residue} we identify the restricted dual
of this Lie coalgebra with $\ker\partial$.

\subsection{The graph of a tuple of partitions}

Let $Q$ be any finite quiver with vertex set $I$. Let $g_i$
be the number of loops at $i$ and $m_{ij}$ the total number
of arrows between distinct vertices $i,j$, counted in both
directions. We call $i$ \emph{real} if $g_i=0$ and
\emph{imaginary} otherwise. Write $\epsilon_i$ for the
$i$th coordinate vector. We extend the notation $A$ to the
symmetric matrix with $A_{ii}=2-2g_i$ and $A_{ij}=-m_{ij}$
for $i\ne j$. Then $(a,b)=a^{\mathsf T}Ab$ is the
\emph{symmetrized Euler form} of $Q$.

Fix a nonzero dimension vector $d$ of \emph{height}
$|d|=\sum_i d_i$. Following \cite[\S1]{Fei}, we choose
a partition $\lambda_i$ of $d_i$ at each imaginary vertex
and take $\lambda_i=(1^{d_i})$ at each real vertex. For
the tuple $\lambda=(\lambda_i)_{i\in I}$, the
\emph{occurrence graph} $G_\lambda$ has one label $p$ for
each occurrence of a part. A part of size $l_p$ at $i_p$ has
\emph{type} $(i_p,l_p)$ and contributes $a_p=l_p\epsilon_{i_p}$
to $d$. For distinct labels $p,t$ the edge multiplicity is
\[
 \begin{cases}
 m_{i_p i_t}\min(l_p,l_t)&\text{if } i_p\ne i_t,\\
 2(g_i-1)\min(l_p,l_t)&\text{if } i_p=i_t=i\text{ is imaginary},\\
 0&\text{if } i_p=i_t=i\text{ is real}.
 \end{cases}
\]
The graph has $n_\lambda$ labels, $M_\lambda$ edges
and no loops. Write $d(\lambda)=\sum_p a_p$. Dividing the
labels into two sets gives tuples $\mu,\nu$ whose multiset
union is $\lambda$. We write $\lambda=\mu\sqcup\nu$, so
$d(\lambda)=d(\mu)+d(\nu)$.

Assign a variable $x_p$ to each label and fix a total order
on the types. Let $D_\lambda$ be the product of $x_p-x_t$
over all edges, taking the earlier type first. Between labels
of the same type the multiplicity is even, so the product is
independent of their order.

We require a polynomial $P$ in the label variables to be
invariant under permutations within each type and under
simultaneous translation. We also impose the \emph{wheel
conditions} of \cite[\S1]{Fei}. When $r\ge1$ variables of a
real color $i$ are set equal to $X$, and $y$ has type
$(j,l)$ with $j\ne i$, the result must be divisible by
$(X-y)^{m_{ij}\max(r-l,0)}$. Equivalently, the fraction
$P/D_\lambda$ then has pole order at most
$m_{ij}\min(r,l)$ at $X=y$. These tests imply the
simultaneous divisibilities of \cite[(1.6)--(1.7)]{Fei}.
Indeed, for groups of sizes $r\ge s$ at distinct real
vertices $i,j$, we multiply the factors for the $s$ separate
variables of color $j$ before setting them equal to $Y$. This gives
$(X-Y)^{m_{ij}(rs-s)}$, the required factor for the two
groups. Distinct pairs of groups give coprime factors.
For an orientation of a simple graph the wheel conditions
reduce to the vanishing on triple diagonals of
Section~\ref{sec:pair}, as in the proof of Lemma~\ref{lem:wheel}.

For a set $U$ of labels, let $\deg_U P$ denote the degree
in $u$ after we add $u$ to the variables indexed by $U$.
We set $\deg_U0=-\infty$. Write $c(U)$ for the number of
edges across the \emph{cut} between $U$ and its complement.
Let $\mathcal R_\lambda$ consist of the fractions
$P/D_\lambda$ satisfying the preceding conditions and,
for every nonempty proper subset $U$, the bound
\begin{equation}\label{eq:cut}
 \deg_U P\le c(U)-1.
\end{equation}
Write $\mathcal I_\lambda$ for the subspace defined by the
stronger bounds
\begin{equation}\label{eq:internal}
 \deg_U P\le c(U)-2.
\end{equation}
For a connected graph, before imposing symmetry and the wheel
conditions, the two numerator spaces are the \emph{central}
and \emph{internal zonotopal spaces}, respectively
\cite[\S\S3,5]{HR}. The cut criterion
\cite[Lemma~1.1]{Fei} identifies \eqref{eq:cut} with
membership in the central space. Intersecting the central
spaces obtained by deleting one edge at a time gives
\eqref{eq:internal}, since each nontrivial cut of a connected
graph loses one edge in some deletion and at most one in
every deletion. A deletion that disconnects the graph gives
the zero space. For a single label both spaces consist of
constants.

Write $\ell(\lambda_i)$ for the number of parts of $\lambda_i$
and define
\[ b_\lambda=M_\lambda-n_\lambda+1,\qquad \beta_\lambda=\sum_{i:\,g_i>0}\big((g_i-1)d_i+\ell(\lambda_i)\big). \]
For a homogeneous numerator $P$ of degree $j$, we assign to
$R=P/D_\lambda$ the degree
\begin{equation}\label{eq:graphdegree}
 k=\beta_\lambda+b_\lambda-j=\beta_\lambda+1-n_\lambda-\deg R.
\end{equation}
Write $\mathcal R_\lambda[k]$ and $\mathcal I_\lambda[k]$
for the corresponding subspaces. We denote direct sums over
$\lambda$ with $d(\lambda)=d$ by $\mathcal R_d,\mathcal I_d$
and direct sums over all nonzero $d$ by $\mathcal R,\mathcal I$.
By the description of the central space in
\cite[\S1]{Fei}, the numerator is a sum of products of edge
differences whose complementary edges connect all labels.
Consequently every element of $\mathcal R_\lambda$ is a
sum of reciprocal products on connected spanning subgraphs
of $G_\lambda$. Each product has at least $n_\lambda-1$
factors, so $k\ge\beta_\lambda$. For $\mathcal I_\lambda$
with $n_\lambda>1$, deletion of one edge lowers the bound
on the numerator degree by one. Hence $k\ge\beta_\lambda+1$
for every nonzero homogeneous element of this space.

We shall also use this observation without colors. Suppose
a nonzero homogeneous rational function in $n$ variables has
poles only on pair diagonals and is translation invariant.
If it is $O(u^{-1})$ when any nonempty proper subset is
translated, its ordinary degree is at most $1-n$. For
$O(u^{-2})$ decay and $n>1$ the bound is $-n$. Indeed,
take the pole orders as the edge multiplicities and apply
the preceding bounds to the numerator.

By the graph formula \cite[Theorem~1.2]{Fei},
\begin{equation}\label{eq:graphKac}
 \sum_k\dim\mathcal R_d[k]q^k=A_{Q,d}(q).
\end{equation}
We will see that passing from \eqref{eq:cut} to
\eqref{eq:internal} replaces the Kac polynomial by the
absolutely cuspidal polynomial.

\subsection{The cobracket}

Let $\lambda=\mu\sqcup\nu$ with both tuples nonempty.
Choose an ordered decomposition $(U,V)$ of the label set
into two subsets corresponding to $\mu,\nu$, respectively.
For $R\in\mathcal R_\lambda$ define
\begin{equation}\label{eq:translate}
 \delta_{\mu,\nu}R=[u^{-1}]R(x_U+u,x_V)
\end{equation}
in the expansion at infinity. Here $x_U+u$ means that we add
$u$ to each variable indexed by $U$. By symmetry within
each type, the coefficient depends only on $(\mu,\nu)$ up to
relabeling. We use one decomposition for each ordered pair
of tuples, with no binomial factor.

\begin{lemma}\label{lem:cobracket}
Each $\delta_{\mu,\nu}$ takes values in
$\mathcal R_\mu\otimes\mathcal R_\nu$. Their sum $\delta$
is a graded Lie cobracket on $\mathcal R$ with kernel
$\mathcal I$.
\end{lemma}
\begin{proof}
By \eqref{eq:cut} the translated fraction is $O(u^{-1})$.
For a reciprocal product on a connected spanning subgraph
the coefficient of $u^{-1}$ is zero unless exactly one
edge crosses the cut. Removing that edge leaves connected
spanning subgraphs on the two sides. Their reciprocal
products give the coefficient up to the sign of the removed
edge. Thus the cut bounds and translation invariance hold
on each side separately.

Symmetry within each type is inherited on both sides.
To check the wheel conditions, write $R=P/D_\lambda$.
The product of the crossing factors of $D_\lambda$ has
leading coefficient $\pm1$ in $u$. The numerator over
$D_\mu D_\nu$ is therefore
$\pm[u^{c(U)-1}]P(x_U+u,x_V)$. Translation preserves all
differences within either side, so their required powers
still divide the corresponding specializations of this
coefficient. This proves that the image lies in
$\mathcal R_\mu\otimes\mathcal R_\nu$. Vanishing of the
coefficient at every cut is exactly \eqref{eq:internal}.
Taking the coefficient raises the ordinary degree of the
fraction by one. Since $\beta_\lambda$ is additive under
multiset union, the grading is additive as well.

By translation invariance, exchanging the two sets amounts
to replacing $u$ by $-u$, so the cobracket is skew.
For the co-Jacobi identity, fix an ordered decomposition
into three sets and again consider a reciprocal product.
An iterated coefficient can be nonzero only if the subgraph
on each set is connected and exactly two edges join the
three sets in a path. For a path $U,V,W$ in that order,
the cuts separating $U$ and $W$ give the two contributions
to the cyclic sum. They remove the same edges, with one
orientation reversed, and hence cancel.
\end{proof}

\subsection{A bracket on fractions}

We now sum over all choices of the labels on each side of a
cut. For $R\in\mathcal R_\mu$ and $S\in\mathcal R_\nu$ with
$a=d(\mu)$ and $b=d(\nu)$, define
\begin{equation}\label{eq:sharp}
 [R,S]_*=
 \sum_{U,V} R(x_U)S(x_V)
 \sum_{p\in U,\ t\in V}\frac{-(a_p,a_t)}{x_p-x_t}.
\end{equation}
Here $(U,V)$ ranges over all ordered decompositions of
the labels of $\mu\sqcup\nu$ corresponding to $\mu,\nu$.
For distinct colors the coefficient $-(a_p,a_t)$ is
$m_{i_pi_t}l_pl_t$. The coefficient uses the product of
the part sizes, whereas the edge multiplicity uses their
minimum. Write $R\wedge S=R\otimes S-S\otimes R$
and let $\ad_R=[R,-]_*$ act on tensors by the Leibniz rule.

\begin{proposition}
Formula~\eqref{eq:sharp} defines a graded Lie bracket on
$\mathcal R$. It satisfies
\begin{equation}\label{eq:compatibility}
 \delta[R,S]_*=\ad_R\delta S-\ad_S\delta R-(a,b)R\wedge S.
\end{equation}
\end{proposition}

\begin{proof}
The sum is invariant under permutations within each type.
For two labels of the same real color, the apparent simple
pole at their diagonal cancels between terms exchanged by
their transposition. Every other nonzero term of the inner
sum in \eqref{eq:sharp} uses an edge between $U$ and $V$.
Neither fraction has a pole along this diagonal, so the
pole orders are allowed. Simultaneous translation preserves
all factors. On translating a nonempty proper subset, at
least one of $R,S$ decays unless the sides of the cut are
exactly $U,V$ in some order. In that case the inner sum
decays. This proves \eqref{eq:cut}.

To check the wheel condition, specialize $r$ variables of a
real color $i$ to $X$ and consider the pole at $X=y$, where
$y$ has type $(j,h)$, $j\ne i$ and $m=m_{ij}>0$. Fix the
assignment of the remaining labels to $U,V$, with $y$ in $U$.
Suppose $l$ of the $r$ variables lie in $U$ and $s=r-l$ in $V$.
Write $R(X),S(X)$ for the two specializations. Only $R(X)$ can
have a pole at $X=y$, of order at most $m\min(l,h)$.

Average over the $\binom rl$ assignments of the $r$
variables. The only terms that can increase the pole order
pair one of the $s$ variables in $V$ with $y$ or with one
of the $l$ variables in $U$. Their combined contribution
after specialization is
\begin{equation}\label{eq:derivative}
 -\frac{mhs}{X-y}R(X)S(X)-sR'(X)S(X)+lR(X)S'(X).
\end{equation}
Here primes denote derivatives with respect to $X$.
Pairing with $y$ gives the first term. For the others
suppose $ls>0$ and pair each assignment with the one
exchanging $p\in U$ and $t\in V$ among the $r$ variables.
The difference of the two products divided by $x_p-x_t$
specializes to $R'S/l-RS'/s$ by symmetry. There are $ls$
choices of $p,t$ per assignment, each with coefficient
$-2$, and the averaging counts each exchange twice.
This gives the two derivative terms. If $ls=0$ both
derivative terms are zero because the fraction with no
specialized variable is independent of $X$.

For $l\ge h$, the first two terms of \eqref{eq:derivative}
combine to
\[ -sS(X)(X-y)^{-mh}\frac{d}{dX}\big((X-y)^{mh}R(X)\big). \]
The expression inside the derivative is regular at $X=y$,
so the pole order is at most $mh$. If $l<h$ and $s>0$, the
order is at most $ml+1\le m\min(r,h)$. If $s=0$ the order
does not increase. Exchanging $R$ and $S$ treats $y$ in $V$.

The extra denominator makes the grading additive by
\eqref{eq:graphdegree}. Skew symmetry follows from the
symmetry of $A$. For the Jacobi identity fix an ordered
decomposition into three sets $U,V,W$. Write $B(U,V)$ for
the inner sum in \eqref{eq:sharp}. Since
$B(U\cup V,W)=B(U,W)+B(V,W)$, the coefficient of the
product of the three fractions in the Jacobi identity is
the cyclic sum of $B(U,V)(B(U,W)+B(V,W))$, which vanishes
by skew symmetry.

Finally, fix a cut and translate one side. If the cut
splits both $U$ and $V$, the product $RS$ is $O(u^{-2})$.
If it splits $V$ alone, only pairs on the same side of the
cut contribute to the coefficient of $u^{-1}$. Summing over
the positions of $U$ on that side gives the bracket of $R$
with the corresponding factor of $\delta S$. The two choices
of side give $\ad_R\delta S$. Similarly, splitting only $U$
gives $-\ad_S\delta R$. If neither set splits, the inner sum
has coefficient $-(a,b)$ when the translated side carries $R$,
and $(a,b)$ in the other order. These terms give
$-(a,b)R\wedge S$, proving \eqref{eq:compatibility}.
\end{proof}

\begin{example}
Let $i,j$ be two vertices without loops joined by $m\ge1$
arrows. In dimension $(1,1)$ the fractions
$R_s=(x_i-x_j)^{-s}$, $1\le s\le m$, form a basis in degrees
$s-1$. The stronger cut bound excludes precisely $R_1$.
Writing $1_i,1_j$ for the constant fractions at the two
vertices, we have
\[ \delta R_1=1_i\wedge 1_j,\qquad [1_i,1_j]_* = m R_1. \]
The factor $m$ comes from the symmetrized Euler form in
\eqref{eq:sharp}. The cut in \eqref{eq:translate} contributes
only once.
\end{example}

\section{Simple roots and absolutely cuspidal polynomials}

Let $\mathfrak l=\bigoplus_{d\ne0}\mathcal R_d^*$ be the
\emph{restricted dual} of $\mathcal R$. We give each dual
summand the content and degree of the space it pairs with
and take the bracket on $\mathfrak l$ to be the transpose
of $\delta$. By Lemma~\ref{lem:cobracket}, the annihilator
of $[\mathfrak l,\mathfrak l]$ is $\ker\delta=\mathcal I$.
Thus the restricted dual of $\mathcal I$ is the abelianization
of $\mathfrak l$. We will show that $\mathcal I$ itself
generates $(\mathcal R,[\ ,\ ]_*)$ and determine the relations
in both Lie algebras.

Recall the \emph{absolutely cuspidal polynomials}
$C^{\rm abs}_{Q,d}(q)$ of Bozec and Schiffmann
\cite[\S\S2--4]{BS}. We use their interpretation by Davison,
Hennecart and Schlegel Mejia
\cite[Proposition~8.4, (9.4)--(9.6) and Theorem~9.5]{DHS}.
The BPS Lie algebra of the tripled quiver is the positive half
of a generalized Kac--Moody algebra. In content $d$ its graded
dimension is $A_{Q,d}(q)$, and the graded dimension of its
abelianization is $C^{\rm abs}_{Q,d}(q)$. As in the introduction,
cohomological degree $-2k$ contributes $q^k$.

\begin{theorem}\label{thm:cuspidal}
For every finite quiver and nonzero $d$ we have
\[ C^{\rm abs}_{Q,d}(q)=\sum_{\lambda:\,d(\lambda)=d}\sum_{k\ge0}\dim\mathcal I_{\lambda}[k]\,q^k. \]
The Lie algebras $(\mathcal R,[\ ,\ ]_*)$ and $\mathfrak l$
admit generalized Kac--Moody presentations with spaces of
simple generators $\mathcal I$ and its restricted dual,
respectively. Both are isomorphic, as Lie algebras graded by
content and degree, to the BPS Lie algebra of the tripled quiver.
\end{theorem}

We derive both presentations from \eqref{eq:compatibility}.
The comparison with BPS cohomology then requires a choice of
bases for the spaces of simple generators. In
Section~\ref{sec:simultaneous} we construct an isomorphism
for $\mathcal R$ independent of these choices.

\subsection{Primitive elements and root strings}

Call $R\in\mathcal R$ \emph{primitive} if $\delta R=0$.
For a real vertex $i$, let $p_i$ be the constant $1$ spanning
$\mathcal R_{\epsilon_i}$ and let $f_i$ be the dual basis
vector in $\mathfrak l$. Define operators on $\mathcal R$ by
\[ F_iR=[p_i,R]_*,\qquad E_iR=(f_i\otimes\operatorname{Id})\delta R. \]

\begin{lemma}\label{lem:primitive}
Let $R\in\mathcal R_d$ be nonzero, homogeneous and primitive.
Unless $d$ is a real simple root, $R$ has positive degree,
the support of $d$ is connected and $(\epsilon_i,d)\le0$ for
all $i$. For every real $i$ with $d\ne\epsilon_i$ we have
$F_i^{1-(\epsilon_i,d)}R=0$.
\end{lemma}
\begin{proof}
Choose a tuple $\lambda$ for which the component of $R$ in
$\mathcal I_\lambda$ is nonzero. The cut inequalities force
$G_\lambda$ to be connected, and hence so is the support of $d$.
If $n_\lambda>1$, the degree of $R$ is at least
$\beta_\lambda+1$ by \eqref{eq:internal} and the degree bound
following \eqref{eq:graphdegree}. A single part of size $l$ has
degree zero at a real vertex and degree $1+(g_i-1)l$ at an
imaginary vertex $i$. For imaginary $i$ the entries of $A$
give $(\epsilon_i,d)\le0$.

Let $i$ be real. For any $R\in\mathcal R_d$ with
$d\ne\epsilon_i$, applying $f_i\otimes\operatorname{Id}$ to
\eqref{eq:compatibility} with first argument $p_i$ gives
\begin{equation}\label{eq:slstring}
 (E_i F_i-F_i E_i)R=-(\epsilon_i,d)R.
\end{equation}
Here $\delta p_i=0$, and $f_i$ vanishes on every bracket
since two nonzero contents cannot sum to $\epsilon_i$.
For primitive $R$ we have $E_iR=0$. Since $F_i$ increases the
content by $\epsilon_i$, induction gives
\[ E_i F_i^r R=r(1-r-(\epsilon_i,d))F_i^{r-1}R\qquad(r\ge1). \]
For fixed $d$ the Kac polynomial in content $d+r\epsilon_i$
vanishes for large $r$, since the degree of a nonzero polynomial
would be $1-(d+r\epsilon_i,d+r\epsilon_i)/2$
\cite[\S1.15]{KacRoot}. By \eqref{eq:graphKac}, there is therefore a least
$r>0$ with $F_i^rR=0$. The identity above forces
$r=1-(\epsilon_i,d)$, proving both remaining assertions.
\end{proof}

We will also need the commutation relation for two primitive
elements of positive degree whose contents $a,b$ satisfy
$(a,b)=0$. By the lemma, $Aa,Ab\le0$. Thus $Aa$ vanishes on
the support of $b$, and $Ab$ vanishes on the support of $a$.
Every vertex outside the support of $a$ but adjacent to it
gives a strictly negative entry of $Aa$. Consequently, if the
supports intersect, connectedness forces each to contain the
other. Otherwise no edge joins them.

For equal supports we have $(a+b,a+b)=0$. By
\eqref{eq:graphKac} and Kac's degree formula, $\mathcal R_{a+b}$
vanishes in degrees at least two. For disjoint supports we
have $\mathcal R_{a+b}=0$ in every degree. In either case
both $\mathcal R$ and $\mathfrak l$ vanish in the sum of the
two bidegrees, so elements of these bidegrees commute in
either algebra.

\subsection{The presentation}

Choose a homogeneous basis $(p_\alpha)_{\alpha\in J}$ of
$\mathcal I$, including the $p_i$. Write $d_\alpha$ for their
contents and $k_\alpha$ for their degrees. The symmetric matrix
$B_{\alpha\beta}=(d_\alpha,d_\beta)$ is a Borcherds--Cartan
matrix. Indeed, the real simple roots have multiplicity one,
and Lemma~\ref{lem:primitive} gives $(d_\alpha,d)\le0$ for
every other generator and every nonnegative $d$. Hence the
real indices of $B$ are precisely the real vertices of $Q$.
Let $\mathfrak n_B^-$ be the negative half of the corresponding
generalized Kac--Moody algebra \cite{Borcherds}. We give its
generators $y_\alpha$ bidegrees $(d_\alpha,k_\alpha)$.
The defining relations are
\begin{align*}
 [y_\alpha,y_\beta]&=0 &&(B_{\alpha\beta}=0),\\
 (\ad y_i)^{1-B_{i\beta}} y_\beta&=0
       &&(i\text{ real},\ \beta\ne i).
\end{align*}
By the lemma and the commutation argument above,
$y_\alpha\mapsto p_\alpha$ defines a homomorphism
$\rho:\mathfrak n_B^-\to\mathcal R$.

For a Lie monomial, let $\nu_\alpha$ count the occurrences
of $y_\alpha$. The relations are homogeneous in these
\emph{multiplicities} $\nu=(\nu_\alpha)_{\alpha\in J}$, even
when distinct generators have the same content. Define
\[ d(\nu)=\sum_\alpha \nu_\alpha d_\alpha,\qquad \kappa(\nu)=\sum_\alpha \nu_\alpha B_{\alpha\alpha} -(d(\nu),d(\nu)). \]

By Borcherds's root inequality \cite[Corollary~2.4]{Borcherds},
$\kappa(\nu)$ is strictly positive on every nonzero component
of bracket length $\sum_\alpha\nu_\alpha>1$. Indeed, in the
finite submatrix on the support of $\nu$, these multiplicities
give a nonsimple positive root $\gamma$ after reversal of sign.
The Weyl vector $\varrho$ satisfies
$2(\varrho,\gamma)=\sum_\alpha\nu_\alpha B_{\alpha\alpha}$,
and $(\gamma,\gamma)=(d(\nu),d(\nu))$. Both integers are even.

\begin{proof}[Proof of Theorem~\ref{thm:cuspidal}]
We prove that $\rho$ is an isomorphism by induction on the
height $|d|$. At height one each component is a line spanned
by a simple generator. Fix $d$ of larger height and assume
the assertion in all smaller heights. For $x$ of height at
most $|d|$, define
$\widetilde\delta x=(\rho^{-1}\otimes\rho^{-1})\delta\rho(x)$.
Both tensor factors have smaller height, so the inverse maps
exist. This map vanishes on the generators and satisfies
\eqref{eq:compatibility} in the given range. Indeed, applying
$\rho\otimes\rho$ to that identity recovers the identity in
$\mathcal R$, since $\rho$ preserves brackets.

Let $D$ be the composite of $\widetilde\delta$ with the
bracket in $\mathfrak n_B^-$. For $u,v$ of contents $a,b$
with $|a|+|b|\le|d|$, the Jacobi identity gives
\begin{equation}\label{eq:laplace}
 D[u,v]=[Du,v]+[u,Dv]-2(a,b)[u,v].
\end{equation}
Since
\[ \kappa(\nu+\nu')=\kappa(\nu)+\kappa(\nu')-2(d(\nu),d(\nu')), \]
induction on bracket length shows that $D$ acts by
$\kappa(\nu)$ on the component of multiplicities $\nu$.
By the strict inequality above, its kernel is precisely the
span of the simple generators.

If $\rho(x)$ is primitive then $Dx=0$, so $x$ is a linear
combination of generators. Their images are independent, which
proves injectivity by taking $\rho(x)=0$. Every bracket in
$\mathcal R_d$ lifts to a bracket by the induction hypothesis.
Since the generators and the brackets in $\mathfrak n_B^-$
have different lengths, it follows that
$\mathcal I_d\cap[\mathcal R,\mathcal R]_d=0$.

We may therefore extend the dual basis of $\mathcal I$
through height $|d|$ to homogeneous functionals
$w_\alpha\in\mathfrak l$ vanishing on all brackets in
$\mathcal R$. In particular $w_i=f_i$ for real $i$. By the
annihilator description of $\mathcal I$, these functionals
lift a basis of the abelianization of $\mathfrak l$ in this
range. They generate $\mathfrak l$ through height $|d|$ by
induction, since each bracket involves elements of smaller height.

We check the relations on the $w_\alpha$ in this range.
Orthogonal imaginary generators commute by the support and
degree argument above. For a real index $i$ let
$F'_i=\ad f_i$ on $\mathfrak l$ and let $E'_i$ be the
transpose of $F_i$. We have $E'_i w_\alpha=0$ because each
$w_\alpha$ vanishes on brackets. Since $F'_i$ is the
transpose of $E_i$, transposing \eqref{eq:slstring} gives
\[ [E'_i,F'_i]\big|_{\mathcal R_b^*}=-(\epsilon_i,b)\operatorname{Id}\qquad(b\ne\epsilon_i). \]
Applying the root string argument of Lemma~\ref{lem:primitive}
to each $w_\alpha$ with $\alpha\ne i$ gives the Serre relations.
Here $F'_i$ is locally nilpotent by the same bound on the
Kac degree. Thus $y_\alpha\mapsto w_\alpha$ gives a surjection
in content $d$, as the relations there involve only generators
of height at most $|d|$. We obtain
\[ \dim\mathcal R_d=\dim\mathfrak l_d \le \dim(\mathfrak n_B^-)_d\le\dim\mathcal R_d. \]
Both maps are therefore isomorphisms in content $d$.
The extensions $w_\alpha$ are now unique, since the generators
and brackets span $\mathcal R_d$. This completes the induction.

We compare $\mathfrak n_B^-$ with the BPS Lie algebra using
\cite[Proposition~8.4 and (9.4)--(9.6)]{DHS}. Both have graded
dimension $A_{Q,d}(q)$ in content $d$, by \eqref{eq:graphKac}
and \cite[(9.5)]{DHS}. Suppose we have matched their simple
generators in all smaller heights, respecting content and
degree. This identifies the spans of brackets in content $d$.
Indeed, every such bracket uses only generators of smaller
height, and their relations are determined by the same
symmetrized Euler form. Any defining relation involving a
generator of height $|d|$ has larger height. Subtracting the
graded dimension of the span of brackets from $A_{Q,d}(q)$
therefore gives the same multiplicity of simple generators
in each degree. We can extend the matching to this height,
which proves the formula and the isomorphisms by induction.
\end{proof}

We also obtain an explicit projection onto $\mathcal I_d$
along the span of brackets. On $\mathcal R_d$ let
$\mathcal D=[\ ,\ ]_*\circ\delta$ and $M_d=|d|-(d,d)/2$.
For $\mathcal R_d\ne0$ the projection is
\[ \prod_{r=1}^{M_d}\left(1-\frac{\mathcal D}{2r}\right). \]
Indeed, by \eqref{eq:laplace} the eigenvalues on brackets
are positive even integers $\kappa(\nu)$, bounded above by
$2M_d$ since $\sum_\alpha\nu_\alpha B_{\alpha\alpha}\le 2|d|$.

\subsection{Examples and the effect of adding arrows}

\begin{corollary}\label{cor:tutte}
Suppose $d_i=1$ at every vertex and the underlying undirected
graph $G$ is connected. Include all loops and parallel edges
in $G$. Then its Tutte polynomial $T_G$ satisfies
\[ A_{Q,d}(q)=T_G(1,q),\qquad C^{\rm abs}_{Q,d}(q)=T_G(0,q). \]
\end{corollary}
\begin{proof}
There is only one tuple $\lambda$, and $G_\lambda$ is $G$
with its loops removed. Symmetry and the wheel conditions
impose no restrictions. Let $H$ and $H_-$ be the Hilbert
series of the central and internal zonotopal spaces of
$G_\lambda$ in polynomial degree. The two cut formulas give
$q^{\beta_\lambda+b_\lambda}H(q^{-1})$ and
$q^{\beta_\lambda+b_\lambda}H_-(q^{-1})$, respectively. By
\cite[Proposition~1.9]{HR} these are the two Tutte evaluations
for $G_\lambda$ multiplied by $q^{\beta_\lambda}$. Since
$\beta_\lambda=\sum_i g_i$, this restores the factor $q$ for
each loop. If $G$ has a bridge, the internal space is zero.
\end{proof}

For the complete graph on four vertices, these evaluations give
\[ T_G(1,q)=6+6q+3q^2+q^3,\qquad T_G(0,q)=2q+3q^2+q^3. \]
Thus two of the six dimensions in degree one come from simple
generators. The other four come from bracketing a degree-one
generator on a triangle with the remaining vertex. Indeed,
the triangles are the only proper connected induced subgraphs
with a cycle, and each contributes one generator in degree
one. Its bracket with the remaining vertex is nonzero by
\eqref{eq:compatibility}. The four brackets have distinct
multiplicities in the presentation above.

\begin{example}\label{ex:loopedleaf}
Take $D_4$ with dimension two at the center and one at each
of its three neighbors. Attach one more vertex of dimension
two to the center by a single edge, and give the new vertex
one loop. The lowest term of the Kac polynomial is $5q$
\cite[Example~3]{FeiLow}. The table compares the contributions
of the two partitions at the new vertex. The middle column
is computed in \cite[Figure~2 and the ensuing calculation]{Fei}.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Partition & Kac polynomial & Absolutely cuspidal polynomial\\
\midrule
$(2)$   & $5q+q^2$       & $q^2$\\
$(1,1)$ & $8q^2+4q^3+q^4$ & $q^4$\\
\bottomrule
\end{tabular}
\end{center}
The occurrence graphs are $K_{r,2}$ with $r=4,5$, respectively.
Write $y_1,y_2$ for the variables at the center and
$x_1,\ldots,x_r$ for the others. The cut at each $x_i$ has
size two, so \eqref{eq:internal} makes the numerator independent
of every $x_i$. Translation invariance and symmetry leave an
even polynomial in $y_1-y_2$. The cut at $y_1$ bounds its
degree by $r-2$. Setting $y_1=y_2$ and applying the wheel
condition with an original leaf excludes the constant term.
Conversely, $(y_1-y_2)^2$ satisfies the wheel conditions. It
also satisfies \eqref{eq:internal}, since cuts separating
$y_1,y_2$ have size $r$ and all other cuts have size at least
two. As $b_\lambda=r-1$, the corresponding fraction has
degree $\beta_\lambda+r-3$ by \eqref{eq:graphdegree}. This
gives the last column. Thus the BPS space in degree two has
dimension nine, of which eight come from brackets.
\end{example}

The comparison of Kac polynomials under addition of arrows
\cite[Propositions~10.1--10.4]{Fei} extends to the simple
generators. We use the following consequence in the proof of
Theorem~\ref{thm:ideal}.

\begin{corollary}\label{cor:cusmono}
Let $Q'$ be obtained from $Q$ by adding arrows, possibly
including loops. Let $g'_i$ count the loops at $i$ in $Q'$
and write $\Delta(d)=\sum_i(g'_i-g_i)d_i$.
For every nonzero $d$ we have the coefficientwise inequality
\[ q^{\Delta(d)} C^{\rm abs}_{Q,d}(q)\ \le\ C^{\rm abs}_{Q',d}(q). \]
There is a surjective Lie homomorphism from the BPS Lie algebra
of the tripled quiver of $Q'$ to that of $Q$, preserving
content and lowering the degree in content $d$ by $\Delta(d)$.
\end{corollary}
\begin{proof}
We use the same tuples for $Q'$ as for $Q$, in particular the
partition $(1^{d_i})$ at any vertex acquiring its first loop.
Every fraction allowed for $Q$ is still allowed for $Q'$.
Indeed, the pole bounds on pair diagonals and after grouping
variables of a real color can only increase. A vertex acquiring
its first loop ceases to impose the wheel conditions for a
real color. The decay required across each cut and the symmetry
within types are unchanged. Since $\beta_\lambda$ increases
by $\Delta(d)$, \eqref{eq:graphdegree} and
Theorem~\ref{thm:cuspidal} give the inequality.

Dividing the labels of such a tuple gives two more tuples
allowed for $Q$, and the coefficient in \eqref{eq:translate}
is unchanged. Hence inclusion commutes with $\delta$. Its
transpose is a canonical surjection of the restricted dual
Lie algebras. For BPS cohomology we transport this map by the
isomorphisms of Theorem~\ref{thm:cuspidal}.
\end{proof}

\section{Mode lowering and the BPS Lie algebra}\label{sec:residue}

For a simple graph we identify the kernel of mode lowering
in Theorem~\ref{thm:char} with $\mathfrak l$. We prove this
for all finite quivers by giving a presentation by modes.
The edge multiplicities of $G_\lambda$ determine the quadratic
relations, and the wheel conditions determine the higher
relations.

\subsection{A mode presentation for arbitrary quivers}\label{sec:allmodes}

We take one family of modes for each type $p=(i,l)$ of
Section~\ref{sec:cuts}. Thus $l=1$ at a real vertex, and
$l$ is an arbitrary positive integer at an imaginary vertex.
The content of $p$ is $a_p=l\epsilon_i$ and its degree shift
$\beta_p$ is $(g_i-1)l+1$. In particular $\beta_p=0$ at a
real vertex. For two types $p,t$, possibly equal, let $c_{pt}$
count the edges between two distinct labels of these types.

The Lie algebra $\mathfrak a_Q$ has generators $F_{p,r}$ for
all types $p$ and all $r\ge0$. The generator $F_{p,r}$ has
content $a_p$ and degree $\beta_p+r$. Since each occurrence
of $F_{p,r}$ contributes one part of size $l$ at $i$, words
are also graded by tuples of partitions under multiset union.

We attach a commuting variable to each occurrence in a bracket.
Multiplication by that variable raises the corresponding mode
index by one. All the following relations are imposed for
arbitrary nonnegative mode indices. For generators $U,V$ of
types $p,t$ with variables $u,v$ we impose
\begin{equation}\label{eq:allquad}
 (u-v)^{c_{pt}}[U,V]=0.
\end{equation}
In particular, generators of the same real color commute.

On a finite set of types, the Lie algebra defined by these
quadratic relations alone is the Koszul dual Lie algebra
of Dotsenko, Feigin and Reineke
\cite[Proposition~4.1]{DFR}, up to a change of grading.
The auxiliary symmetric quiver has $c_{pt}$ arrows in each
direction between distinct types and $c_{pp}+1$ loops at $p$.
Since $c_{pp}$ is even, all the Lie generators are even in
the grading of \cite{DFR}.

Let $i$ be real and let $(j,h)$ be a type with $j\ne i$ and
$m=m_{ij}>0$. Take $a$ generators $U_1,\ldots,U_a$ at $i$
and a generator $W$ of type $(j,h)$ with variables $u_1,\ldots,u_a,w$.
Write $t_b=u_b-w$ and let $\mathsf h_l(t)$ be the
\emph{complete homogeneous symmetric polynomial} of degree $l$,
the sum of all monomials of that degree in $t_1,\ldots,t_a$.
We impose
\begin{equation}\label{eq:alladj}
 \mathsf h_{mh-a+1}(t)\,(\ad U_1)\cdots(\ad U_a)W=0
 \qquad(h<a\le mh+1).
\end{equation}
For $a=mh+1$ we have $\mathsf h_0=1$, so we obtain the
ordinary Serre relation for these types. If $Q$ is an
orientation of a simple graph, we recover the presentation
of $\s^-$ in Section~\ref{sec:pair}. Indeed, \eqref{eq:allquad}
gives the shift relation at neighboring vertices and
commutativity otherwise. In \eqref{eq:alladj} only $a=2$
occurs, and the two outer adjoint operators commute.

Define derivations $\partial$ and $T$ on the generators by
\[ \partial F_{p,r}=rF_{p,r-1},\qquad TF_{p,r}=F_{p,r+1}, \]
where $\partial F_{p,0}=0$. On a labeled word with a polynomial
in the index shifts, $\partial$ differentiates the polynomial
under simultaneous translation and also lowers the original
indices. Both defining polynomials depend only on differences,
so the derivative of each is zero. The derivation $T$ multiplies
by the sum of the variables. Thus both derivations preserve
the relations.

\begin{theorem}\label{thm:allmodes}
For every finite quiver there is a natural graded Lie algebra
isomorphism
\[ \ker(\partial:\mathfrak a_Q\to\mathfrak a_Q)\simeq\mathfrak l. \]
It respects the grading by tuples of partitions. In particular,
$\ker\partial$ is isomorphic to the BPS Lie algebra of the
tripled quiver and for every nonzero $d$ we have
\[ \sum_{k\ge0}\dim(\mathfrak a_Q)_{d,k}q^k=\frac{A_{Q,d}(q)}{1-q}. \]
\end{theorem}

\subsection{Ordered moments and the wheel conditions}

\begin{lemma}\label{lem:allfunctional}
Fix a nonempty tuple $\lambda$. The graded dual of the
$\lambda$-component of $U(\mathfrak a_Q)$ consists of the
ordered moments of functions $f=P/D_\lambda$ in
$\cL_{G_\lambda}$ invariant under permutations within each
type. The Laurent numerator $P$ must satisfy the wheel
conditions after clearing its poles at zero. A homogeneous
function has degree $\beta_\lambda-n_\lambda-\deg f$ in this
dual.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:perfect}, taking coinvariants on words
under permutations within types gives the asserted duality
for the quadratic relations alone, without the wheel conditions.
It remains to show that \eqref{eq:alladj} is equivalent to
the wheel conditions. Fix $i,j,h,m$ as in that relation.

First we show that for every $a\ge1$ the bracket
$(\ad U_1)\cdots(\ad U_a)W$ is annihilated by $\mathsf h_l$
whenever $l\ge0$ and $a+l>mh$. For $a\le h$ we have
$l>mh-a\ge a(m-1)$. Each monomial
therefore contains some $t_b^m$. This factor annihilates
the bracket by \eqref{eq:allquad}, since the adjoint operators
commute and we can apply $\ad U_b$ directly to $W$. For
$a\ge mh+1$ the bracket itself vanishes by the Serre relation.
In the remaining range, \eqref{eq:alladj} gives the
first value of $l$. For higher values use
\[ \mathsf h_{l+1}(t_1,\ldots,t_a)=\mathsf h_{l+1}(t_1,\ldots,t_{a-1})+t_a\mathsf h_l(t_1,\ldots,t_a). \]
Induction on $a$ applies to the first term, with $\ad U_a$ on
the outside. The second follows by induction on $l$, since
the relation holds for all indices.

Write $x_1,\ldots,x_a,y$ for the variables of these occurrences
and set $t_b=x_b-y$. Expand $f$ at $t_1=\cdots=t_a=0$, with
$y$ and the remaining variables generic. Since there are no
poles between the $x_b$, this is a Laurent series with each
exponent at least $-m$. For the group $U=\{1,\ldots,a\}$ the
wheel condition is
\begin{equation}\label{eq:allunrestricted}
 \operatorname{ord}_{z=0}\left(f\big|_{t_1=\cdots=t_a=z}\right)\ge -mh.
\end{equation}
For $a\le h$ this is automatic. Write $f^-$ for the sum of
terms with every $t_b$-exponent strictly negative. We have
\begin{equation}\label{eq:allrestricted}
 [t_1^{-1}\cdots t_a^{-1}]\,\mathsf h_l(t)f
   =[z^{-a-l}] f^-\big|_{t_1=\cdots=t_a=z}\qquad(l\ge0),
\end{equation}
since each monomial of degree $l$ occurs just once in
$\mathsf h_l$.

We claim that \eqref{eq:allunrestricted} for all groups
is equivalent to the same family of bounds with $f$ replaced
by its negative part in each group. We argue by induction on
$a$. Decompose the expansion according to the set
$B\subseteq U$ of variables with negative exponents. The terms
with $B=\varnothing$ are regular. For a nonempty proper $B$,
take the negative part in $B$ alone and set $t_b=z$ for $b\in B$.
Under either family of hypotheses the induction assumption
gives no power below $-mh$ in $z$. Extracting the terms with
nonnegative exponents in all remaining variables and then
setting these variables equal to $z$ preserves that bound.
These operations are legitimate since the exponents are
bounded below separately. Thus the bound for $U$ reduces to
the terms with $B=U$, which proves the claim.

Now suppose the functional satisfies \eqref{eq:alladj}. For
$a+l>mh$ set the $a$ outer indices equal to zero and insert
$\mathsf h_l$ times the bracket into any surrounding word.
Each commutator subtracts two adjacent orders, taking a residue
in $x_b$ at $x_b=y$. Since the $x_b$ have no mutual poles, we
obtain the moments of the left side of \eqref{eq:allrestricted}.
We can choose the order of the remaining labels and the
index of the merged variable $y$ arbitrarily.

To see that these moments determine the residue, use the
reciprocal products of Lemma~\ref{lem:perfect}. For a monomial
of $\mathsf h_l$ to contribute, it must leave a pole at each
$x_b=y$. Contracting these edges preserves connectedness
to the origin. Derivatives arising at higher poles only
increase the powers of the remaining denominator factors.
Thus the residue belongs to $\cL_G$ for a multigraph $G$ on
the remaining labels, with sufficiently large multiplicities.
By Lemma~\ref{lem:perfect} the vanishing of all moments forces
the residue to vanish. By \eqref{eq:allrestricted} these are
precisely the coefficients of the negative part with exponent
below $-mh$. The claim proves the wheel conditions.

Conversely, multiplying $f$ by a monomial in the $x_b$
preserves the bounds \eqref{eq:allunrestricted} for every
group. Applying the claim and \eqref{eq:allrestricted} to this
product proves the residue vanishes for $l=mh-a+1$ in the
range of \eqref{eq:alladj}. Such monomials allow arbitrary
outer indices. The functional therefore vanishes on each
relation in every surrounding word.
\end{proof}

\subsection{Residues of Lie words}

\begin{proof}[Proof of Theorem~\ref{thm:allmodes}]
Fix a nonempty tuple $\lambda$ and label its parts. In a
bracketing that uses each label once, the monomial
$\prod_a x_a^{r_a}$ records the mode indices $r_a$.
A polynomial \emph{weight} denotes the corresponding linear
combination of words. On the component of $\mathfrak a_Q$
indexed by $\lambda$ we have $[\partial,T]=n_\lambda\operatorname{Id}$.
By the argument in the proof of Theorem~\ref{thm:char},
this component is the direct sum of the images under $T^r$,
$r\ge0$, of its subspace killed by $\partial$.

Replacing each $x_a$ by $x_a-\sum_b x_b/n_\lambda$ makes
the weight translation invariant. The resulting word belongs
to $\ker\partial$. Its difference from the original word is
in the image of $T$, since the difference of the weights is
divisible by $\sum_b x_b$. The direct sum decomposition thus
shows that bracketings with translation invariant weights span
$\ker\partial$ in this component.

For $f$ as in Lemma~\ref{lem:allfunctional}, we will show that
the restriction of its moment functional to $\ker\partial$
determines and is determined by the coefficient at infinity
\[ R_f=[u^{-1}]\,f(x_1+u,\ldots,x_{n_\lambda}+u). \]
First, $R_f$ belongs to $\mathcal R_\lambda$ in the same
degree. Indeed, for a reciprocal product with the origin
adjoined, the coefficient vanishes unless exactly one edge
meets the origin. Removing this edge leaves a connected
product on the original labels. The wheel conditions pass
to the coefficient since the differences in them are invariant
under translation. Taking this coefficient raises the ordinary
degree by one, as required by \eqref{eq:graphdegree}.
Conversely, every $R\in\mathcal R_\lambda$ occurs as $R_f$ for
$f(x)=\frac{R(x)}{n_\lambda}\sum_{p=1}^{n_\lambda}\frac1{x_p}$.
For a proper nonempty subset the translation bound follows
from the cut inequality on $R$, and for the full set it
follows from the decay of the sum. This $f$ has the required
poles, symmetry and wheel conditions.

Suppose the functional has degree $k$. We test a bracketing
with a translation invariant weight $w$ of degree
$k-\beta_\lambda$. Its value is an iterated residue of $wf$.
For each innermost bracket $[a,b]$ we take the residue in
$x_a$ at $x_a=x_b$ and use $x_b$ for the merged label.
Indeed, expanding the commutator subtracts two adjacent
orders in the moment, as in Lemma~\ref{lem:perfect}. After
all pair residues, we take the residue at zero in the last
variable. Since zero is the only possible finite pole, this
last residue equals the coefficient of $u^{-1}$ at infinity
after translating the last variable by $u$.

We can take this coefficient first by translating all variables
together. More generally, a pair residue commutes with a
translation coefficient whenever both labels move together
or both stay fixed. To see this, use the coordinate
$t=x_a-x_b$. A denominator factor involving both $t$ and $u$
is, up to sign, a power of $u+c\pm t$ with $c$ independent
of $t,u$. After division by its leading power of $u$, it is
a unit at $(t,u^{-1})=(0,0)$. The expansions at $t=0$ and
$u=\infty$ therefore commute. Since $w$ is translation invariant,
the value of the functional is the iterated pair residue of
$wR_f$. For $w=1$ and a reciprocal product on a spanning tree
this is the pairing of \cite[Theorem~1.8]{Sinha} and
\cite[\S4]{Fei}. Symmetry makes the value independent of
the labeling within each type.

By the PBW theorem $\ker\partial\subset\mathfrak a_Q$
embeds in $U(\mathfrak a_Q)$. Thus every functional on a
graded piece of the kernel extends to the corresponding
piece of the enveloping algebra. The residue calculation
gives a surjection from $\mathcal R_\lambda$ onto the graded
dual of the $\lambda$-component of the kernel.

For injectivity take $0\ne R\in\mathcal R_\lambda[k]$.
As long as several labels remain, the cut bounds force a pole,
say of order $c$ at $x_a=x_b$. Multiply by $(x_a-x_b)^{c-1}$
and take the residue. The result
$\left.(x_a-x_b)^cR\right|_{x_a=x_b}$ is nonzero and satisfies
the same cut bounds on the contracted set, as in
Lemma~\ref{lem:perfect}. Repeat until a nonzero constant
remains. The contractions determine a bracketing. At each step we use
the variable of the second label for the merged label, so all
subsequent multipliers are polynomials in the original
variables independent of the variable just eliminated.
Their product gives a translation invariant weight. Its degree
is $k-\beta_\lambda$, since each of the $n_\lambda-1$ residues
raises the ordinary degree by one and
$\deg R=\beta_\lambda+1-n_\lambda-k$. The resulting word
therefore pairs nontrivially with $R$.

Finally, consider the bracket of two weighted words on label
sets $U,V$. After the residues within each word, the only
possible pole is on the diagonal of the two remaining
variables. Its residue equals the coefficient of $u^{-1}$
under translation of the first variable. Commuting this
coefficient past the internal residues translates precisely
$U$. Both weights are unchanged, so the coefficient is taken
on $R_f$ as in \eqref{eq:translate}, with one division of the
labels. The remaining residues pair the two words with the
two tensor factors. Only matching degrees contribute, since
on each factor the last residue leaves a translation invariant
polynomial in one variable, hence a constant. This proves
that the bracket is transpose to $\delta$. Theorem~\ref{thm:cuspidal}
gives the isomorphism with the BPS Lie algebra. The decomposition
into $T$-powers together with \eqref{eq:graphKac} gives the
character formula.
\end{proof}

\subsection{The lowest degrees}

\begin{corollary}
The graded Lie subalgebra of $\ker\partial$ generated by the
$F_{p,0}$ is isomorphic to the positive half
of the Borcherds--Bozec Lie algebra of $Q$. This subalgebra
is a retract of $\ker\partial$. In the component indexed by
$\lambda$ it is precisely the subspace of degree $\beta_\lambda$.
\end{corollary}
\begin{proof}
The sum of the mode indices defines a nonnegative grading.
Only relations of index sum zero can impose relations on the
$F_{p,0}$. These are commutativity for $c_{pt}=0$ and
$(\ad F_{(i,1),0})^{mh+1}F_{(j,h),0}=0$ for real $i$ and
$m=m_{ij}>0$. This is the positive presentation in
\cite[Definition~1.1]{FKKT}, with the partition grading of
\cite[\S4]{Fei}. The generators of index zero lie in
$\ker\partial$, so projection to index sum zero restricts to
a retraction. The sum of the degree shifts of the parts of
$\lambda$ is $\beta_\lambda$.
\end{proof}

For each dimension vector $d$ define
\[ \omega_Q(d)=\sum_{i:\,g_i>0}(g_i-1)d_i,\qquad \nu_Q(d)=\omega_Q(d)+\#\{i:g_i>0,\ d_i>0\}. \]
When $A_{Q,d}$ is nonzero, its lowest exponent is $\nu_Q(d)$
by \cite[Theorem~2]{FeiLow}. This number is a lower bound
for all exponents in $C^{\rm abs}_{Q,d}$, since each shift
$\beta_\lambda$ is at least $\nu_Q(d)$.

We can now describe the quotient of \cite[\S4]{FeiLow} in
terms of modes. In $\ker\partial$ take the sum over $d$ of all
components of content $d$ and degree above $\nu_Q(d)$. This
is an ideal since $\nu_Q(d+e)\le\nu_Q(d)+\nu_Q(e)$. For a word of
content $d$ with tuple $\lambda$ and mode index $r_a$ at
each label $a$, the difference between its degree and $\nu_Q(d)$ is
$\sum_a r_a+\sum_{i:\,g_i>0,\ d_i>0}\bigl(\ell(\lambda_i)-1\bigr)$.
Thus we obtain the quotient from the Borcherds--Bozec half
by killing exactly the components with more than one part at
some imaginary vertex. By \cite[Definition~1 and Theorem~2]{FeiLow},
its dimension in content $d$ is the root multiplicity for
the \emph{loopless compression} of $(Q,d)$. To form this pair,
restrict to the support of $d$, delete the loops and replace
each arrow between an imaginary vertex $i$ and a real vertex
by $d_i$ parallel arrows. Leave the other arrows unchanged
and replace the dimension at each imaginary vertex by one.

\section{The map to the current algebra}\label{sec:comparison}

We now assume that $Q$ has no loops. The underlying multigraph
$\Gamma$ may have parallel edges. The natural map from the Lie
algebra of modes to the polynomial current algebra has central
kernel in affine type. For a connected diagram of indefinite
type the kernel contains free Lie algebras, and its component
of mode degree one generates the whole kernel as an ideal.

Write $I$ for the vertex set and $\epsilon_i$ for the $i$th
coordinate vector. The symmetric generalized Cartan matrix
$A$ has diagonal entries $2$ and off-diagonal entries $-m_{ij}$,
where $m_{ij}$ counts the edges between $i$ and $j$. Let
$\mathfrak g$ be the corresponding Kac--Moody algebra and
$\mathfrak g'=[\mathfrak g,\mathfrak g]$. Recall that
$\mathfrak g'[t]=\mathfrak g'\otimes_\C\C[t]$.

\subsection{The classical presentation}

We extend the definition of $\s$ in Section~\ref{sec:pair} to
multigraphs. All vertices are real, so we abbreviate the type
$(i,1)$ to $i$. Take two copies of $\mathfrak a_Q$ from
Section~\ref{sec:allmodes}, with generators $x^-_{i,r}=F_{i,r}$
and $x^+_{i,r}$, respectively. Adjoin commuting generators
$h_{i,r}$ for $i\in I$, $r\ge0$, and impose the mixed relations
\[ [x^+_{i,r},F_{j,s}]=\delta_{ij}h_{i,r+s},\qquad [h_{i,r},x^\pm_{j,s}]=\pm A_{ij}x^\pm_{j,r+s}. \]
For a simple graph these are the relations of $\s$ in
Section~\ref{sec:pair}.

\begin{lemma}\label{lem:classicaltri}
As a vector space, $\s$ is the direct sum of the two copies
of $\mathfrak a_Q$ and a space with basis the $h_{i,r}$.
\end{lemma}
\begin{proof}
We order words as in Proposition~\ref{prop:tri} at $\hbar=0$.
Before we impose the relations within either half, the Jacobi
identity resolves the overlap $x^+_{i,r}h_{k,s}F_{j,t}$. The
difference between the two reductions is
$\delta_{ij}(A_{ki}-A_{kj})h_{i,r+s+t}=0$.
Each Cartan generator acts by a weighted sum of powers of the
individual shifts and therefore preserves the relations. By
symmetry it remains to commute a positive generator through
a negative relation.
Only colors occurring in the relation need to be considered.

Commutativity within one color is preserved by the mixed
relations. For distinct $i,j$ with $m=m_{ij}$, write
$B_a=(\ad F_{i,0})^a F_{j,0}$. Attach shifts $u_1,\ldots,u_a$
to the outer letters and $w$ to $F_{j,0}$. Set $t_b=u_b-w$.
In the notation of Section~\ref{sec:allmodes},
\eqref{eq:allquad} and \eqref{eq:alladj} take the form
\[ P(u,w)\mathsf h_{m-a+1}(t) B_a=0\qquad(1\le a\le m+1) \]
for all polynomials $P$. Since the outer adjoint actions
commute, we may take $P$ symmetric in $u$. Commuting
$x^+_{j,r}$ through replaces the last letter by a Cartan
generator, which two outer actions annihilate. For $a=1$
and $m>0$ both shifts act identically on the resulting
letter, so $(u_1-w)^m$ annihilates it. If $m=0$ the bracket
vanishes by orthogonality. This also treats $x^+_{i,r}$ when
$a=1$.

Now let $2\le a\le m+1$ and $k=m-a+1$. Write $u,t$ for the
first $a-1$ shifts and their differences from $w$. Define
$G(z)=z^r P(u,z,w)$. Applying $\ad x^+_{i,r}$ to the left
side and dividing by $a$ gives
\begin{equation}\label{eq:removeouter}
 \left(mG(w)\mathsf h_k(t)-\sum_{b=1}^{a-1}G(u_b)\mathsf h_k(t,t_b)\right)B_{a-1}.
\end{equation}
Indeed, replacing one outer letter by a Cartan generator
gives coefficient $m$ when it acts on the innermost letter.
When it acts on another outer letter, the coefficient is
$-2$ and the two indices add. There are $\binom a2$ such
pairs. Averaging over the $a-1$ remaining positions gives
the sum in \eqref{eq:removeouter}, where $\mathsf h_k(t,t_b)$
uses $t_b$ twice.

Expand $G(z)$ in powers of $z-w$. For the constant term
each monomial of $\mathsf h_k(t)$ occurs $k+a-1=m$ times in
the sum, so the two terms of \eqref{eq:removeouter} cancel.
For a power $(z-w)^s$ with $s>0$, write $p_l=\sum_b t_b^l$.
Taking the logarithmic derivative of $\prod_b(1-t_b z)^{-1}$
gives
\[ \sum_b t_b^s\mathsf h_k(t,t_b)=\sum_{l=s}^{k+s}p_l\mathsf h_{k+s-l}(t)=(k+s)\mathsf h_{k+s}(t)-\sum_{l=1}^{s-1}p_l\mathsf h_{k+s-l}(t). \]
Every complete homogeneous symmetric polynomial on the right
has index at least $k+1$ and annihilates $B_{a-1}$ by the
recurrence in the proof of Lemma~\ref{lem:allfunctional}.
Thus the mixed relations preserve the defining ideals of
the two halves. The resulting triangular decomposition of
$U(\s)$ gives the assertion by PBW.
\end{proof}

The mixed relations have a second use. They recover the
relations of shorter bracket length from the Serre relation.

\begin{lemma}\label{lem:descent}
In the presentation of $\s$ it suffices to impose, within
each half, commutativity at each vertex and the relations
\[ (\ad x^\pm_{i,0})^{m_{ij}+1}x^\pm_{j,s}=0\qquad(i\ne j,\ s\ge0). \]
\end{lemma}
\begin{proof}
Keep the notation of the preceding proof. For $m>0$ suppose
$w^s\mathsf h_k(t)B_a=0$ for every $s\ge0$, where $a\ge2$
and $k=m-a+1$. The case $a=m+1$ is the given Serre relation.
Apply $\ad x^+_{i,1}$. In \eqref{eq:removeouter} we have
$G(z)=w^s z$. The constant term in the expansion at $z=w$
cancels, and the linear term gives
\[ -a(k+1)w^s\mathsf h_{k+1}(t)B_{a-1}=0. \]
Descending induction proves the relations for every $a$.
For $m=0$ we already have $w^s B_1=0$.

To allow arbitrary outer indices, observe that $\ad h_{i,r}$
acts on each shifted $B_a$ by $mw^r-2\sum_b u_b^r$.
Since we already have the relations with all powers of $w$,
applying these adjoint actions gives their products with every
power sum in the $u_b$ and hence with every symmetric polynomial.
This suffices because the outer adjoint operators commute.
The positive half follows by symmetry.
\end{proof}

Write $\s^\pm$ for the two halves and let
$\mathfrak b=\ker(\partial:\s^-\to\s^-)$. Sending each
generator of index $r$ to the corresponding Chevalley generator
or simple coroot times $t^r$ gives a surjection
$\varphi:\s\to\mathfrak g'[t]$. Indeed, shifting any one index
multiplies the image of a Lie word by $t$. Thus all differences
of shifts vanish, and the last relation in \eqref{eq:alladj}
becomes the ordinary Serre relation. For simple graphs this is
the map of \cite[(2.20)]{GRW}. Write $K=\ker\varphi$. In simply
laced affine type \cite[\S4]{GRW} describes the resulting
central extension.

\begin{corollary}\label{cor:kernel}
For any $d\ne0$ we have
\[ \sum_{k\ge0}\dim(K\cap\s^-_{d,k})q^k =\frac{A_{Q,d}(q)-A_{Q,d}(0)}{1-q}. \]
If $\Gamma$ is connected, $K$ is central in finite and affine type.
In connected indefinite type $K$ is nonzero and has zero intersection with
the center of $\s$.
\end{corollary}
\begin{proof}
In mode degree zero the negative half has the Chevalley--Serre
presentation. Thus $\varphi$ identifies this component with the
negative half of $\mathfrak g'$. On content $d$, the map
intertwines $\partial$ with differentiation in $t$ and $T$
with multiplication by $|d|t$, as one sees on Lie words.
Consequently the $T$-translates of the degree-zero component
map bijectively onto the negative current algebra. A homogeneous
vector of positive degree in $\ker\partial$ maps to zero, since differentiation
is injective on each positive $t$-degree. The same holds for its
$T$-translates. The formula follows from Theorem~\ref{thm:allmodes}.

By Lemma~\ref{lem:classicaltri} we can compute the kernel
separately in the two halves and the Cartan span.
The Cartan span maps injectively to $\mathfrak g'[t]$. The positive
and negative kernel dimensions agree by symmetry.

By Kac's degree formula \cite[\S1.15]{KacRoot}, a nonzero
kernel component requires $1-(d,d)/2>0$. The form is even on
the integral lattice, so $(d,d)\le0$. If $A$ is positive
semidefinite, it follows that $Ad=0$. Adding or subtracting
a simple root now gives a vector of squared norm two, where
the kernel vanishes. Thus every root generator commutes with
$K$. The Cartan generators are brackets of root generators,
so $K$ is central.

In indefinite type the nonnegative irreducible adjacency matrix
$2\operatorname{Id}-A$ has spectral radius greater than two.
A positive Perron eigenvector $v$ satisfies $Av<0$ coordinatewise.
By rational approximation and clearing denominators we obtain a
positive integral vector $d$ with $Ad<0$. It is a root by the
fundamental region criterion \cite[Theorem~5.4]{KacBook}. Its Kac
polynomial is monic of degree greater than one
\cite{Kac,KacRoot}. Thus $K\ne0$. A central element must have
weight zero under all the Cartan generators of index zero.
A component in either Lie half would require a nonzero nonnegative
vector $b$ with $Ab=0$. This contradicts
$v^{\mathsf T}Ab=(Av)^{\mathsf T}b<0$. Hence no nonzero element of
$K$ is central.
\end{proof}

\subsection{The kernel as a Lie ideal}

Write $K^\pm=K\cap\s^\pm$ and use $[k]$ for the component of
mode degree $k$. By Corollary~\ref{cor:kernel} and its proof,
$K=K^-\oplus K^+$. Both summands are ideals of $\s$. Indeed,
bracketing an element of $K^-$ with a positive generator adds a
simple root to its root degree. The result is either in $K^-$
or zero, since $K$ has no Cartan component. The other generators
preserve $K^-$ as well. By symmetry $K^+$ is also an ideal, so
the two ideals commute.

Let $\mathfrak u=K^-\cap\mathfrak b$. The description of
$\varphi$ above gives
\[ \mathfrak u=\bigoplus_{k>0}\mathfrak b[k],\qquad K^-=\bigoplus_{j\ge0}T^j\mathfrak u. \]
By Theorems~\ref{thm:cuspidal} and~\ref{thm:allmodes},
$\mathfrak b$ has a presentation in which the imaginary
simple generators are exactly the simple generators of positive
degree (Lemma~\ref{lem:primitive}). They therefore generate
$\mathfrak u$ as an ideal of $\mathfrak b$.

Let $\alpha_i$ denote the simple roots of $\mathfrak g$ and
write $\alpha(d)=\sum_i d_i\alpha_i$. For a dominant integral
weight $\lambda$, write $L(\lambda)$ for the irreducible
integrable highest weight module of highest weight $\lambda$.

\begin{proposition}\label{prop:abel}
The adjoint action of $\mathfrak g'=\s[0]$ on $\mathfrak u$
extends to an action of $\mathfrak g$ with weight $-\alpha(d)$
in content $d$. For $k>0$ there is an isomorphism of
$\mathfrak g$-modules
\[ \bigl(\mathfrak u/[\mathfrak u,\mathfrak u]\bigr)[k]\simeq \bigoplus_{d\ne0} L(-\alpha(d))^{\oplus [q^k]C^{\rm abs}_{Q,d}(q)}, \]
where we omit terms of multiplicity zero. At $k=1$ the left
side is $K^-[1]$.

Choose homogeneous imaginary simple generators $w$ of
$\mathfrak b$ and let $M_w=U(\mathfrak g')w$. The quotient
map identifies these modules with the individual summands
above. Suppose that $S$ is a set of such generators and the
contents of any two distinct members of $S$ have strictly
negative pairing. Then the Lie subalgebra of $\mathfrak u$
generated by $\bigoplus_{w\in S} M_w$ is free on this vector
space.
\end{proposition}
\begin{proof}
The derivation $\partial$ extends to $\s$ by the same
mode-lowering rule on every generator. In each mixed bracket
the coefficients $r,s$ add to $r+s$. Since $\partial$ vanishes
on $\s[0]$, the intersection $\mathfrak u$ is a
$\mathfrak g'$-submodule. Let the full Cartan subalgebra act
on content $d$ by $-\alpha(d)$. This agrees with the action
of the simple coroots and extends the action to $\mathfrak g$.

Each simple $\mathfrak{sl}_2$ acts locally finitely on
$\mathfrak u$. With the other coordinates fixed, Kac's degree formula
\cite[\S1.15]{KacRoot} bounds $d_i$ since $(d,d)\le2$.
The action preserves the mode degree, and each component of
fixed content and degree is finite dimensional. Write $e,f$
for the raising and lowering operators at $i$. If $w$ has
content $d$, its weight at $i$ is $m=-(\epsilon_i,d)\ge0$.
The Serre relation gives $f^{m+1}w=0$. Applying $e$ gives
$f^{m+1}ew=0$, since $[e,f^{m+1}]w=0$ at weight $m$.
On weight $m+2$ the operator $f^{m+1}$ is injective, so
$ew=0$. Thus $w$ is a highest weight vector and
$M_w\simeq L(-\alpha(d))$ by integrability
\cite[Chapter~10]{KacBook}.

The presentation of $\mathfrak b$ is homogeneous in the number
of occurrences of each imaginary simple generator. Words with
one such occurrence, say $w$, span $M_w$ by Jacobi. Words
with at least two span $[\mathfrak u,\mathfrak u]$, since this
space is stable under the real generators. This gives the
formula by Theorem~\ref{thm:cuspidal}. In degree one there
are no such brackets or positive powers of $T$ in $K^-$.

It remains to prove freeness. The real generators together
with $S$ generate the positive half for the corresponding
principal submatrix. Indeed, the inclusion of presentations
has a retraction sending every omitted generator to zero.
Jurisich's decomposition theorem \cite[Theorem~5.1]{Jur}
applies to this submatrix. Its distinct
imaginary simple roots have strictly negative pairings, so
the ideal they generate in this half is free on the direct
sum of their modules under the real generators. These are
precisely the $M_w$ for $w\in S$.
\end{proof}

\begin{theorem}\label{thm:ideal}
Suppose $\Gamma$ is connected and of infinite type. Then $K$
is not finitely generated as a Lie ideal of $\s$, and
$\mathfrak g'[t]$ is not finitely presented as a Lie algebra.
In indefinite type each summand of $K^-[1]$ in
Proposition~\ref{prop:abel} is infinite dimensional and freely
generates a Lie subalgebra. In particular each of $K^-$ and
$K^+$ contains a free Lie algebra on countably many generators
of mode degree one.
\end{theorem}

\begin{proof}
Every connected diagram of infinite type contains an affine
subgraph $\Gamma_0$, possibly after deleting edges as well as
vertices \cite[proof of Theorem~1.11, p.~52]{DDPW}.
Let $Q_0$ be the corresponding subquiver and extend its null
root $\eta$ by zero on the omitted vertices. In affine type
$C^{\rm abs}_{Q_0,m\eta}(q)=q$ for every $m\ge1$
\cite[\S1.2(iii)]{BS}.
Adjoining isolated vertices leaves the cut formula unchanged.
Adding the remaining arrows and applying
Corollary~\ref{cor:cusmono} gives
\[ [q]C^{\rm abs}_{Q,m\eta}\ge [q]C^{\rm abs}_{Q_0,m\eta}=1\qquad(m\ge1). \]
Thus $K^-[1]$ has infinitely many nonzero direct summands as
a $\mathfrak g'$-module by Proposition~\ref{prop:abel}. No
finite set generates this module, since it would lie in a finite
subsum. Yet $K[0]=0$, so the degree-one components of any set
of ideal generators of $K$ must generate $K[1]$ over
$\s[0]=\mathfrak g'$. Projecting onto $K^-[1]$ proves the
first assertion.

The zero modes and the $h_{i,1}$ generate $\s$, since
$\ad h_{i,1}$ raises the index at $i$ with coefficient $\pm2$.
If $\mathfrak g'[t]$ were finitely presented, we could take
the images of these elements as a finite generating set in a
finite presentation. The corresponding relations in $\s$ would
generate $K$ as an ideal, a contradiction.

Suppose now that $\Gamma$ is indefinite. Take a summand $M_w$
of $K^-[1]$. Proposition~\ref{prop:abel} with $S=\{w\}$ gives
freeness. If $M_w$ were finite dimensional, choose a nonzero
homogeneous vector of content $b$ with $|b|$ maximal. Every
simple lowering operator kills this vector, so integrability
gives $Ab\ge0$. But there is a positive vector $d$ with $Ad<0$ by
the proof of Corollary~\ref{cor:kernel}, so
$0\le d^{\mathsf T}Ab=(Ad)^{\mathsf T}b<0$.
Thus $M_w$ has a countably infinite basis. Symmetry gives the
assertion for $K^+$.
\end{proof}

In connected indefinite type we can choose infinitely many of the modules
$M_w$ in distinct degrees so that their direct sum freely
generates a Lie subalgebra.
The \emph{preprojective algebra} $\Pi_Q$ is the path algebra
of the doubled quiver, obtained by adjoining a reverse arrow
$\alpha^*$ to each arrow $\alpha$, modulo the relation
$\sum_{\alpha\in Q_1}[\alpha,\alpha^*]=0$.
Choose a positive integral vector $d$ with $Ad<0$. For $m\ge2$
the vector $md$ lies in the fundamental region. By
\cite[Theorems~1.2 and~8.1]{CB} it is the dimension vector of
a simple $\Pi_Q$-module. Indeed, $(md,md)<0$ excludes
case~(I) of the classification, and divisibility by $m$ excludes
cases~(II) and~(III), which require a coordinate equal to one.
Reflections preserve both the norm and divisibility by $m$. Thus
$C^{\rm abs}_{Q,md}$ is monic of degree $k_m=1-(md,md)/2$
\cite[Lemma~5.1 and Corollary~9.6]{DHS}. Since $(md,nd)<0$
for all $m,n\ge2$, Proposition~\ref{prop:abel} gives a free
Lie subalgebra of $K^-$ on
$\bigoplus_{m\ge2}L(-m\alpha(d))$, with the $m$th summand in
degree $k_m$.

By Theorem~\ref{thm:ideal}, any set of ideal generators must
generate $K[1]$ after projection to degree one. We now show
that in indefinite type this condition suffices for a set
of homogeneous generators.

\begin{theorem}\label{thm:generate}
Suppose $\Gamma$ is connected and of indefinite type.
Then $K$ is generated as a Lie ideal of $\s$ by $K[1]$.
In particular, choose one highest weight vector in each
degree-one summand of Proposition~\ref{prop:abel}. These
vectors and their images under the involution exchanging
$x_{i,r}^+$ and $x_{i,r}^-$ and sending $h_{i,r}$ to
$-h_{i,r}$ generate $K$ as an ideal.
\end{theorem}
\begin{proof}
Let $J$ be the ideal generated by $K[1]$ and write
$\bar{\s}=\s/J$. Suppose the induced map
$\bar{\s}\to\mathfrak g'[t]$ has nonzero kernel. Choose the
least mode degree $k$ in which the kernel is nonzero, so
$k\ge2$. By symmetry the negative half contains a nonzero
kernel component of degree $k$. Choose its content $d$ of
least possible height. The proof of Corollary~\ref{cor:kernel}
gives $(d,d)\le0$ and $Ad\ne0$.

For $x\in\mathfrak g'$ and $0\le r<k$, let $x[r]$ be the
unique lift of $xt^r$ in $\bar{\s}[r]$. Fix $i$ with $d_i>0$
and write $f_i=F_{i,0}$. Since the kernel vanishes in simple
contents, $b=d-\epsilon_i$ is nonzero. For $y$ of content $b$
in the negative half of $\mathfrak g'$, the lift $y[k]$ of
content $b$ is unique as well, by minimality of $|d|$.
The brackets
\[ B_r=[F_{i,r},y[k-r]]\qquad(0\le r\le k) \]
all lift $[f_i,y]t^k$. We show that they coincide and that
their common value depends linearly on $[f_i,y]$ alone.

Write $\mathfrak h'$ for the span of the simple coroots and
abbreviate $\alpha(a)(h)$ to $a(h)$ for a content $a$ and
$h\in\mathfrak h'$. Applying $\ad h[1]$ to
$[F_{i,r},y[k-1-r]]$ gives
\begin{equation}\label{eq:transfer}
 \epsilon_i(h) B_{r+1}+b(h) B_r
        =-[h[1],([f_i,y])[k-1]]\qquad(0\le r<k).
\end{equation}
Indeed the inner bracket is the unique lift of $[f_i,y]t^{k-1}$.
When $r=0$, the term $[h[1],y[k-1]]$ is determined in degree
$k$ by uniqueness of the lift in the smaller content $b$.

The functionals $\epsilon_i$ and $b$ on $\mathfrak h'$ are
linearly independent. Otherwise $Ad=cA\epsilon_i$ for some
$c\in\Q$, and symmetry gives $(d,d)=2c^2$. Thus $c=0$,
contrary to $Ad\ne0$. Since the right side of
\eqref{eq:transfer} is independent of $r$, both $B_{r+1}$
and $B_r$ are constant for $0\le r<k$. The two ranges overlap
because $k\ge2$, so $B_0=\cdots=B_k$.

Choose $h$ with $d(h)\ne0$, independently of $i$ and $y$.
By \eqref{eq:transfer}, the linear map
$z\mapsto -[h[1],z[k-1]]/d(h)$ sends $[f_i,y]$ to $B_r$
for every $r$. By Jacobi, these brackets $B_r$ span the
negative component of $\bar{\s}$ of content $d$ and degree $k$.
The map just constructed therefore surjects onto this component.
Its composite with the projection to $\mathfrak g'[t]$ is
$z\mapsto zt^k$, so the projection is injective there.
This contradicts our choice of $d$.
\end{proof}

In affine type $K[1]$ generates only itself, since $K$ is
central. The formula in Corollary~\ref{cor:kernel} shows
that $K$ has nonzero components in every positive mode degree.

\section{Finite presentations}\label{sec:finite}

We first give finite presentations of $\s$ for all finite
loopless multigraphs. For its quotient $\mathfrak g'[t]$,
Theorem~\ref{thm:ideal} leaves only the finite-type case.
We then replace $\C[t]$ by an arbitrary commutative coefficient
algebra $B$. Theorem~\ref{thm:currentfinite} treats diagrams
with a component of infinite type. Proposition~\ref{prop:finitecoeff}
treats finite type and completes the proof of
Theorem~\ref{thm:introfinite}.

\subsection{A presentation using modes zero and one}

For a simple graph we use a presentation that also lifts to
the Yangian over $\C[\hbar]$. At $\hbar=1$ a short presentation
under additional hypotheses is due to Guay, Nakajima and
Wendlandt \cite[Theorem~2.13]{GNW}.

\begin{proposition}\label{prop:finiteS}
For a simple graph $\Gamma$, the Lie algebra $\s$ is presented
by the generators of indices zero and one, the relations of
Section~\ref{sec:pair} at $\hbar=0$ involving only these
generators, and $(\ad F_{i,1})^3x_{i,0}^+=0$ at each isolated
vertex $i$.
\end{proposition}
\begin{proof}
First let $i$ have a neighbor $j$. We deduce the extra
relation from the relations of indices zero and one. Write
$F=F_{i,1}$, $H=h_{i,1}$ and $H'=h_{j,1}$. Since $H+2H'$
commutes with $H$ and $F_{i,0}$, it commutes with
$F=-[H,F_{i,0}]/2$. Applying $\ad x^+_{j,1}$ to
$(\ad F)^2 F_{j,0}=0$ gives $(\ad F)^2H'=0$. Thus
$(\ad F)^2H=0$, which is the required relation since
$[F,x^+_{i,0}]=-H$.

At a single vertex write $e=x^+_{i,0}$, $f=F_{i,0}$ and
$h=h_{i,0}$. We claim that the relations at this vertex
present $\mathfrak{sl}_2[t]$. Indeed, $e$ and $F_{i,1}$
satisfy the two Serre relations of $\widehat{\mathfrak{sl}}_2$.
By the loop realization \cite[Chapter~7]{KacBook} its positive
half is $\C e\oplus t\mathfrak{sl}_2[t]$, generated by
$e,ft$. Thus the subalgebra on $e,F_{i,1}$ is a quotient of
this half. Its sum with $\C f+\C h$ is closed under brackets
by Jacobi and the prescribed brackets with $e,F_{i,1}$.
This sum contains the other two modes of index one, obtained
by bracketing $F_{i,1}$ twice in succession with $e$.
The composite from the positive affine half to this subalgebra
and then to $\mathfrak{sl}_2[t]$ is its standard embedding.
The images of $f,h$ are independent modulo that half, which
proves the claim.

We may thus use the modes of every index at each individual
vertex. Since $h_{i,1}$ and $h_{j,1}$ commute, the identity
$[h_{i,1},x_{j,r}^\pm]=\pm A_{ij}x_{j,r+1}^\pm$ propagates
from $r=0$ by bracketing with $h_{j,1}$.
For $i\ne j$ the principal submatrix on $i,j$ is invertible.
Linear combinations of $\ad h_{i,1}$ and $\ad h_{j,1}$ can
therefore raise the index at either color while killing the
generators at the other. Applied to the relations of indices
zero and one, these operators give every shift relation and
every mixed bracket between root generators of distinct colors.
They also give the Serre relation with arbitrary innermost
index. Since the outer adjoint operators commute, the shift
relation transfers both outer indices to the innermost letter.

For the remaining Cartan actions let $i\ne j$. Using the
mixed bracket and then the shift relation, we obtain
\begin{align*}
 [h_{i,r},x_{j,s}^+]
 &=-[F_{i,0},[x_{i,r}^+,x_{j,s}^+]]\\
 &=-[F_{i,0},[x_{i,0}^+,x_{j,r+s}^+]]
   =A_{ij}x_{j,r+s}^+.
\end{align*}
The expression $h_{i,r}=[x^+_{i,0},F_{i,r}]$ gives the
opposite sign. Applying both identities to
$h_{j,s}=[x_{j,s}^+,F_{j,0}]$ yields $[h_{i,r},h_{j,s}]=0$.
Thus all defining relations hold.
\end{proof}

\begin{corollary}\label{cor:finiteYangian}
For a simple graph, $Y_\hbar$ is presented over $\C[\hbar]$
by the modes of indices zero and one, the relations of
Section~\ref{sec:pair} involving only these modes and, at
each isolated vertex, the additional relation
\[ (\ad x^-_{i,1})^3x^+_{i,0}=-6\hbar(x^-_{i,1})^2. \]
\end{corollary}
\begin{proof}
Write $F=x^-_{i,1}$. In $Y_\hbar$ we have
$(\ad F)^2x^+_{i,0}=[h_{i,1},F]=-2x^-_{i,2}-\hbar\{h_{i,0},F\}$
and $[F,x^-_{i,2}]=\hbar F^2$. This proves the extra relation.
The map from the algebra so presented to $Y_\hbar$ is an
isomorphism modulo $\hbar$ by Proposition~\ref{prop:finiteS}.
Its cokernel vanishes by induction on degree. Since $Y_\hbar$
is free by Theorem~\ref{thm:pbw}, the kernel also vanishes
modulo $\hbar$, and the same induction applies.
\end{proof}

\subsection{Parallel arrows}

\begin{proposition}\label{prop:finitemulti}
For every finite loopless multigraph the Lie algebra $\s$
is finitely presented.
\end{proposition}
\begin{proof}
It suffices to treat a connected graph. We first assume that
every two columns of $A$ are independent. This excludes only
the double edge on two vertices. Indeed, proportional columns
at $i,j$ must be opposite, with $m_{ij}=2$. The off-diagonal
entries are nonpositive, so neither vertex has another neighbor.

At each vertex start with the finite presentation of
$\mathfrak{sl}_2[t]$ in Proposition~\ref{prop:finiteS}.
For each ordered pair $i\ne j$, write $m=m_{ij}$. Impose
$[x^+_{i,0},F_{j,0}]=0$, the Serre relations of both signs
in mode zero and, for $0\le r\le\max(1,m)$,
\[ [h_{i,r},h_{j,1}]=0,\qquad [h_{i,r},x^\pm_{j,0}]=\pm A_{ij}x^\pm_{j,r}. \]
These are finitely many relations in the chosen generators.
As in Proposition~\ref{prop:finiteS}, bracketing with $h_{j,1}$
gives the Cartan action on all $x^\pm_{j,s}$ in this range
of $r$. By independence of the columns, linear combinations
of the $\ad h_{l,1}$ raise the index at one of the two colors
and annihilate the generators at the other. Hence
$[x^+_{i,r},F_{j,s}]=0$ for all $r,s$, and the Serre
relations hold with arbitrary innermost index.

For the remaining Cartan actions we induct on $r$. Write
$E_a,F_a,H_a$ for the adjoint operators of $x^+_{i,a},F_{i,a},h_{i,a}$,
respectively, and let $v=F_{j,s}$. We have $E_a v=0$ for
all $a$ and $F_0^{m+1}v=0$. For $r>\max(1,m)$ choose
$n=m+1$ positive integers $q_1,\ldots,q_n$ with sum $r$.
We expand $E_{q_n}\cdots E_{q_1}F_0^n v=0$ as a polynomial
in the $H_a$ acting on $v$. The coefficient of $H_r$ is
\[ \prod_{b=2}^n\bigl(-b(b-1)\bigr)=(-1)^{n-1}n!(n-1)!. \]
Indeed, when we commute $E_q$ through $b$ factors $F_a$, each
choice of a single factor gives $H_{q+a}$. Moving this $H$
past a second factor $F_{a'}$ gives $-2F_{q+a+a'}$.
An $E$ reaching a product of $H$'s kills that product applied
to $v$. To end with a single $H$ we must therefore choose a
pair at every step except the last. Each such step contributes $-2\binom b2$.

All other terms involve only $H_a$ with $0<a<r$.
By induction their action on $v$ is the same scalar multiple
of $F_{j,s+r}$ as in $\mathfrak g'[t]$. There we know that
$H_r v=mF_{j,s+r}$ and that $F_{j,s+r}$ is nonzero.
The nonzero coefficient of $H_r$ forces the same identity
in our presentation. Exchanging signs gives the other Cartan
action, and Jacobi gives $[h_{i,r},h_{j,s}]=0$.
Lemma~\ref{lem:descent} now proves the presentation.

It remains to treat the double edge. We identify $\s$ with
the universal central extension of
$L=\mathfrak{sl}_2\otimes\C[z^{\pm1},t]$.
By Corollary~\ref{cor:kernel} and the affine loop realization
\cite[Chapter~7]{KacBook}, both maps in
$\s\to\mathfrak g'[t]\to L$ are central extensions. Moreover,
$\s$ is perfect by the action of the $h_{i,0}$ and the mixed
brackets. The composite is therefore central. Indeed, each
element of its kernel brackets into the center of $\s$ and
hence commutes with $[\s,\s]=\s$. By universality there is
a homomorphism from the universal central extension of $L$
to $\s$. Its image surjects modulo the central kernel, so
it contains $[\s,\s]$ and is all of $\s$.

Grade $L$ by the exponents of $z$ and $t$. On $\s$ the first
degree is the coefficient of the affine simple root, and the
second is the mode degree. Uniqueness of the homomorphism
makes it equivariant for both scaling actions.
By Kassel's description \cite{Kassel}, the central kernel over
$L$ of the universal extension is the space of differentials
modulo exact forms. In bidegree $(a,r)$ this space has dimension
one for $r>0$ and for $(a,r)=(0,0)$, and is zero otherwise.
Indeed, the forms $z^at^r\,dz/z$ and $z^at^{r-1}\,dt$ are
subject to the relation $d(z^at^r)=0$, with the second form
absent at $r=0$. All these dimensions occur in $\s$. For
$a=0$ the affine central element times $t^r$ lifts to the
kernel. For $a\ne0$ and $r>0$ the kernel contains a nonzero
component of root degree $a\eta$, where $\eta$ is the null root,
by Corollary~\ref{cor:kernel} and the affine formula
$C^{\rm abs}_{Q,|a|\eta}(q)=q$ used in Theorem~\ref{thm:ideal}.
Thus the surjection is an isomorphism. The proof of
Proposition~\ref{prop:finitecoeff} below verifies the
finite presentation criterion of \cite[Proposition~4.1]{MZZ}
for this universal central extension.
\end{proof}

\begin{corollary}\label{cor:finite}
For a symmetric generalized Cartan matrix of finite size,
$\mathfrak g'[t]$ is finitely presented as a Lie algebra if and
only if the matrix is of finite type.
\end{corollary}
\begin{proof}
In finite type, Belliard and Regelskis give a finite
presentation in degrees zero and one \cite[Proposition~3.1]{BR}.
Here the result also follows from Proposition~\ref{prop:finiteS},
since $K=0$ by Corollary~\ref{cor:kernel} and Kac's degree
formula. For a connected diagram of infinite type the assertion
is Theorem~\ref{thm:ideal}. For a disconnected diagram the
current algebra is a finite direct sum. A finite presentation
of the sum induces one on each summand by setting
a finite generating set of the other summands equal to zero.
Conversely one combines the presentations and adds the
commutation relations between generators of distinct summands.
\end{proof}

\subsection{General coefficient algebras}

The obstruction in degree one persists over the \emph{dual
numbers} $\C[t]/(t^2)$ and rules out even a homological
finiteness property. Recall that a Lie algebra $L$ is of
\emph{type $\mathrm{FP}_2$} if the trivial $U(L)$-module
admits a projective resolution with finitely generated terms
in degrees zero, one and two. Such an algebra is finitely
generated. For $L=F/R$ with $F$ free on a finite set, type
$\mathrm{FP}_2$ is equivalent to finite generation of the
\emph{relation module} $R/[R,R]$ over $U(L)$ under the
adjoint action \cite[Lemmas~2.3 and~2.4]{KMP}.

\begin{theorem}\label{thm:currentfinite}
Suppose $\Gamma$ has a component of infinite type. For a nonzero
commutative unital $\C$-algebra $B$, let $L=\mathfrak g'\otimes_\C B$.
The following conditions are equivalent.
\begin{enumerate}
\item The Lie algebra $L$ is finitely presented.
\item The algebra $U(L)$ is finitely presented as a unital
associative $\C$-algebra.
\item The Lie algebra $L$ is of type $\mathrm{FP}_2$.
\item The algebra $B$ is a finite product of copies of $\C$.
\end{enumerate}
\end{theorem}
\begin{proof}
Interpreting Lie brackets as commutators gives (1)$\Rightarrow$(2).
For (2)$\Rightarrow$(3) choose a finite presentation of $U(L)$
with generators $x_1,\ldots,x_n$ of augmentation zero.
Group the words in each defining relation by their last
letter, writing the relation as $\sum_i r_i x_i$.
The resulting vectors $(r_i)_i$, with entries taken in $U(L)$,
generate the kernel of the left module map
$U(L)^n\to U(L)$ sending the $i$th basis vector to $x_i$.
Indeed, any element of the kernel lifts to a relation in the
free algebra. Left multiples of defining relations give left
multiples of the corresponding vectors, and right multiples
by nonempty words give zero vectors in $U(L)^n$.
The cokernel is the trivial module, so we obtain a free
resolution of finite rank through degree two.

To prove (3)$\Rightarrow$(4) we first rule out the dual numbers.
Let $J$ be the kernel of the composite
$\s\xrightarrow{\varphi}\mathfrak g'[t]\to
\mathfrak g'[t]/t^2\mathfrak g'[t]$. Then
$J[0]=0$ and $J[1]=K[1]$. Choose a surjection from a free Lie
algebra of finite rank onto $\s$, using
Proposition~\ref{prop:finitemulti}. The relation module
of the composite surjection onto $\s/J$ maps onto $J/[J,J]$.
The latter starts in degree one with $K[1]$. A finite set of
module generators would therefore generate $K[1]$ over
$U(\mathfrak g')$ after projection to degree one. Projecting
further to an infinite-type component contradicts the proof of
Theorem~\ref{thm:ideal}, since the other components act trivially.
Thus $\s/J$ is not of type $\mathrm{FP}_2$.

Suppose now that $L$ is of type $\mathrm{FP}_2$.
The coefficients of finitely many Lie generators generate
$B$ as a $\C$-algebra, since brackets multiply coefficients.
In particular $B$ is Noetherian. For any ideal
$I_0=(b_1,\ldots,b_r)$ of $B$, choose Lie generators
$x_1,\ldots,x_s$ of $\mathfrak g'$. Then the $x_i\otimes b_j$
generate $\mathfrak g'\otimes I_0$ as an ideal. Bracketing
with $\mathfrak g'\otimes1$ gives $\mathfrak g'\otimes b_j$,
and a further bracket with $L$ gives
$\mathfrak g'\otimes Bb_j$ since $\mathfrak g'$ is perfect.

Consequently $\mathfrak g'\otimes(B/I_0)$ is also of type
$\mathrm{FP}_2$. To see this, write $L=F/R$ with $F$ free of
finite rank, and let $S$ be the inverse image of the ideal
in $F$. In $S/[S,S]$ the image of $R$ is a quotient of
$R/[R,R]$. Its module generators together with lifts of
the $x_i\otimes b_j$ generate $S/[S,S]$ over $U(F/S)$.

Every maximal ideal $\mathfrak m$ of $B$ has residue field
$\C$ by the Nullstellensatz. A nonzero linear functional
$\ell$ on $\mathfrak m/\mathfrak m^2$ would give a surjection
from $B$ to the dual numbers by sending $c+x$ to
$c+t\ell(x+\mathfrak m^2)$ for $c\in\C$ and $x\in\mathfrak m$.
We have excluded this quotient. Hence $\mathfrak m=\mathfrak m^2$,
and Nakayama's lemma gives $\mathfrak m B_{\mathfrak m}=0$.
It follows that $B$ is reduced and zero-dimensional, hence
a finite product of copies of $\C$.

Finally, if $B$ is a finite product of copies of $\C$, then
$L$ is a finite direct sum of copies of $\mathfrak g'$.
Taking the Chevalley--Serre relations in each copy and imposing
commutativity between generators of distinct copies proves (1).
\end{proof}

Write $\Omega^1_{B/\C}$ for the K\"ahler differentials and
$dB$ for the subspace of exact forms.

\begin{remark}
For a connected diagram of indefinite type, second homology
with trivial coefficients does not detect the obstruction in
Theorem~\ref{thm:currentfinite}. In fact
\[ H_2(\mathfrak g'\otimes_\C B,\C)\simeq \Omega^1_{B/\C}/dB, \]
which vanishes for both $\C[t]$ and $\C[t]/(t^2)$.

Indeed, Hu, Pei and Liu \cite[Theorems~3.5 and~4.18(3)]{HPL}
give $H^1(\mathfrak g',(\mathfrak g')^*)=0$. By duality
$H_1(\mathfrak g',\mathfrak g')$ vanishes, as does its quotient
$H_2(\mathfrak g',\C)$. Since $\mathfrak g'$ is perfect, we
may apply \cite[Corollary~B.6 and Remark~B.7]{Cornulier} with
the trivial grading. We obtain
\[ H_2(\mathfrak g'\otimes_\C B,\C)\simeq HC_1(B)\otimes (S^2\mathfrak g')_{\mathfrak g'}, \]
where $HC_1$ denotes first cyclic homology and the subscript
denotes coinvariants for the adjoint action. The dual of the
second factor consists of invariant symmetric bilinear forms.
By perfectness they vanish on the center in either argument.
The space of such forms on the central quotient has dimension
one \cite[proof of Theorem~4.18(3)]{HPL}.

Finally, the map
$a\wedge b\mapsto a\,db$ identifies $HC_1(B)$ with
$\Omega^1_{B/\C}/dB$. Its inverse sends $a\,db$ to the class
of $a\wedge b$, since the cyclic relation
$ab\wedge c+bc\wedge a+ca\wedge b=0$ gives the Leibniz rule
and implies $1\wedge b=0$.
\end{remark}

\subsection{The finite-type criterion}

\begin{proposition}\label{prop:finitecoeff}
Let $\mathfrak g$ be a nonzero finite-dimensional semisimple
complex Lie algebra and let $B$ be a nonzero commutative
unital $\C$-algebra. The following are equivalent.
\begin{enumerate}
\item $\mathfrak g\otimes_\C B$ is finitely presented.
\item $U(\mathfrak g\otimes_\C B)$ is finitely presented as a
unital associative $\C$-algebra.
\item $\mathfrak g\otimes_\C B$ is of type $\mathrm{FP}_2$.
\item $B$ is finitely generated and
$\Omega^1_{B/\C}/dB$ is finite dimensional over $\C$.
\item $B$ is finitely generated, has Krull dimension at most
one and has finite-dimensional nilradical.
\end{enumerate}
\end{proposition}
\begin{proof}
The implications (1)$\Rightarrow$(2)$\Rightarrow$(3) and
finite generation of $B$ under (3) follow as in
Theorem~\ref{thm:currentfinite}. Tensoring the projective
resolution with the trivial module also gives finite-dimensional
second homology. By Kassel's
description of the universal central extension \cite{Kassel},
this homology is one copy of $\Omega^1_{B/\C}/dB$ for each
simple summand of $\mathfrak g$. Here we use perfectness
to exclude cross terms for a direct sum.

For (4)$\Rightarrow$(1) it suffices to treat a simple summand.
We first show that for every finitely generated $B$ the
universal central extension of $L=\mathfrak g\otimes_\C B$
is finitely presented. We use the criterion of Mart\'inez,
Zelmanov and Zhang \cite[Proposition~4.1]{MZZ}.
Choose a Cartan element $h$ on which all simple roots take
value one. The eigenspaces $L_i$ of $\ad(h\otimes1)$ give
a finite $\Z$-grading. The degree-zero space is the Cartan
subalgebra tensored with $B$ and is spanned by brackets of
opposite nonzero eigenspaces.

Choose a finite-dimensional generating subspace $W\subset B$
containing $1$, and let $W^2$ be the span of its pairwise
products. For the two subspaces and the bilinear map in the
criterion we take
\[ V=h\otimes W,\qquad \widetilde V=h\otimes W^2,\qquad f(h\otimes a,h\otimes b)=h\otimes ab. \]
Both subspaces are abelian and $[V,L_0]=0$. On $L_i$ for
$i\ne0$, the operator $\ad(h\otimes a)$ is multiplication by
$ia$. Hence $\ad(v)\ad(w)=i\ad(f(v,w))$ for $v,w\in V$, and
constant root vectors generate $L_i$ under the action of
$\ad(V)$. This verifies the criterion. Under (4) the central
kernel is finite dimensional. Killing a basis of that kernel
adds only finitely many relations and gives $L$.

It remains to prove (4)$\Leftrightarrow$(5). Assume (4) and
let $\mathfrak q$ be a nonmaximal prime of $B$. Write $K$
for its residue field
and $\mathfrak m$ for the maximal ideal of $B_{\mathfrak q}$.
Choose $x\in B$ whose image in $K$ is transcendental. Then
$dx\ne0$ in $\Omega^1_{K/\C}$. If $dx,dy$ were independent in
$\Omega^1_{B/\C}\otimes_B K$ for some $y\in B$, the classes of
$x^a\,dy$ for $a\ge1$ would be linearly independent modulo
$dB$. Indeed, their exterior derivatives have images
$a x^{a-1}dx\wedge dy$ over $K$, independent over $\C$.
Thus the cotangent space formula in characteristic zero
\cite[Tag~00TV]{Stacks} gives
\[ 1=\dim_K(\Omega^1_{B/\C}\otimes_B K)=\operatorname{trdeg}_{\C}K+\dim_K\mathfrak m/\mathfrak m^2. \]
Hence $\operatorname{trdeg}_{\C}K=1$ and $B_{\mathfrak q}$
is a field by Nakayama's lemma. Thus every nonmaximal prime
is minimal and the nilradical vanishes after localization
there. It follows that $\dim B\le1$ and that the nilradical,
a finite module supported on a zero-dimensional closed subset,
is finite dimensional over $\C$.

Conversely, assume (5) and write $B_{\rm red}$ for the
reduced quotient. The kernel of the natural surjection
$\Omega^1_{B/\C}\to\Omega^1_{B_{\rm red}/\C}$ is a finite
module supported on the finitely many points where the
nilradical is nonzero. It is therefore finite dimensional.
For a reduced affine curve the differentials modulo exact
forms are finite dimensional by Bonnet \cite[Theorem~0.2]{Bonnet}.
Isolated reduced points contribute zero. This proves (4).
\end{proof}

\section{Simultaneous evaluation of BPS classes}\label{sec:simultaneous}

Let $Q$ be an arbitrary finite quiver and let $\mathfrak p$
be the BPS Lie algebra of its tripled quiver. We will identify
$\mathcal I$ with $\mathfrak p/[\mathfrak p,\mathfrak p]$
without choosing bases of simple generators. We do this by
evaluating each BPS class at all tuples of partitions of its
dimension vector. For a loopless quiver this evaluation
intertwines the BPS bracket and $[\ ,\ ]_*$. In the presence
of loops, a part of a partition can contain roots from both
factors of a shuffle product. Each such part contributes a
derivative to the bracket. The cut formula for the cobracket
is unchanged.

\subsection{Evaluation on all partitions}

We use the polynomial realization of Jindal and Negu\c{t}
\cite[Theorems~3.5 and~3.17]{JN} with the conventions of
\cite[\S\S8--9]{Fei}. Let $Q_1$ be the arrow set of $Q$.
Take independent equivariant parameters $\hbar$ and
$u_\alpha$ for $\alpha\in Q_1$. Give each original arrow
$\alpha$, its reverse $\alpha^*$ and each additional loop
$\omega_i$ of the tripled quiver the respective weights
$-u_\alpha$, $u_\alpha-\hbar$ and $\hbar$. These weights
satisfy the geometric assumption \cite[(29)]{JN}. We use the
full BPS Lie algebra, with no nilpotency condition on the
$\omega_i$.

In dimension $d\ne0$ the equivariant BPS space is a module
over the polynomial ring in the parameters. Its elements are
polynomials $E$ in the parameters and the Chern roots
$\xi_{i,p}$, $1\le p\le d_i$, symmetric in the roots of each
color. Let $\mathfrak m$ be the ideal generated by all
parameters. The ordinary BPS space $\mathfrak p_d$ is the
quotient of the equivariant module by its product with
$\mathfrak m$. For a representative $E$ write
\[ N_E=E/\hbar^{|d|-1},\qquad S_Q(d)=\sum_{\alpha:i\to j}d_i d_j. \]
Taking the partition into singletons in
\cite[Theorem~3.17, (119)]{JN} shows that $N_E$ is a
polynomial. We assign polynomial degree one to all roots and
parameters. A class of cohomological degree $-2k$ has a
representative $E$ of degree $S_Q(d)-k$
\cite[\S8.2]{Fei}.

On the set of roots consider the graph with $m_{ij}$ edges
between roots of distinct colors $i,j$ and $2g_i$ edges
between distinct roots of color $i$. The cases of one and two
groups in \cite[(118)]{JN} show that $N_E$ is translation
invariant and that translating a proper nonempty subset of
the roots gives degree at most the size of the corresponding
cut minus one.

At each color we may group the roots into \emph{strings}
$x,x+\hbar,\ldots,x+(a-1)\hbar$ of length $a$ with initial
term $x$. For an arrow $\alpha:i\to j$ and strings of
lengths $a,b$ with initial terms
$x,y$ at $i,j$, respectively, define
\[ B_\alpha(a,x;b,y)=\prod_{c\in\Z}(y-x+c\hbar-u_\alpha)^{\max(0,\min(a,b,c+a-1,b-c))}. \]
This finite product has degree $ab-\min(a,b)$
\cite[(8.9)]{Fei}. By the \emph{equivariant wheel condition}
\cite[(119)]{JN}, evaluating $N_E$ on the strings gives a
polynomial divisible by the product of these factors over all
arrows and all pairs of strings at their ends. For a loop we
use ordered pairs, including each string paired with itself.

Set $\hbar$ and the parameters of the arrows between distinct
vertices to zero, leaving the loop parameters independent.
Denote the resulting polynomial by $N_E^\circ$. Define
\begin{align*}
 L_i(z)&=\prod_{\alpha:i\to i}(z^2-u_\alpha^2),
 & \sigma_d&=(-1)^{\sum_i(1-g_i)\binom{d_i}{2}},\\
 H_d(\xi)&=\prod_{\substack{\alpha:i\to j\\i\ne j}}\prod_{\substack{1\le p\le d_i\\1\le t\le d_j}}
        (\xi_{i,p}-\xi_{j,t})
       \prod_i\prod_{p<t} L_i(\xi_{i,p}-\xi_{i,t}).
\end{align*}
For a tuple $\lambda$ as in Section~\ref{sec:cuts} we define
$\Phi_\lambda(E)$ in two steps. In the fraction
$\sigma_d N_E^\circ/H_d$ set the $l_p$ roots belonging to
each part $p$ equal to $x_p$. Then set the loop parameters
to zero. This order allows us to cancel the factors $L_i(0)$
before they vanish.

\begin{proposition}\label{prop:simultaneous}
The maps $\Phi_\lambda$ induce a graded vector space isomorphism
\[ \Phi_d:\mathfrak p_d\xrightarrow{\ \sim\ }\bigoplus_{d(\lambda)=d}\mathcal R_\lambda. \]
\end{proposition}
\begin{proof}
For a part of size $a$ at $i$, the denominator contains
$L_i(0)^{\binom a2}$ from pairs of roots in the part. Up to
sign this is the wheel factor for the string paired with
itself at $\hbar=0$. The equivariant wheel condition lets
us cancel all these factors simultaneously. The remaining
denominators are nonzero for generic $x_p$ when the parameters
vanish. Thus $\Phi_\lambda$ is defined on the equivariant
module and kills every multiple of a parameter, so it descends
to $\mathfrak p_d$.

We check that the image lies in $\mathcal R_\lambda$. Symmetry
within types and simultaneous translation invariance follow
from the corresponding properties of $N_E$. On translating
a proper nonempty set of parts, the degree of $H_d$ in the
translation parameter equals the cut size in the graph on
the original roots. The bound on $N_E$ therefore gives the
required decay. For parts of distinct colors $i,j$ and
lengths $a,b$, the denominator has order $m_{ij}ab$ along
the common diagonal. The wheel factors cancel
$m_{ij}(ab-\min(a,b))$ powers, leaving pole order at most
$m_{ij}\min(a,b)$. This also proves the wheel conditions
of Section~\ref{sec:cuts}. Indeed, to set $a$ variables of a
real color equal, we may first group their roots into a
string and then specialize $\hbar$ to zero. There are no
denominator factors between roots of that color.

Now consider two parts of the same imaginary color $i$ of
sizes $a\ge b$. Write $g=g_i$ and $m=a+b$. The wheel factors
alone bound the pole order by $2gb$. We need the sharper
bound $2(g-1)b$. To gain the remaining $2b$ powers we vary
the lengths of the two strings.

Return to $N_E$ with all parameters independent. Evaluate all
other roots on their prescribed strings and divide out the
wheel factors for each of those strings paired with itself.
The result is a symmetric polynomial in the $m$ free roots.
Indeed, we can first treat these roots as singletons. For
every grouping of the free roots the factors removed still
occur in the full wheel divisor, so the quotient satisfies
the wheel conditions involving just these roots.

Write the $m$ roots as displacements from an independent
origin $Z$. Give their displacements, $\hbar$ and the loop
parameters at $i$ degree one, and all other variables degree
zero. Evaluation on strings preserves this grading if
their initial terms are also measured from $Z$. The wheel divisor for the $m$
roots is homogeneous, so the divisibility holds separately
in each degree.

Consider a homogeneous component whose evaluation on lengths
$a,b$ is nonzero. Choose the least $0\le s\le b$ for which
the evaluation on lengths $m-s,s$ is nonzero, interpreting
$s=0$ as a single string. For $s>0$ and initial terms $x,y$, the
evaluation has the additional \emph{merging factor}
\cite[Lemma~5.38]{MW}
\[ \prod_{j=1}^{s}(y-x+j\hbar)(y-x-(m-2s+j)\hbar). \]
Indeed, on either hyperplane for $j$ the same roots form
strings of lengths $m-s+j,s-j$. By minimality the evaluation
there vanishes. The linear factors are distinct and relatively
prime to the wheel divisor, whose factors involve independent
loop parameters. The two strings paired with themselves
contribute degree $g((m-s)(m-s-1)+s(s-1))$. The two orders
of pairing them with each other add $2g((m-s)s-s)$.
Including the merging factor, we obtain the degree bound
(valid also for $s=0$)
\[ g\bigl(m(m-1)-2s\bigr)+2s\ge gm(m-1)-2(g-1)b. \]

Return to lengths $a,b$ and divide out the factors for each
of the two strings paired with itself. Their total degree is
$g(a(a-1)+b(b-1))$. After this division every surviving
component has degree at least $2gab-2(g-1)b$. Setting the
parameters to zero and the initial terms to $Z,Z+t$ leaves $t$ as
the only variable of positive degree. The numerator therefore
vanishes to order at least $2gab-2(g-1)b$ in $t$. As the
denominator between the parts has order $2gab$, the pole
order is at most $2(g-1)b$.

The degree of $H_d$ is $S_Q(d)-\sum_i g_i d_i$. Thus a
nonzero fraction from a class of degree $k$ has ordinary degree
\[ 1-|d|+\sum_i g_i d_i-k=\beta_\lambda+1-n_\lambda-k, \]
as required by \eqref{eq:graphdegree}.

To prove bijectivity, choose a total order on the tuples in
which larger tuples in dominance order come first. Here
dominance is tested at each vertex by comparing the sums of
the first $r$ parts for every $r$. Filter the equivariant BPS
module by successive intersections of the kernels of the
string evaluations in that order. By \cite[Theorem~4 and
\S9.1]{Fei} the successive quotients are free over the
parameter ring. Thus the short exact sequences split and
pass to exact sequences on setting the parameters to zero.

The map $\Phi_\lambda$ vanishes on the kernel of string
evaluation at $\lambda$. On the corresponding successive
quotient the evaluation of $N_E$ is the product of the wheel
and merging factors and the divided polynomial of
\cite[\S8.3]{Fei}. After cancellation and specialization,
the ratio of these factors to $H_d$ is $\pm1/D_\lambda$.
Indeed, for distinct colors the remaining exponent in the
denominator is $m_{ij}\min(a,b)$, and for two parts of the
same imaginary color the merging factor reduces $2g_i\min(a,b)$
to $2(g_i-1)\min(a,b)$. Hence the diagonal map is the
isomorphism of \cite[Theorem~4]{Fei} followed by division by
$D_\lambda$ and multiplication by a sign. The simultaneous
map is triangular with invertible diagonal maps.
\end{proof}

\subsection{The bracket in evaluation coordinates}

By Proposition~\ref{prop:simultaneous}, $\Phi=\bigoplus_d\Phi_d$
identifies the BPS space with $\mathcal R$. Write $[\ ,\ ]_\Phi$
for the bracket transported by $\Phi$. Define $\mathcal F_r\mathcal R$ to be the
sum of $\mathcal R_\lambda$ over tuples with at most $r$
parts at imaginary vertices. In the dominance filtration of
\cite[\S9.2]{Fei} the induced bracket adds corresponding
parts, padding with zeros. We will see that the bracket on
the associated graded space for $\mathcal F$ takes the
multiset union of the parts.

Fix classes $E\in\mathfrak p_d$, $E'\in\mathfrak p_e$ and a
tuple $\lambda$ of dimension $d+e$. Split each part $l_p$
as $r_p+s_p$ with $r_p,s_p\ge0$ and require
$\sum_p r_p\epsilon_{i_p}=d$. The positive $r_p$ and $s_p$,
with their colors, give tuples $\mu$ and $\nu$ of dimensions
$d$ and $e$. Write $R=\Phi_\mu(E)$ and $S=\Phi_\nu(E')$,
using the variable $x_p$ for each nonzero piece of $l_p$.
We call a part \emph{shared} if $r_ps_p>0$. For the splitting
$r=(r_p)_p$, $s=(s_p)_p$ define
\begin{equation}\label{eq:shared}
\begin{aligned}
 B_{r,s}(R,S)=\prod_p\binom{l_p}{r_p}\Bigg(&RS\sum_{p\ne t}
        \frac{-A_{i_pi_t}r_p s_t}{x_p-x_t}\\
  &+\sum_{p:\,r_p s_p>0}
  \left(r_pR\frac{\partial S}{\partial x_p}
              -s_pS\frac{\partial R}{\partial x_p}\right)\Bigg).
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:geometriccuts}
The $\lambda$-coordinate of $\Phi([E,E'])$ is the sum of
\eqref{eq:shared} over all splittings of $\lambda$ as above.
The bracket $[\ ,\ ]_\Phi$ preserves $\mathcal F$ and induces
$[\ ,\ ]_*$ on the associated graded space under the natural
identification with $\mathcal R$.

There is a unique Lie isomorphism
$(\mathcal R,[\ ,\ ]_*)\ \longrightarrow\ \mathfrak p$
whose restriction to $\mathcal I$ is $\Phi^{-1}|_{\mathcal I}$.
In particular the composite of this restriction with the
abelianization map identifies $\mathcal I$ with
$\mathfrak p/[\mathfrak p,\mathfrak p]$. If $Q$ is loopless,
the isomorphism on all of $\mathcal R$ is $\Phi^{-1}$.
\end{theorem}

\begin{proof}
Choose equivariant representatives of $E,E'$, denoted by the
same letters, and first take all roots distinct. The shuffle
product of \cite[\S2.3]{JN} sums over assignments of roots to
the two factors. Following \cite[\S9.2]{Fei}, we twist it by
the sign $(-1)^{\sum_i d_i e_i-\sum_{\alpha:i\to j}d_i e_j}$.
Let $\overline Q$ be the double of $Q$, and set
$u_{\alpha^*}=\hbar-u_\alpha$ for the reverse arrow $\alpha^*$.
For a root of color $i$ assigned to $E$ and a root of color
$j$ assigned to $E'$, write $z$ for the first root minus
the second. The corresponding shuffle factor before the twist is
\[ \left(1-\frac{\hbar}{z}\right)^{\delta_{ij}}\prod_{\alpha:i\to j\text{ in }\overline Q}(-z-u_\alpha). \]

BPS cohomology is even, so its bracket is the ordinary
commutator for the twisted product. We compare the two orders
of multiplication for a fixed assignment. After substituting
$E=\hbar^{|d|-1}N_E$ and $E'=\hbar^{|e|-1}N_{E'}$, normalization
in dimension $d+e$ leaves a single division by $\hbar$.

Set the parameters of the arrows between distinct colors to
zero. For $i\ne j$, after the twist, each original arrow
$i\to j$ contributes $z$ and $z-\hbar$ to the two orders
$EE'$ and $E'E$, respectively. Each arrow $j\to i$ contributes
$-z-\hbar$ and $-z$. For $i=j$ the first order gives
\[ (-1)^{1-g_i}(1-\hbar/z)\prod_{\alpha:i\to i}(z+u_\alpha)(z+\hbar-u_\alpha), \]
and the other order replaces $z$ by $-z$. Thus the two products
of twisted factors agree at $\hbar=0$. Their common value is
$\bigl(H_{d+e}/(H_d H_e)\bigr)(\sigma_d\sigma_e/\sigma_{d+e})$,
where $H_d,H_e$ use the roots assigned to the respective
factors. Consequently the derivatives of $N_E,N_{E'}$ cancel
in the commutator. The difference of the logarithmic
derivatives of the two products with respect to $\hbar$ at
zero is a sum over pairs of roots assigned to different
factors. The contribution of each pair is
\[ K_{ij}(z)=\frac{m_{ij}}{z}\quad(i\ne j),\qquad K_{ii}(z)=\frac{L_i'(z)}{L_i(z)}-\frac{2}{z}. \]
Multiplication by $\sigma_{d+e}/H_{d+e}$ therefore leaves the
product of the fractions $\sigma_d N_E^\circ/H_d$ and
$\sigma_e N_{E'}^\circ/H_e$ times the sum of these kernels.

For a fixed splitting $r,s$, there are
$\prod_p\binom{l_p}{r_p}$ assignments of roots within the
parts. We average over these assignments and multiply by
their number at the end. Keep the loop parameters independent
while letting the roots in each part coincide. The two
fractions are then regular for generic $x_p$. For distinct
parts $p,t$, setting the loop parameters to zero gives
$K_{ij}(z)=-A_{ij}/z$, where $i=i_p$, $j=i_t$ and
$z=x_p-x_t$. There are $r_p s_t$ pairs with the first root
in $p$ and the second in $t$. This gives the first sum of
\eqref{eq:shared}.

At a shared part $p$ of color $i$, the term $L_i'/L_i$
vanishes at $z=0$. To handle $-2/z$, pair each assignment
with the one obtained by exchanging the two roots.
The resulting difference quotient is regular along their
diagonal. As in \eqref{eq:derivative}, symmetry in the
$r_p$ roots of the first factor and the $s_p$ roots of the
second turns the difference quotient into
\[ \frac{S}{r_p}\frac{\partial R}{\partial x_p}-\frac{R}{s_p}\frac{\partial S}{\partial x_p} \]
after specialization. Differentiation with respect to $x_p$
commutes with setting the loop parameters to zero, since the
factors we canceled for a string paired with itself are
independent of $x_p$. There are $r_p s_p$ pairs per assignment,
and the average counts each exchange twice. Multiplication by
$-2r_ps_p/2$ gives the summand for $p$ in the second sum of
\eqref{eq:shared}. This proves the formula.

Only parts at imaginary vertices can be shared. Each shared
part decreases the number of imaginary parts by one relative
to the total for $\mu$ and $\nu$. With no shared part the
binomial coefficients are one, and summing over these
splittings gives exactly \eqref{eq:sharp}. This proves the
assertion on the associated graded bracket. In particular,
the two brackets agree whenever one factor is a real
singleton, and they agree everywhere if $Q$ is loopless.

It follows that the generators in $\mathcal I$ satisfy the
real Serre relations for $[\ ,\ ]_\Phi$. Orthogonal imaginary
generators commute by the support and degree argument after
Lemma~\ref{lem:primitive}. By Theorem~\ref{thm:cuspidal} there
is a unique Lie homomorphism from $(\mathcal R,[\ ,\ ]_*)$
to $(\mathcal R,[\ ,\ ]_\Phi)$ fixing $\mathcal I$ pointwise.
To see that it preserves $\mathcal F$, choose generators
homogeneous in the tuple grading. The bracket $[\ ,\ ]_*$
adds the numbers of imaginary parts, so every element in
$\mathcal F_r$ is a sum of Lie words in these generators
with at most $r$ imaginary parts in total. Each such word
remains in $\mathcal F_r$ when evaluated with $[\ ,\ ]_\Phi$.
The induced homomorphism on associated graded algebras fixes
all generators and is therefore the identity. The filtration
is finite in each content, so the homomorphism is an
isomorphism. Composing with $\Phi^{-1}$ proves the theorem.
\end{proof}

\begin{corollary}\label{cor:simcut}
The bracket $[\ ,\ ]_\Phi$ satisfies \eqref{eq:compatibility}
with the same cobracket $\delta$. The Lie isomorphism
$J:(\mathcal R,[\ ,\ ]_*)\to(\mathcal R,[\ ,\ ]_\Phi)$
fixing $\mathcal I$ pointwise satisfies
$\delta J=(J\otimes J)\delta$. In particular, for
$\mathfrak b_Q=\ker(\partial:\mathfrak a_Q\to\mathfrak a_Q)$
there is a natural perfect pairing in each content and degree
between the abelianizations of $\mathfrak b_Q$ and $\mathfrak p$.
\end{corollary}
\begin{proof}
Fix $R\in\mathcal R_\mu$, $S\in\mathcal R_\nu$ of contents
$d,e$. In the sum of \eqref{eq:shared} over splittings giving
$\mu,\nu$, translate the variables on one side of a cut by
$u$. Differentiation with respect to $x_p$ commutes with taking
the coefficient of $u^{-1}$. If the cut splits both $\mu$
and $\nu$, the product and its derivative terms are
$O(u^{-2})$. Suppose the cut splits only $\mu$. The factor
$R$ and its derivatives are $O(u^{-1})$, so in the first sum
only pairs on the side containing $\nu$ can contribute.
All shared parts are on that same side, and the binomial
coefficients on the opposite side are one. Thus the surviving
splittings give exactly $-\ad_S\delta R$, with the adjoint
action taken for $[\ ,\ ]_\Phi$. Similarly, cutting only
$\nu$ gives $\ad_R\delta S$. If neither tuple is split,
they lie on opposite sides with no shared part. As in
\eqref{eq:sharp}, the contribution is $-(d,e)R\wedge S$.
This proves \eqref{eq:compatibility}.

Both $\delta J$ and $(J\otimes J)\delta$ vanish on
$\mathcal I$. Since $J$ is a Lie homomorphism preserving
content, compatibility for the two brackets gives their
equality by induction on bracket length.

Finally, Theorem~\ref{thm:allmodes} identifies $\mathfrak b_Q$
with the restricted dual of $(\mathcal R,\delta)$.
The annihilator of its brackets is $\ker\delta=\mathcal I$.
Theorem~\ref{thm:geometriccuts} identifies this space with
the abelianization of $\mathfrak p$ via $\Phi^{-1}$.
\end{proof}

\begin{example}
Take one loop at $i$ and two arrows from $i$ to a real vertex
$j$. Let $R$ be the constant $1$ in dimension $\epsilon_i$,
and take $S=1/(x-y)$ in dimension $\epsilon_i+\epsilon_j$,
where $x$ has color $i$ and $y$ has color $j$. In the component with one part of
size two at $i$, the bracket $[R,S]_\Phi$ is
\[ 2\left(\frac{2S}{x-y}+\frac{\partial S}{\partial x}\right)=\frac{2}{(x-y)^2}. \]
The bracket $[R,S]_*$ has only the component with two parts
of size one at $i$. Thus the passage to the associated graded
bracket in Theorem~\ref{thm:geometriccuts} is necessary.
\end{example}

\section{The nilpotent cohomological Hall algebra}\label{sec:hall}

We use the character formula of Theorem~\ref{thm:allmodes}
to present the nilpotent cohomological Hall algebra of a
loopless quiver over the full ring of equivariant parameters.
For a simple graph the quadratic and Serre relations suffice.
For a pair of vertices joined by $m>1$ edges, divided differences
give $m-1$ further families of relations in each direction.
In Sections~\ref{sec:parallel} and~\ref{sec:hallfull} we compare
this presentation with the one in
\cite[Definition~II.4.1 and Conjecture~II.6.5]{DPSSV}.

For a one-parameter action defined by a normal weight function,
Varagnolo and Vasserot \cite[Theorem~C.1]{VVHall} give a
surjection from a Yangian half to the nilpotent cohomological
Hall algebra. They also state injectivity in finite type and
in affine type outside the $A^{(1)}$ series. For the two-parameter affine
Yangian, see the PBW theorem and the comparison with the Hall
algebra in \cite[Theorem~III.2.11 and Corollary~III.2.12]{DPSSV}.

\subsection{Conventions and the shuffle product}
Let $Q=(I,\Omega)$ be a finite loopless quiver, possibly with
parallel arrows. Write $\overline Q$ for the quiver obtained
by adjoining the reverse $e^*$ of each $e\in\Omega$. Let $m_{ij}$
be the number of arrows from $i$ to $j$ in $\overline Q$.
We identify the simple root $\alpha_i$ with the coordinate
vector $\epsilon_i$ on the dimension lattice and use the Euler
form
\[ \langle d,b\rangle_Q=\sum_i d_i b_i-\sum_{e:i\to j\text{ in }\Omega}d_i b_j. \]

Recall that $\Pi_Q$ is the path algebra of $\overline Q$ modulo
the relation $\sum_{e\in\Omega}[e,e^*]=0$.
Let $\Lambda_d$ be the stack of representations of $\Pi_Q$ of
dimension $d$ annihilated by some power of the arrow ideal.
Let $\mathbb T=(\C^\times)^{\Omega}\times\C^\times$ act by
scaling the arrows of $\overline Q$. For $e\in\Omega$ let
$\chi_e$ be the character of the $e$th factor, and let $\chi$
be the character of the last factor. The weights on $e$ and $e^*$
are $\chi_e$ and $\chi_{e^*}=\chi\chi_e^{-1}$, respectively.
We use the parameters
\[ \hbar=c_1(\chi),\qquad \varepsilon_e=c_1(\chi_{e^*}),\qquad \varepsilon_{e^*}=\hbar-\varepsilon_e. \]
Thus the subscript on a shuffle parameter refers to the arrow
opposite to the one carrying the character. The coefficient ring is
\[ R=H^*_{\mathbb T}(\mathrm{pt};\C)=\C[\hbar,\varepsilon_e:e\in\Omega]. \]

We use the \emph{nilpotent cohomological Hall algebra}
$\mathbf H_Q$ with components
\[ (\mathbf H_Q)_{d,k}=H^{\mathbb T,\mathrm{BM}}_{-2\langle d,d\rangle_Q-2k}(\Lambda_d;\C). \]
Here $\mathrm{BM}$ denotes Borel--Moore homology. The stack
$\Lambda_d$ is pure of dimension $-\langle d,d\rangle_Q$
\cite[\S II.2.1.5]{DPSSV}, so its fundamental class has degree
$k=0$. In the Hall convolution a short exact sequence
$0\to M\to L\to N\to0$ contributes to the product in the
order $(N,M)$. For dimension vectors $d=\dim N$ and $b=\dim M$
we twist this product by $(-1)^{\langle d,b\rangle_Q}$
as in \cite[\S II.2.2, Notation~II.2.13]{DPSSV}.
Our $k$ is minus one half of the vertical degree there. In
particular $\hbar$ and all $\varepsilon_e$ have degree one.

In the refined pullback defining convolution, the torus acts
on the codomain of the moment map by $\chi$, even when the
map vanishes identically, as it does at an isolated vertex.
Equivalently, we can embed each Dynkin component as a full
subquiver of a connected quiver of infinite type and extend
$d$ by zero \cite[Remark~II.2.2 and \S II.2.2.1]{DPSSV}.
This leaves the arrow maps, flags and moment-map equations
unchanged. The additional characters extend the coefficient ring.

We use three facts about $\mathbf H_Q$.
\begin{enumerate}
\item By \cite[Theorem~II.2.9(1),(4)]{DPSSV}, $\mathbf H_Q$
is free over $R$. Write $R_+$ for the ideal generated by the
parameters. The fiber at zero has Hilbert series
\begin{equation}\label{eq:hallseries}
 \Hilb(\mathbf H_Q/R_+\mathbf H_Q;X,q)
 =\Exp\left(\sum_{d\ne0}\frac{A_{Q,d}(q)}{1-q}X^d\right).
\end{equation}
Indeed, replace $q$ there by $q^{-1}$ to account for the
vertical grading and divide by $\Hilb(R;q)=(1-q)^{-\dim\mathbb T}$.
\item The algebra is generated over $R$ by the classes
$z_i^r\cap[\Lambda_{\alpha_i}]$, where $z_i$ is the first Chern
class of the tautological line at $i$ and $r\ge0$. This is the
loopless case of \cite[Proposition~5.8 and Remark~5.10]{SVGen}.
The sign twist multiplies each product of homogeneous
generators by a unit and hence preserves generation.
\item The \emph{shuffle embedding}
\cite[(II.6.3) and Theorem~II.6.7]{DPSSV} sends this generator
to $z_i^r$. In content $d$ we use polynomials over $R$ in
$d_i$ variables of each color $i$, symmetric within each color.
To multiply two polynomials, divide the variables of each
color between the factors in all possible ways. For each
assignment multiply the two polynomials and insert a factor
$\gamma_{ij}(x-y)$ for every variable $x$ of color $i$ in the
first factor and every variable $y$ of color $j$ in the second.
Sum these products over the assignments.
\end{enumerate}
Explicitly, for $i\ne j$ we write
\[ \zeta_{ij}(t)=\prod_{e:i\to j\text{ in }\overline Q}(t+\varepsilon_e),\qquad \eta_{ij}(t)=\zeta_{ij}(t-\hbar)=(-1)^{m_{ij}}\zeta_{ji}(-t). \]
The factors in the product are
\[ \gamma_{ii}(t)=-\frac{t-\hbar}{t},\qquad \gamma_{ij}(t)=(-1)^{\langle\alpha_i,\alpha_j\rangle_Q}\zeta_{ij}(t)\quad(i\ne j). \]
To see the role of the opposite arrow, let $e:i\to j$ in
$\overline Q$. The map from the subobject at $j$ to the
quotient at $i$ must vanish. It corresponds to $e^*$ and
contributes the Euler factor $x-y+c_1(\chi_{e^*})$.
Thus we identify parameters by their positions in the shuffle
formula \cite[(II.6.3)]{DPSSV}. Relative to the geometric
weights of \cite[\S II.2.2.1 and (II.4.1)]{DPSSV} this amounts to
interchanging $c_1(\chi_e)$ and $c_1(\chi_{e^*})$ for all
$e\in\Omega$. The two localizations in
Section~\ref{sec:parallel} are invariant under this involution.

The minus sign in $\gamma_{ii}$ comes from the Euler twist.
Changing this sign for every $i$ rescales the embedding in
content $d$ by $(-1)^{\sum_i\binom{d_i}{2}}$, fixing the
generators. For $i\ne j$ the two orders have a common sign,
since
$\gamma_{ji}(-t)=(-1)^{\langle\alpha_i,\alpha_j\rangle_Q}\eta_{ij}(t)$.

\subsection{Quadratic and Serre relations}
For $i\in I$ and $r\ge0$ introduce a generator $f_{i,r}$ of
content $\alpha_i$ and degree $r$. Attach commuting shifts
$u,v,w$ to $U=f_{i,r}$, $V=f_{i,s}$, $W=f_{j,t}$,
respectively. Each shift raises the index of its own occurrence
by one, independently of the order of the letters. For example,
$uWU=f_{j,t}f_{i,r+1}$. We allow arbitrary nonnegative indices
throughout. The quadratic relations are
\begin{equation}\label{eq:hallquad}
 \begin{aligned}
 (u-v+\hbar)UV&=(u-v-\hbar)VU,\\
 \eta_{ij}(u-w)UW&=\zeta_{ij}(u-w)WU\qquad(i\ne j).
 \end{aligned}
\end{equation}
For $i\ne j$, let $n=m_{ij}+1$ and take letters $U_1,\ldots,U_n$
of color $i$ and $W$ of color $j$. Let $\mathfrak S_n$ be the
symmetric group on $n$ letters.
The Serre relation is
\begin{equation}\label{eq:hallserre}
 \sum_{\sigma\in\mathfrak S_n}
 (\ad U_{\sigma(1)})\cdots(\ad U_{\sigma(n)})W=0.
\end{equation}

The two orders in the shuffle product give
\eqref{eq:hallquad} for the images $f_{i,r}\mapsto z_i^r$.
We prove \eqref{eq:hallserre} together with the intermediate
relations below. For the symmetric polynomial identity used in
the one-parameter Serre calculation see \cite[Appendix~A]{YZHall}.

\subsection{Divided differences}

Fix an ordered pair $i\ne j$ and write $m=m_{ij}$. We give
one family of relations for each $1\le k\le m+1$, beginning
with the quadratic relation and ending with the Serre relation.
The intermediate relations are polynomial in the weights and
hence apply even when weights coincide. For higher relations
in quantum loop groups associated with symmetric Cartan
matrices, see
Negu\c{t} \cite[Theorem~1.4]{NegLoop}.

We use the \emph{divided difference} of $\zeta_{ij}$ of order
$k-1$, given by
\begin{equation}\label{eq:hallDD}
 D_{ij,k}(t_1,\ldots,t_k)
 =\sum_{a=1}^k\frac{\zeta_{ij}(t_a)}{\prod_{b\ne a}(t_a-t_b)}
 =\frac{\det\bigl(\zeta_{ij}(t_a),t_a^{k-2},\ldots,1\bigr)_{a=1}^k}
        {\prod_{a<b}(t_a-t_b)} .
\end{equation}
For $k=1$ the determinant consists of its first column alone.
The alternating numerator shows that this is a symmetric
polynomial. It has degree $m-k+1$ when the parameters and the
arguments have degree one. In particular $D_{ij,1}=\zeta_{ij}$
and $D_{ij,m+1}=1$.

Let $U_a=f_{i,r_a}$ for $1\le a\le k$, let $W=f_{j,s}$,
and denote their shifts by $u_a,w$. Write $t=(t_1,\ldots,t_k)$
with $t_a=u_a-w$.
For $S\subseteq\{1,\ldots,k\}$ write $\one_S$ for its
indicator vector and $U_S$ for the average of all products
of the letters $U_a$, $a\in S$, in the $|S|!$ possible orders.
In particular $U_\varnothing=1$. We impose the relation
\begin{equation}\label{eq:hallDDrel}
 \sum_{S\subseteq\{1,\ldots,k\}}(-1)^{k-|S|}
 D_{ij,k}(t-\hbar\one_S)\,U_S W U_{S^c}=0.
\end{equation}
For $k=1$ this is the second relation of \eqref{eq:hallquad}.
For $k=m+1$ it is \eqref{eq:hallserre} divided by $k!$.
Indeed, in the expansion of the iterated commutators, fixing
the letters to the left of $W$ leaves all orders on each side
equally often. For $m=0$ the only relation is commutativity.

Let $\mathcal D_Q^-$ be the $R$-algebra on the $f_{i,r}$ with
the same-color relation in \eqref{eq:hallquad} and the relations
\eqref{eq:hallDDrel} for every ordered pair $i\ne j$.
We grade it by content and total degree, counting each
parameter with degree one.

\begin{theorem}\label{thm:integralHall}
For every finite loopless quiver the assignment
$f_{i,r}\mapsto z_i^r\cap[\Lambda_{\alpha_i}]$ defines an
isomorphism of graded $R$-algebras
$\mathcal D_Q^-\simeq\mathbf H_Q$.
\end{theorem}

\begin{lemma}\label{lem:hallDDshuffle}
The shuffle images of the generators satisfy \eqref{eq:hallDDrel}.
\end{lemma}
\begin{proof}
Let $x_1,\ldots,x_k$ be the variables of color $i$ and $y$
the variable of color $j$. In the shuffle product set $t_a=x_a-y$
and $\Delta(t)=\prod_{a<b}(t_a-t_b)$. Assign $x_a$ to $U_a$
and consider its contribution to \eqref{eq:hallDDrel}.
All other assignments follow by permuting the variables.
The monomial
$y^s\prod_a x_a^{r_a}$ and the signs from the factors
$\gamma_{ij},\gamma_{ji},\gamma_{ii}$ are common to all terms.
Within $S$ we average the product of
$(x_a-x_b-\hbar)/(x_a-x_b)$ over the orders, taking one
factor for each pair in which $a$ precedes $b$. This average
is one. Indeed, after multiplication by the Vandermonde
determinant on $S$ we obtain an alternating polynomial with
top homogeneous part in the $x_a$ equal to that determinant.
Every alternating polynomial of lower degree vanishes.
The same argument applies to $S^c$.

The product over pairs crossing from $S$ to $S^c$ is
$\Delta(t-\hbar\one_S)/\Delta(t)$. Its numerator cancels the
denominator in \eqref{eq:hallDD}, leaving $\Delta(t)$ as the
common denominator. Denote by $v(z)$ the row of the determinant
in \eqref{eq:hallDD} corresponding to $z$. For $a\in S$
we multiply $v(t_a-\hbar)$ by the factor $\zeta_{ij}(t_a)$
from the pair $x_a,y$. For $a\notin S$ we multiply $v(t_a)$
by $-\zeta_{ij}(t_a-\hbar)$, including the sign of
\eqref{eq:hallDDrel}. By multilinearity the sum over $S$
therefore gives, up to common factors, the determinant
with $a$th row
\[ \zeta_{ij}(t_a)v(t_a-\hbar)-\zeta_{ij}(t_a-\hbar)v(t_a). \]
Its first column vanishes.
\end{proof}

\subsection{The relations at zero parameters}\label{sec:integral}
At zero parameters $\zeta_{ij}(t)=t^m$. Its divided difference
at $t_1,\ldots,t_k$ is the complete homogeneous symmetric
polynomial $\mathsf h_{m-k+1}(t_1,\ldots,t_k)$. Indeed, compare
the coefficients of $z^{m-k+1}$ in the partial fraction
expansion
\[ \prod_{a=1}^k(1-t_a z)^{-1}=\sum_{a=1}^k\frac{t_a^{k-1}}{\prod_{b\ne a}(t_a-t_b)}\frac{1}{1-t_a z}. \]

At zero parameters the first relation of \eqref{eq:hallquad}
gives $[f_{i,r+1},f_{i,s}]=[f_{i,r},f_{i,s+1}]$.
Thus the commutator depends only on $r+s$ and vanishes by
skew symmetry. The adjoint operators at $i$ therefore commute,
and the sum over subsets in \eqref{eq:hallDDrel} expands an
iterated commutator. The resulting relation is
\[ \mathsf h_{m-k+1}(t_1,\ldots,t_k)(\ad U_1)\cdots(\ad U_k)W=0. \]
These are precisely the relations of $\mathfrak a_Q$ in
Section~\ref{sec:allmodes} for a loopless quiver. For $k=1$
we recover \eqref{eq:allquad}, and for $k>1$ we obtain
\eqref{eq:alladj} with $h=1$. In particular
$\mathcal D_Q^-/R_+\mathcal D_Q^-=U(\mathfrak a_Q)$.

For $m=2$ and $B=(\ad U_1)(\ad U_2)W$, the relation
$(t_1+t_2)B=0$ is equivalent to $t_1B=0$, the extra relation
of \cite[Proposition~III.2.8]{DPSSV} up to exchanging colors.
Indeed, $t_1^2B=0$ by the quadratic relation, since we can
interchange the outer adjoint operators. Applying $t_1$
to $(t_1+t_2)B=0$ now gives $t_1t_2B=0$. Thus both $u_1$ and
$u_2$ act as $w$ on $t_1B$. We can therefore transfer both
outer indices to $W$. With both outer indices zero, symmetry
gives $t_1B=t_2B$, so $(t_1+t_2)B=0$ gives $t_1B=0$.
The converse follows by interchanging the outer letters.

\begin{proof}[Proof of Theorem~\ref{thm:integralHall}]
By Lemma~\ref{lem:hallDDshuffle} and \eqref{eq:hallquad},
the proposed images satisfy the defining relations. They
generate $\mathbf H_Q$, so we have a graded surjection
$\mathcal D_Q^-\to\mathbf H_Q$. Modulo $R_+$ its source is
$U(\mathfrak a_Q)$, which has Hilbert series
\eqref{eq:hallseries} by Theorem~\ref{thm:allmodes} and PBW.
Thus the map is an isomorphism modulo $R_+$. Since
$\mathbf H_Q$ is free over $R$, the surjection splits as
a map of $R$-modules. Its kernel $N$ therefore satisfies
$N=R_+N$. The grading is nonnegative, so $N=0$.

We will use the fact that any homogeneous lifts of a
homogeneous basis of $U(\mathfrak a_Q)$ form an $R$-basis.
They span by induction on degree. Applying the same splitting
argument to the free graded $R$-module on these lifts gives
linear independence.
\end{proof}

\begin{corollary}\label{cor:hall_simple}
For a simple graph, \eqref{eq:hallquad} and \eqref{eq:hallserre}
present $\mathbf H_Q$ over $R$. Setting all
$\varepsilon_e=\hbar/2$ gives the negative half of $Y_\hbar$.
\end{corollary}
\begin{proof}
There are no intermediate relations, and the specialization
gives the relations of Section~\ref{sec:pair}.
\end{proof}

This gives a second proof of flatness for the negative half.
Indeed, $\mathbf H_Q$ is free over $R$, and the computation
of the classical character in Theorem~\ref{thm:allmodes}
uses the classical pairing and the decomposition into
powers of $T$. It is independent of the lift in
Section~\ref{sec:half}.

\section{Cubic relations and exceptional parameters}\label{sec:parallel}

We determine exactly when the quadratic relations and one
family of cubic relations for each arrow of $\overline Q$
present $\mathbf H_Q$. We also determine how the answer
changes when we impose the Serre relations. The divided
differences reduce both questions to words in two colors,
one of which occurs just once. We analyze these words by
interpolation at the roots of $\eta_{ij}$.

\subsection{The cubic relations}
Fix an arrow $e:i\to j$ of $\overline Q$, with $i\ne j$.
Use the letters $U,V,W$ and shifts $u,v,w$ of
Section~\ref{sec:hall}. For $\xi=u,v$ set
\[ p_\xi=\xi-w+\varepsilon_e,\qquad Z_\xi=\zeta_{ij}(\xi-w),\qquad E_\xi=\eta_{ij}(\xi-w). \]
Let $C_R$ be the $R$-algebra on the $f_{i,r}$ with the
quadratic relations \eqref{eq:hallquad} and, for every such
$e$ and all mode indices, the cubic relation
\begin{equation}\label{eq:arrowcubic}
 -\frac{E_u E_v}{p_v-\hbar}\,UVW
 +\frac{(u-v-\hbar)Z_u E_v}{p_u(p_v-\hbar)}\,VWU
 +\frac{Z_u Z_v}{p_u}\,WUV=0.
\end{equation}
The coefficients are polynomials, since $p_u$ divides $Z_u$
and $p_v-\hbar$ divides $E_v$.

For the corresponding presentation in localized $K$-theory see
Negu\c{t}, Sala and Schiffmann \cite[Theorems~1.5 and~3.8]{NSS}.
With the parameters of Section~\ref{sec:hall}, our quadratic
relations agree with \cite[(II.4.8) and (II.4.12)]{DPSSV}.

\begin{lemma}\label{lem:cubicmap}
There is a surjective $R$-algebra homomorphism
$\Psi:C_R\to\mathbf H_Q$ sending $f_{i,r}$ to
$z_i^r\cap[\Lambda_{\alpha_i}]$.
\end{lemma}
\begin{proof}
By generation it suffices to verify \eqref{eq:arrowcubic} in
the shuffle algebra. Assign $x,z,y$ to $U,V,W$, respectively,
so the shifts $u,v,w$ act by these variables. Write $\delta=x-z$.
By the shuffle formula \cite[(II.6.3)]{DPSSV}, the contributions
of $UVW,VWU,WUV$ for this assignment, omitting the common
monomial $x^rz^sy^t$, are
\[ -\frac{\delta-\hbar}{\delta} Z_u Z_v,\qquad -\frac{\delta+\hbar}{\delta} Z_v E_u,\qquad -\frac{\delta-\hbar}{\delta} E_u E_v. \]
The two pairs of distinct colors contribute the same sign,
so their signs cancel. The pair of color $i$ contributes the
remaining minus sign.
Multiplying by the coefficients of \eqref{eq:arrowcubic} and
adding gives
\[ -\frac{(\delta-\hbar)Z_uZ_vE_uE_v}{\delta p_u(p_v-\hbar)}\bigl(-p_u+(\delta+\hbar)+(p_v-\hbar)\bigr)=0, \]
since $p_u-p_v=\delta$. The other assignment gives the same
cancellation.
\end{proof}

For comparison with \cite[v2, (II.4.14)]{DPSSV}, we spell out
the signs. Substituting
$\zeta_{ji}(-t)=(-1)^{m_{ij}}\eta_{ij}(t)$ into the negative
relation there, we obtain \eqref{eq:arrowcubic} by reversing
the first sign and, for odd $m_{ij}$, the second. The
difference is visible already for one edge.

Indeed, let $a=x-y+\varepsilon_e$ and $b=z-y+\varepsilon_e$,
so $\delta=a-b$. Use the shuffle product of
\cite[(II.6.3) and p.~46]{DPSSV}, including the Euler twist.
For the current variables $u,v,w$ of
\cite[Definition~II.4.1]{DPSSV}, take the coefficient of
$u^{-1}v^{-1}w^{-1}$. Since the first current is
$\sum_{r\ge0}f_{i,r}u^{-r-1}$ and similarly for the others,
we substitute $x,z,y$ for $u,v,w$ in the polynomial
multipliers and sum over the two assignments. For the first
assignment, \cite[(II.4.14)]{DPSSV} gives the multipliers
$a-\hbar,-(\delta-\hbar),b$ in the order $UVW,VWU,WUV$.
The single-edge formula \cite[(II.4.22)]{DPSSV} changes the
first to $-(a-\hbar)$. After adding the second assignment,
which interchanges $x$ and $z$, the two shuffle coefficients
are respectively
\[ -2(a-\hbar)(b-\hbar)(a+b+\hbar),\qquad 2\hbar\bigl((a-b)^2-\hbar^2\bigr). \]
Neither vanishes identically. The multipliers
$-(a-\hbar),\delta-\hbar,b$ of \eqref{eq:arrowcubic} give zero
for each assignment. By \cite[(II.2.4)]{DPSSV} any two
admissible twists differ by a symmetric form modulo two,
so changing the twist multiplies all three words by the same sign.

For a commutative $R$-algebra $B$ we say that the parameters
are \emph{regular for the cubic presentation} if $\hbar$ is
a unit in $B$ and so are the elements
\begin{equation}\label{eq:hallregular}
 \varepsilon_e-\varepsilon_{e'}+l\hbar\qquad(l=-1,0,1),
\end{equation}
for distinct arrows $e,e'$ of $\overline Q$ with the same
tail and head. Write $R^\circ$ for the localization of $R$
obtained by inverting $\hbar$ and all the elements
\eqref{eq:hallregular}. The conditions involve only weights
on the same unordered pair of vertices.

\begin{theorem}\label{thm:hall_general}
For every finite loopless quiver, the map $\Psi$ induces an
isomorphism
\[ C_R\otimes_R R^\circ\ \longrightarrow\ \mathbf H_Q\otimes_R R^\circ. \]
In particular, \eqref{eq:hallserre} follows from the quadratic
and cubic relations over $R^\circ$.
If $Q$ has at least one arrow and $B$ is a commutative
$R$-algebra, then $\Psi\otimes_R B$ is an isomorphism if
and only if the parameters are regular in $B$.
\end{theorem}

Denote by $C_R^{\mathrm S}$ the quotient of $C_R$ by
\eqref{eq:hallserre}. By Theorem~\ref{thm:integralHall}, $\Psi$
induces a map $\Psi^{\mathrm S}:C_R^{\mathrm S}\to\mathbf H_Q$.
If $Q$ has no parallel edges, this map is an isomorphism over $R$
by Corollary~\ref{cor:hall_simple} and Lemma~\ref{lem:cubicmap}.
To treat parallel edges, let $R^\dagger$ be the localization
obtained by inverting $\hbar$ and the elements of
\eqref{eq:hallregular} with one exception. For $m_{ij}=2$ we
use only $l=0$, so the two arrows $e,e':i\to j$ contribute
just the difference $\varepsilon_e-\varepsilon_{e'}$.

\begin{proposition}\label{prop:hallSerreLocus}
Suppose some $m_{ij}\ge2$. For any commutative $R$-algebra
$B$, the map $\Psi^{\mathrm S}\otimes_R B$ is an isomorphism
if and only if $R\to B$ extends to $R^\dagger$.
\end{proposition}

\subsection{Words with one letter of a fixed color}
Fix $i\ne j$ with $m=m_{ij}\ge1$ and a commutative $R$-algebra
$B$. Let $A$ be one of $C_R,C_R^{\mathrm S},\mathbf H_Q$
after extension of scalars to $B$. In each case write $f_{i,s}$
for the corresponding generator. For $a\ge0$ let $M_a(A)$ be
the component of content $a\alpha_i+\alpha_j$. We quotient
by the span of words ending in color $i$ and write
\[ V_a(A)=M_a(A)\bigg/\sum_{s\ge0}M_{a-1}(A)f_{i,s},\qquad M_{-1}(A)=0. \]
For the corresponding quotient of a Yangian half see
\cite[(II.4.24)]{DPSSV}. The shift $w$ on the unique letter
of color $j$ makes $M_a(A)$ and $V_a(A)$ into $B[w]$-modules,
since every relation involving this letter holds for every
value of its index. For $\mathbf H_Q$ we use the presentation
of Theorem~\ref{thm:integralHall}.

\begin{lemma}\label{lem:singleletter}
For $A=\mathbf H_Q\otimes_R B$, the module $V_a(A)$ is free
over $B[w]$ of rank $\binom ma$, taken to be zero for $a>m$.
For either $\Psi\otimes_R B$ or $\Psi^{\mathrm S}\otimes_R B$,
if the induced maps on $V_a$ are isomorphisms for all $a$,
then the maps on $M_a$ are also isomorphisms for all $a$.
\end{lemma}
\begin{proof}
First specialize $\mathbf H_Q$ at zero parameters. In
$U(\mathfrak a_Q)$ order a homogeneous Lie basis with the
generators of color $i$ last. They span the Lie subalgebra
of this color, since they commute. Every PBW monomial of
content $a\alpha_i+\alpha_j$ therefore consists of a single
basis vector of content $b\alpha_i+\alpha_j$, $0\le b\le a$,
followed by an ordered product of $a-b$ generators of color $i$.

On the component of content $b\alpha_i+\alpha_j$ the shift $w$
preserves the Lie relations and $[\partial,w]=1$, since only
one letter has color $j$. As in Theorem~\ref{thm:char}, a homogeneous
basis of $\ker\partial$ gives a free $\C[w]$-basis of the component.
Its cardinality is $A_{Q,b\alpha_i+\alpha_j}(1)$ by
Theorem~\ref{thm:allmodes}. That theorem also gives
orientation independence, since the Lie presentation depends
only on the graph. We orient the $m$ arrows from $j$ to $i$.
In an indecomposable representation the $m$ resulting vectors
in $\F_q^b$ span, since a complement splits off. Conversely,
if they span, any summand zero at $j$ is zero at $i$, even
after extending the field. Two spanning tuples differ by a
change of basis if and only if the corresponding surjections
$\F_q^m\to\F_q^b$ have the same kernel. For $b\le m$ counting
these kernels gives the Gaussian binomial coefficient, whose
value at $q=1$ is $\binom mb$. For $b>m$ there are no surjections.

Lift the basis vectors of $\ker\partial$ to homogeneous linear
combinations of words. Apply powers of $w$ and append the same
ordered monomials. By the proof of Theorem~\ref{thm:integralHall}
these products form an $R$-basis before specialization and a
$B$-basis after base change.

In all three presentations we can order consecutive letters
of color $i$ by their indices. Indeed, modulo terms of lower
total mode degree the first relation of \eqref{eq:hallquad}
reduces to the shift identity of Section~\ref{sec:integral},
so these letters commute modulo lower degree. Induction on
degree and then on the number of inversions gives the claim.

In the Hall algebra the basis products with $b<a$ span
exactly the submodule of words ending in $i$. Every such
product belongs to the submodule. Conversely, expand the
word preceding the last letter in the basis of $M_{a-1}$
and order the final letters. Thus the products with $b=a$
give a $B$-basis of $V_a$, and those with $w$-exponent zero
give the asserted $B[w]$-basis.

If the maps on $V_a$ are isomorphisms, use the same word
expressions in the source of the chosen map. We show that
they span $M_a$ by induction on $a$. Those with $b=a$ span
modulo words ending in $i$. For the latter, apply induction
to the word preceding the last letter and order the final
letters as above. The images of these products in the Hall
algebra prove their linear independence.
\end{proof}

It therefore suffices to prove the isomorphisms on the $V_a$
for every ordered pair of adjacent vertices. Indeed, every
relation in \eqref{eq:hallDDrel} has one letter of color $j$
and $k$ letters of color $i$. Injectivity on $M_k$ implies
the relation in the source. The case $m=0$ is already included
in \eqref{eq:hallquad}.

\subsection{Interpolation at the roots}
Write
\[ E(t)=\eta_{ij}(t)=\prod_{e:i\to j}(t-\rho_e),\qquad \rho_e=\hbar-\varepsilon_e, \]
where $e$ runs over arrows of $\overline Q$. To describe
$V_a(C_R\otimes_R B)$, start with the word consisting of $a$
letters of color $i$ followed by one of color $j$, all of
index zero. Represent the shift on the $b$th letter of color
$i$ by $t_b+w$ and the last shift by $w$. Before imposing
relations this identifies the span of words ending in $j$
with $B[w,t_1,\ldots,t_a]$.

The relations span a $B[w]$-submodule of this polynomial
ring. An individual $t_b$ need not act on the quotient.
We list the three families spanning the submodule, omitting
any that require more than $a$ variables.
\begin{enumerate}
\item For every adjacent pair $x=t_b,y=t_{b+1}$, all
$(x-y+\hbar)P$ with $P$ symmetric in $x,y$.
\item All polynomial multiples of $E(t_a)$.
\item For each $e:i\to j$, all polynomial multiples of
$E(t_{a-1})E(t_a)/(t_a-\rho_e)$.
\end{enumerate}
Indeed, exchanging adjacent letters of color $i$ interchanges
$x,y$ in the coefficient. The first relation in \eqref{eq:hallquad}
thus gives the first family. A relation involving $j$ contributes
only at the end of a word, since any letter that follows it
has color $i$. Only the first terms of the second relation in
\eqref{eq:hallquad} and of \eqref{eq:arrowcubic} survive,
giving the other two families. The reversed quadratic relation
differs by a unit, and no cubic with two letters of color $j$
can occur. The preceding letters and all initial indices are
arbitrary. For $C_R^{\mathrm S}$, the terms of
\eqref{eq:hallserre} ending in $j$ give one further family
when $a\ge m+1$, namely all polynomials symmetric in the last
$m+1$ variables.

\begin{proof}[Proof of Theorem~\ref{thm:hall_general} and
Proposition~\ref{prop:hallSerreLocus}, sufficiency]
First suppose that $\hbar$ and all differences
$\rho_e-\rho_{e'}$ for distinct arrows are units in $B$.
For $a\ge1$ every multiple of $E(t_a)$ vanishes in the quotient.
For $a\ge2$ every multiple of $E(t_{a-1})$ also vanishes, since
Lagrange interpolation expresses $1$ as a linear combination
of the polynomials $E(t_a)/(t_a-\rho_e)$.

Suppose, in addition, that $\rho_e-\rho_{e'}\pm\hbar$ are
units for distinct arrows, as over $R^\circ$. We show by
induction from right to left that every multiple of $E(t_b)$
vanishes for every $b$. For $a\ge2$ we have proved this for
the last two variables. Suppose it holds for the final
$l\ge2$ variables.
In those variables we may reduce modulo $E$ and
use the Lagrange basis
\[ L_r(t)=\frac{E(t)}{(t-r)E'(r)},\qquad r\in\{\rho_e\mid e:i\to j\}. \]
Write $[r_1,\ldots,r_l]$ for the class of the product of these
basis polynomials, one for each of the final $l$ variables.
All identities below allow arbitrary polynomial coefficients
in the preceding variables and $w$.

For adjacent entries $r,s$ the first family gives
\begin{equation}\label{eq:rootexchange}
 (r-s+\hbar)[\ldots,r,s,\ldots]+
 (s-r+\hbar)[\ldots,s,r,\ldots]=0.
\end{equation}
Indeed, use the sum of the two Lagrange products interchanged
at this pair. A tuple with equal adjacent entries vanishes,
since $2\hbar$ is a unit. Distinct entries can be exchanged
at the cost of a unit, so every tuple with a repetition vanishes.

If $l<a$, write $x=t_{a-l}$ and $y=t_{a-l+1}$. For a tuple
starting with $r$, use the first family with the symmetric
polynomial
\[ E(x)P(x)L_r(y)+E(y)P(y)L_r(x), \]
times the remaining Lagrange factors, with $P$ arbitrary.
Reduction modulo $E(y)$ gives
\[ (x-r+\hbar)E(x)P(x)[r,s,\ldots]=0. \]
For a tuple with distinct entries, apply this calculation
to the tuple beginning with $s,r$ and use \eqref{eq:rootexchange}
to restore the order. This gives the same identity with
$x-s+\hbar$ in place of $x-r+\hbar$. Subtracting and dividing by the unit
$s-r$ proves that all multiples of $E(x)$ vanish. This completes
the induction. Thus at most $\binom ma$ elements generate $V_a$
over $B[w]$, one for each set of $a$ distinct roots. For $a=0,1$
the same bound is immediate.

By Lemma~\ref{lem:singleletter} the map on $V_a$ surjects
onto a free module of this rank. Precompose it with a
surjection from $B[w]^{\binom ma}$ onto the source. The
composite is a surjective square matrix over a commutative
ring and hence invertible. Thus the map on $V_a$ is an
isomorphism.
This proves the claim over $R^\circ$, including the Serre
relations by Theorem~\ref{thm:integralHall}.

For $\Psi^{\mathrm S}$ over $R^\dagger$ we need only consider
$m=2$. For $m=1$ or $m\ge3$ the preceding proof applies
and the map factors through the Serre quotient. For $m=2$
and $a=2$ interpolation in both variables still gives
\eqref{eq:rootexchange}. Equal entries vanish as before.
The two coefficients in \eqref{eq:rootexchange} sum to the
unit $2\hbar$, so $[r,s]-[s,r]$ generates both orders.
For $a\ge3$ the Serre relation kills the symmetrization of
the last three letters of color $i$ in $V_a$. Modulo terms
of lower mode degree these letters commute, so each triple
equals one sixth of its symmetrization modulo lower degree.
Induction on degree gives $V_a=0$. The same rank argument
now proves the assertion over $R^\dagger$.
\end{proof}

\subsection{Exceptional parameters}
\begin{proof}[Proof of necessity in Theorem~\ref{thm:hall_general}
and Proposition~\ref{prop:hallSerreLocus}]
Work over a field $B$ and take $a=2$ or $3$ with $a\le m+1$.
In $V_a(\mathbf H_Q\otimes_R B)$ the divided difference
\begin{equation}\label{eq:missingdd}
 D_{ij,a}(t_1-\hbar,\ldots,t_a-\hbar)
 =\sum_{b=1}^a\frac{E(t_b)}{\prod_{c\ne b}(t_b-t_c)}
\end{equation}
vanishes. Indeed, with all indices zero only the term
$S=\{1,\ldots,a\}$ in \eqref{eq:hallDDrel} ends in $j$,
and it gives exactly this polynomial. We construct a linear
map annihilating the three families of relations in the
cubic presentation but nonzero on \eqref{eq:missingdd}.
For the presentation with Serre relations we use only
$a\le m$, so the additional family cannot occur.

Write $x=t_1$ and $y=t_2$. If $\hbar=0$, take $a=2$.
Reduce modulo $E(x),E(y)$ and symmetrize in $x,y$. This
operation kills the last two families. It also kills the
first, since $(x-y)P$ is alternating for symmetric $P$. The
polynomial \eqref{eq:missingdd} is symmetric of degree at
most $m-1$ in each variable, with coefficient one at $x^{m-1}$.
Reduction leaves it unchanged, so its image is nonzero.

Suppose $\hbar\ne0$ and $E$ has a repeated root. Choose a
repeated root $r$ such that $s=r-\hbar$ has multiplicity at
most one. This is possible since the field has characteristic
zero. Again take $a=2$. If $E(s)\ne0$, evaluation at
$(x,y)=(s,r)$ annihilates all relations. Indeed $x-y+\hbar=0$
there and $E(y)/(y-\rho_e)$ vanishes at $r$ for every $e$.
The value of \eqref{eq:missingdd} is $E(s)/(s-r)\ne0$.

If $s$ is a simple root, use the $B[w]$-linear map
\[ P\longmapsto \frac{\partial P}{\partial x}(s,r)-\frac{P(r,s)}{2\hbar}. \]
On $(x-y+\hbar)P$ with $P$ symmetric this gives
$P(s,r)-P(r,s)=0$. The derivative kills the other relations
because each contains $E(y)$ or $E(y)/(y-\rho_e)$. The
evaluation at $(r,s)$ kills them because $E(r)=E(s)=0$.
On \eqref{eq:missingdd} the map gives $E'(s)/(s-r)\ne0$.

Finally let the roots be distinct and suppose two differ by
$\hbar\ne0$. Choose consecutive roots $r,r+\hbar$ such that
$r-\hbar$ is not a root, by taking the beginning of a maximal
string. For $a=3$ evaluate at
$(r-\hbar,r,r+\hbar)$. Both $t_1-t_2+\hbar$ and $t_2-t_3+\hbar$
vanish, as do $E(t_2)$ and $E(t_3)$. Thus evaluation
annihilates the relations. In \eqref{eq:missingdd} it gives
$E(r-\hbar)/(2\hbar^2)\ne0$.

For $\Psi$ these cases exhaust the vanishing of $\hbar$
or of a factor in \eqref{eq:hallregular}.
For $\Psi^{\mathrm S}$, when $\hbar=0$ we take a pair
with $m\ge2$. The last case is needed only for $m\ge3$.
In each case the map on $V_a$ fails to be injective. An algebra
isomorphism preserving the generators would induce an isomorphism
of these quotients as well. Finally, over any commutative
$R$-algebra a nonunit belongs to some maximal ideal. An
isomorphism would remain one over the residue field, which
the preceding calculation excludes.
\end{proof}

\section{Triangular decomposition for loopless quivers}\label{sec:hallfull}

In the full algebra the mixed relations allow us to recover
all the divided differences from the Serre relations. We first
commute positive generators through negative relations at zero
parameters, as in Lemma~\ref{lem:descent}, and then lift the
result over $R$. As a consequence, the negative subalgebra of
the full algebra with cubic and Serre relations agrees with
the Hall algebra even at the exceptional parameters of
Section~\ref{sec:parallel}.
The distinction between an abstract presentation of one half
and its image in the full algebra also arises in
\cite[\S II.4.2, Remark~II.4.10]{DPSSV}.

We take $\mathcal D_Q^-$ as the negative half and its opposite
algebra $\mathcal D_Q^+$ as the positive half, writing $e_{i,r}$
for the generator opposite to $f_{i,r}$. Let $\mathcal H_R$
be the polynomial algebra over $R$ on generators $h_{i,r}$,
$i\in I$, $r\ge0$. We define $\mathbf D_Q$ by the generators
and relations of these three algebras together with the
following mixed relations. First we require
$[e_{i,r},f_{j,s}]=\delta_{ij}h_{i,r+s}$.
For a formal variable $z$ set
\[ H_i(z)=1+\hbar\sum_{r\ge0}h_{i,r}z^{-r-1},\qquad F_{ij}(z)=\frac{\gamma_{ij}(z)}{\gamma_{ji}(-z)}. \]
Thus $F_{ii}(z)=(z-\hbar)/(z+\hbar)$ and
$F_{ij}(z)=\zeta_{ij}(z)/\eta_{ij}(z)$ for $i\ne j$.
These series have constant term one at infinity, and
$F_{ij}(z)-1$ is divisible by $\hbar$ in $R[[z^{-1}]]$.
Let $S$ raise the index $s$ of $f_{j,s}$ or $e_{j,s}$ by one.
We impose the coefficients of
\begin{equation}\label{eq:arrowcartan}
 \frac{H_i(z)f_{j,s}-F_{ij}(z-S)f_{j,s}H_i(z)}{\hbar}=0
\end{equation}
and the relation obtained by reversing products and changing
$f$ to $e$. We divide by $\hbar$ in the free algebra before
imposing the relations, so every coefficient is defined even
at $\hbar=0$. We give each generator degree equal to its mode
index and each parameter degree one. After specialization the
\emph{mode filtration} counts only the indices of the generators.

\begin{theorem}\label{thm:fullHall}
Multiplication is an isomorphism of graded $R$-modules
\[ \mathcal D_Q^-\otimes_R\mathcal H_R\otimes_R\mathcal D_Q^+\ \longrightarrow\ \mathbf D_Q. \]
In particular $\mathbf D_Q$ is free over $R$.
For any specialization $R\to L$ to a field, the associated graded
algebra for the mode filtration of $\mathbf D_Q\otimes_R L$ is
canonically $(\mathbf D_Q/R_+\mathbf D_Q)\otimes_\C L$.
\end{theorem}
\begin{proof}
First omit the relations internal to the two halves and
order negative, Cartan and positive generators as in
Proposition~\ref{prop:tri}. Relation \eqref{eq:arrowcartan}
expresses $h_{i,r}f_{j,s}$ as a finite sum of ordered terms.
The reversed relation does the same for $e_{j,s}h_{i,r}$.
To compare two reductions of an overlap we may invert $\hbar$,
since the free $R$-module on ordered words is torsion-free.
In $e_{j,s}H_i(z)f_{k,t}$ the two shifts commute, so the
terms containing both root generators agree. A commutator
term occurs only when $j=k$. In this case moving either
generator past $H_i(z)$ uses the same series $F_{ij}(z-S)$,
and either shift raises the index of $h_{j,s+t}$ by one.
All other overlaps resolve by commutativity of the Cartan
generators and of the series in the shifts. The ordering
argument of Proposition~\ref{prop:tri} therefore applies.

Next we check that ordering respects the ideals of relations
in the two halves. After inverting $\hbar$, moving a Cartan
current past the labeled letters of a relation introduces
the same product of series in their shifts in every order.
Each coefficient gives a linear combination of relations with
shifted indices. This also proves the assertion for the Cartan
generators over $R$, since both halves are free over $R$ by
Theorem~\ref{thm:integralHall}.

Let $W$ be a linear combination of negative words of content $d$,
and let $P_W$ be its shuffle image. To compute $[e_{i,r},W]$,
assume $d_i>0$ and let $\mathbf x=(x_a)_a$ be the shuffle
variables of content $d-\alpha_i$, with colors $i_a$.
Work over $R[\hbar^{-1}]$ and expand at $z=\infty$.
After moving the Cartan letters to the right and applying the
shuffle map to the negative factor, the commutator becomes
\begin{equation}\label{eq:shufflecomm}
 \frac1\hbar [z^{-r-1}]
 \frac{P_W(\mathbf x,z)}{\prod_a\gamma_{i_a i}(x_a-z)}H_i(z),
\end{equation}
where $z$ has color $i$. To see this, assign $z$ to one occurrence
of $f_{i,s}$ in a word. Its contribution to the commutator
replaces that occurrence by $h_{i,r+s}$, the coefficient of
$z^{-r-1}$ in $z^sH_i(z)/\hbar$. For each earlier letter the
pair factor involving $z$ cancels against the denominator.
For each later letter the remaining ratio is $F_{i i_a}(z-x_a)$,
exactly the factor for moving $H_i(z)$ past that letter by
\eqref{eq:arrowcartan}. Summing over assignments gives
\eqref{eq:shufflecomm}. Each coefficient is a finite sum since
the ratios have expansions at infinity.

If $W$ belongs to the negative ideal, then $P_W=0$.
By injectivity of the shuffle map, the ordered commutator
thus vanishes modulo the negative ideal over $R[\hbar^{-1}]$.
It vanishes over $R$ as well, since
$\mathcal D_Q^-\otimes_R\mathcal H_R$ is free. When $d_i=0$
the commutator vanishes term by term. The anti-involution
interchanging $e$ and $f$ and fixing the Cartan generators
gives the corresponding assertion for the positive ideal.
Together these give the two ideal inclusions in the proof of
Proposition~\ref{prop:tri}, proving the triangular decomposition.

Choose a homogeneous $R$-basis in each half and the monomial
basis of $\mathcal H_R$. After specialization the ordered
products of degree at most $k$ form a basis of the $k$th
filtration piece. Indeed, each such product is a combination
of words of mode degree at most $k$. Conversely, a word of
degree $k$ expands in ordered basis products of degrees $b\le k$
with coefficients homogeneous of degree $k-b$ over $R$.
Exactly the terms with $b=k$ can survive in the associated
graded algebra, and these have constant coefficients. This
identifies its multiplication with that at zero parameters.
\end{proof}

At zero parameters $\mathbf D_Q$ specializes to $U(\s)$ for
the multigraph of Section~\ref{sec:comparison}. Indeed, the
internal relations specialize as in Section~\ref{sec:integral},
and in \eqref{eq:arrowcartan} the series
$(F_{ij}(z-S)-1)/\hbar$ reduces to
$(m_{ij}-2\delta_{ij})/(z-S)$. For a simple graph, setting all
$\varepsilon_e=\hbar/2$ gives $Y_\hbar$.

\begin{corollary}\label{cor:finiteD}
For every finite loopless quiver, $\mathbf D_Q$ is finitely
presented over $R$.
\end{corollary}
\begin{proof}
We argue by reduction to zero parameters as in
Corollary~\ref{cor:finiteYangian}. By
Proposition~\ref{prop:finitemulti}, $\s$ is finitely presented,
so $U(\s)$ is finitely presented as well. We may use the
generators of indices zero and one and take the homogeneous
components of a finite set of relations. The generators lift to
generators of $\mathbf D_Q$ by induction on degree. Since
$\mathbf D_Q$ is free over $R$, the kernel of the resulting
map from the free $R$-algebra reduces modulo $R_+$ to the
ideal of relations of $U(\s)$. Homogeneous lifts in this
kernel of the finitely many defining relations generate the
kernel, again by induction on degree.
\end{proof}

\subsection{A presentation by the mixed and Serre relations}

\begin{theorem}\label{thm:mixedserre}
In the presentation of $\mathbf D_Q$ over $R$ we may take
as the only relations within the negative half the same-color
quadratic relation of \eqref{eq:hallquad} and
\[ (\ad f_{i,0})^{m_{ij}+1}f_{j,s}=0\qquad(i\ne j,\ s\ge0). \]
The opposite relations suffice in the positive half.
\end{theorem}
\begin{proof}
Setting all outer indices to zero in \eqref{eq:hallserre}
gives the stated Serre relation after division by $(m_{ij}+1)!$.
Thus the algebra with the shorter list of relations maps
onto $\mathbf D_Q$. At zero parameters the first relation
of \eqref{eq:hallquad} gives commutativity at each vertex,
and the mixed relations are those of $\s$.
Lemma~\ref{lem:descent} shows that the map is an isomorphism
in this fiber. Since $\mathbf D_Q$ is free over $R$ by
Theorem~\ref{thm:fullHall}, the kernel $N$ of the surjection
satisfies $N/R_+N=0$. The grading is nonnegative, so $N=0$.
\end{proof}

\subsection{Comparison with the cubic presentation}
Define $\mathbf Y_Q^{\mathrm c}$ by the negative relations of
$C_R^{\mathrm S}$, the opposite relations on the positive
generators, and the Cartan and mixed relations of $\mathbf D_Q$.
After inverting $\hbar$ the latter agree with
\cite[(II.4.5)--(II.4.7), (II.4.9), (II.4.10)]{DPSSV}.
Indeed, for the root current $\sum_{s\ge0} f_{j,s}u^{-s-1}$
we first multiply by the polynomial coefficients in the
exchange relation. Extracting the coefficient of $u^{-s-1}$
then replaces each factor $u$ in these polynomials by $S$.
The equality in \cite[Definition~II.4.1]{DPSSV} involves
all powers of the Cartan variable $z$, so we may invert the
monic denominator of $F_{ij}(z-S)$ at infinity. Division by
$\hbar$ gives \eqref{eq:arrowcartan}. The same argument
applies to the positive current.

Thus over $R[\hbar^{-1}]$ we obtain the presentation of
\cite[Definition~II.4.1]{DPSSV} with the additional central
generators $\kappa_{i,r}$ set to zero, the cubic signs of
\eqref{eq:arrowcubic}, and the corresponding signs in the
opposite relation.

\begin{corollary}\label{cor:hallmixed}
The identity on generators induces an isomorphism
$\mathbf Y_Q^{\mathrm c}\simeq\mathbf D_Q$ over $R$.
For every commutative $R$-algebra $B$ the subalgebra of
$\mathbf Y_Q^{\mathrm c}\otimes_R B$ generated over $B$ by
the $f_{i,r}$ is canonically $\mathbf H_Q\otimes_R B$.
\end{corollary}
\begin{proof}
The relations of $C_R^{\mathrm S}$ hold in $\mathcal D_Q^-$
by Lemma~\ref{lem:cubicmap} and Theorem~\ref{thm:integralHall},
and similarly in the opposite half. This gives a surjection
onto $\mathbf D_Q$. Theorem~\ref{thm:mixedserre} supplies
its inverse, since the relations there already hold in
$\mathbf Y_Q^{\mathrm c}$. The triangular decomposition of
Theorem~\ref{thm:fullHall} persists under extension of scalars,
so the negative half embeds after every specialization.
\end{proof}

Over the fraction field this gives the identification proposed
in \cite[Conjecture~II.6.5]{DPSSV}, with the shuffle parameters
of Section~\ref{sec:hall} and the cubic signs of
\eqref{eq:arrowcubic}. For the current relations of
\cite[Definition~II.4.1]{DPSSV} it suffices to invert $\hbar$.
No difference of parallel arrow weights needs to be inverted.
The additional $\kappa_{i,r}$ in the extended Yangian occur
only in the centrality relations \cite[(II.4.4)]{DPSSV}.
Adjoining these polynomial variables leaves the negative
subalgebra unchanged.
The comparison descends to rational coefficients by faithful
flatness of $\C$ over $\Q$.

\section{Centers and Levi subalgebras}\label{sec:center}

We determine the center of the Yangian at $\hbar=1$. For a
simple graph with all arrow weights equal to $1/2$, the center
has two polynomial generators for each member of a basis of
$\ker A$. For general weights the number of generators can
change, even on an indefinite diagram. We first compute the
central elements in the Cartan subalgebra. To find the others
we will need only the case of a cycle.

For $J\subseteq I$ the \emph{standard Levi subalgebra} $\Y_J$
of $Y_1$ is generated by the Cartan subalgebra $\mathcal H$
and the $x^\pm_{j,s}$ with $j\in J$. Thus
$\Y_\varnothing=\mathcal H$ and $\Y_I=Y_1$. We realize each
$\Y_J$ as the centralizer of a single Cartan element. This
also gives the center of $\Y_J$.

For finite type, Ilin and Rybnikov proved that the Cartan
subalgebra is maximal commutative and described the Levi
subalgebras \cite[Propositions~2.6 and~3.1]{IR}.
When the Cartan matrix $A$ is singular, we use higher coefficients
of the logarithms of the Cartan currents. In affine type Appel,
Gautam and Wendlandt used these coefficients to construct an
action of the full Cartan subalgebra by shifts of the mode indices
\cite[\S\S3.8 and~5.1]{AGW}. They also proved centrality of the
two elements associated to the null root \cite[Corollary~3.8]{AGW}.

\subsection{Logarithmic generators}
We seek Cartan elements whose adjoint actions shift the modes
of just one color. For the Cartan currents of
Proposition~\ref{prop:tri} define the \emph{logarithmic
generators} $t_{i,r}$ by
\[ \log H_i(w)=\sum_{r\ge0}t_{i,r}w^{-r-1},\qquad t_{b,r}=\sum_i b_i t_{i,r}\quad(b\in\C^I). \]
For instance, $t_{i,0}=h_{i,0}$ and
$t_{i,1}=h_{i,1}-h_{i,0}^2/2$. This triangular change of
variables gives polynomial generators of $\mathcal H$.
Let $V$ be their linear span.

For $X=x^\pm_{j,s}$ let $S_X$ raise its index by one.
Taking the logarithm in \eqref{eq:exchange} gives
\begin{equation}\label{eq:logshift}
 [t_{i,r},X]=\pm Q_{ij,r}(S_X)X,\qquad
 Q_{ij,r}(u)=\frac{(u+c_{ij})^{r+1}-(u-c_{ij})^{r+1}}{r+1}.
\end{equation}
Indeed, the logarithm of conjugation by $H_i(w)$ is
$\ad(\log H_i(w))$. We obtain the formula by expanding the
logarithm of the scalar factor in \eqref{eq:exchange} in
powers of $w^{-1}$.

Define $\chi:V\to\C[u]^I$ by
$\chi(t_{i,r})=(Q_{ij,r}(u))_{j\in I}$ and fix a basis
$\mathcal B$ of $\ker A$.

\begin{lemma}\label{lem:logshift}
The map $\chi$ is onto. Its kernel has basis
$t_{b,0},t_{b,1}$ for $b\in\mathcal B$.
\end{lemma}
\begin{proof}
Identify the algebraic duals of $V$ and $\C[u]^I$ with
$\C[[z]]^I$. In each pairing the monomial $z^s\epsilon_j$
takes the value $r!\delta_{rs}\delta_{ij}$ on the corresponding
basis vector $t_{i,r}$ or $u^r\epsilon_i$. We have
\[ \sum_{r\ge0} Q_{ij,r}(u)\frac{z^r}{r!}=e^{uz}\frac{2\sinh(c_{ij}z)}{z}. \]
Hence the transpose of $\chi$ is multiplication by the matrix
\begin{equation}\label{eq:logmatrix}
 \frac{2\sinh(z/2)}{z}\bigl(A+(2\cosh(z/2)-2)\operatorname{Id}\bigr).
\end{equation}
The scalar factor is a unit. Since $A$ is real symmetric, we
have the orthogonal decomposition
$\C^I=\operatorname{im} A\oplus\ker A$. On the first summand
the matrix is invertible over $\C[[z]]$, and on the second it
acts by $z^2$ times a unit. Thus the transpose is injective,
so $\chi$ is onto. The image of the transpose consists of
the series whose constant and linear coefficients lie in
$\operatorname{im} A$. Its annihilator in $V$ has the stated
basis.
\end{proof}

Choose $p_{i,r}\in V$ with $\chi(p_{i,r})=u^r\epsilon_i$.
By Lemma~\ref{lem:logshift}, these elements together with the
basis of $\ker\chi$ freely generate $\mathcal H$ as a polynomial
algebra. We have
\begin{equation}\label{eq:p-shift}
 [p_{i,r},x^\pm_{j,s}]=\pm\delta_{ij}x^\pm_{j,r+s}.
\end{equation}

\begin{theorem}\label{thm:center}
The center of $Y_1$ is the polynomial algebra
\[ Z(Y_1)=\C[t_{b,0},t_{b,1}:b\in\mathcal B]. \]
For $J\subseteq I$ set $\theta_J=\sum_{i\notin J}p_{i,1}$.
Writing $C_{Y_1}$ for the centralizer in $Y_1$, we have
\begin{align*}
 C_{Y_1}(\theta_J)&=\Y_J,\\
 C_{Y_1}(\Y_J)&=Z(\Y_J)
 =Z(Y_1)[p_{i,r}:i\notin J,\ r\ge0].
\end{align*}
In particular $\mathcal H$ is maximal commutative in $Y_1$.
\end{theorem}
\begin{proof}
In the triangular decomposition of Proposition~\ref{prop:tri}
fix the contents $d^-,d^+$ of the two halves. The operator
$D=\ad(\theta_J)$ preserves this summand. By \eqref{eq:p-shift}
it raises the index of each letter of color outside $J$ in
turn, with the sign of that letter.

Let $L^\pm$ act on the corresponding tensor factor alone by
the derivative of $\sigma_c$ at zero. Both operators are locally
nilpotent by Section~\ref{sec:pair}. On the chosen summand
\[ [L^\pm,D]=\pm\Big(\sum_{i\notin J}d^\pm_i\Big)\operatorname{Id}. \]
Whenever $[L,D]=c\operatorname{Id}$ with $c\ne0$ and $L$ locally
nilpotent, $D$ is injective. Indeed, for $0\ne w\in\ker D$ choose
$a$ maximal with $L^aw\ne0$. Then
$0=DL^{a+1}w=-(a+1)cL^aw$, a contradiction.
Hence $\ker D$ consists exactly of the summands with both
contents supported on $J$. Their ordered products lie in
$\Y_J$, and $\theta_J$ commutes with all generators of $\Y_J$.
This proves the first identity.

Taking $J=\varnothing$ gives $C_{Y_1}(\mathcal H)=\mathcal H$.
Hence $C_{Y_1}(\Y_J)\subseteq\mathcal H\subseteq\Y_J$, so
$C_{Y_1}(\Y_J)=Z(\Y_J)$. For the calculation inside
$\mathcal H$ we give an argument that also works when the
shift map $\chi$ is no longer surjective.

Write $\chi_J$ for $\chi$ followed by projection onto the
coordinates in $J$. Elements of $\operatorname{Sym}(\ker\chi_J)$ commute
with $\Y_J$ by \eqref{eq:logshift}. Conversely, take
$P\in\mathcal H$ and $j\in J$. When we move $P$ to the right
of $f_{j,0}$, we replace each $v\in V$ by $v-\chi(v)_j(u)$,
where $u^r$ acting on $f_{j,0}$ gives $f_{j,r}$. These modes
are linearly independent over $\mathcal H$ on the right by
Proposition~\ref{prop:tri}. Thus $[P,f_{j,0}]=0$ implies
that the substitution fixes $P$. Iterating, we see that
$v\mapsto v-s\chi(v)_j(u)$ fixes $P$ for all nonnegative
integers $s$, hence for all $s\in\C$ by polynomiality.

Choose a finite-dimensional $V_0\subset V$ with
$P\in\operatorname{Sym}(V_0)$. As $j\in J$ and $u\in\C$ vary,
the functionals $v\mapsto\chi(v)_j(u)$ on $V_0$ have common
kernel $V_0\cap\ker\chi_J$. They therefore span its annihilator.
Invariance under these translations says exactly that $P$ is
a polynomial in $V_0\cap\ker\chi_J$. For $J=I$ this proves the
formula for $Z(Y_1)$. For general $J$, a basis of $\ker\chi_J$
consists of a basis of $\ker\chi$ together with the $p_{i,r}$
for $i\notin J$, as asserted.
\end{proof}

\begin{corollary}
The algebra $Y_1$ is free over $Z(Y_1)$. For every ideal
$\mathfrak a\subseteq Z(Y_1)$ the natural map
$Z(Y_1)/\mathfrak a\to Z(Y_1/\mathfrak a Y_1)$ is an isomorphism.
\end{corollary}
\begin{proof}
The triangular decomposition is linear over the center, and
$\mathcal H$ is a polynomial algebra over it in the $p_{i,r}$.
This gives freeness. After reduction modulo $\mathfrak a$ the
same tensor decomposition holds over $Z(Y_1)/\mathfrak a$.
Both the commutator argument and the polynomial identities in
the proof of Theorem~\ref{thm:center} hold over this coefficient
algebra.
\end{proof}

Theorem~\ref{thm:pbw} also determines the center over $\C[\hbar]$.
A homogeneous element $\hbar^k y$ of the Rees algebra is central
exactly when $y\in Z(Y_1)\cap F_kY_1$. The leading symbols of
$t_{b,0},t_{b,1}$ are algebraically independent by the filtered
decomposition of Proposition~\ref{prop:tri}. Thus the induced
filtration on the center gives these two families degrees zero
and one, respectively. It follows that $Z(Y_\hbar)$ is freely
generated over $\C[\hbar]$ by
\[ \sum_i b_i h_{i,0},\qquad \sum_i b_i\bigl(h_{i,1}-\tfrac{\hbar}{2}h_{i,0}^2\bigr),\qquad b\in\mathcal B. \]

\subsection{The dependence on arrow weights}

Let $Q$ be a finite loopless quiver, possibly with parallel
arrows. Specialize $\mathbf D_Q$ at $\hbar=1$ and at complex
arrow weights $\varepsilon_e$, and denote the resulting
algebra by $D_\varepsilon$. As above, write $\mathcal H$ for
its Cartan subalgebra and $V$ for the span of the logarithmic
by the commutators
$[v,x^\pm_{j,s}]=\pm\chi_\varepsilon(v)_j(S)x^\pm_{j,s}$,
where $x^+_{j,s}=e_{j,s}$, $x^-_{j,s}=f_{j,s}$ and $S$ raises
the index. Consider the matrix $B(z)$ with entries
\[ B_{ii}(z)=2\cosh(z/2),\qquad B_{ij}(z)=-\sum_{e:i\to j\ {\rm in}\ \overline Q}\exp((\tfrac12-\varepsilon_e)z)\quad(i\ne j). \]
Thus $B(0)=A$ and $B(-z)=B(z)^{\mathsf T}$. Write
$\chi_{\varepsilon,J}$ for the projection of $\chi_\varepsilon$
to the coordinates in $J$, and define $\Y_J$ in $D_\varepsilon$
as before.

\begin{proposition}\label{prop:weightcenter}
The central elements in $\mathcal H$ form the polynomial
algebra $\operatorname{Sym}(\ker\chi_\varepsilon)$. The
dimension of $\ker\chi_\varepsilon$ is the order of vanishing
of $\det B(z)$ at zero. It is countably infinite if the
determinant vanishes identically.

Suppose that on each affine component the determinant is
nonzero as a formal series. Then $\mathcal H$ is maximal
commutative and
\[ C_{D_\varepsilon}(\Y_J)=Z(\Y_J)=\operatorname{Sym}(\ker\chi_{\varepsilon,J})\qquad(J\subseteq I). \]
In particular $Z(D_\varepsilon)=\operatorname{Sym}(\ker\chi_\varepsilon)$.
If $\det B(z)\ne0$ on the whole diagram, both centralizer
identities of Theorem~\ref{thm:center} hold with the corresponding
lifts $p_{i,r}$.
\end{proposition}
\begin{proof}
By \eqref{eq:arrowcartan}, each arrow $e:i\to j$ of $\overline Q$
contributes
$((u-\varepsilon_e)^{r+1}-(u+1-\varepsilon_e)^{r+1})/(r+1)$
to $\chi_\varepsilon(t_{i,r})_j$. The diagonal terms are as in
\eqref{eq:logshift}. Thus the transpose of $\chi_\varepsilon$
is multiplication by $2\sinh(z/2)B(z)/z$, the analogue of
\eqref{eq:logmatrix}. Its cokernel is the dual of
$\ker\chi_\varepsilon$. The dimension assertion follows by
Smith normal form over $\C[[z]]$. If the determinant vanishes
identically, the cokernel has a free summand, so
$\ker\chi_\varepsilon$ is infinite dimensional. It has at most
countable dimension since $V$ does.

Theorem~\ref{thm:fullHall} gives the triangular decomposition.
The translation argument at the end of the proof of
Theorem~\ref{thm:center} now identifies the center inside
$\mathcal H$ without any surjectivity assumption. The lowering
derivation preserves each half, since the coefficients in
\eqref{eq:hallquad} and \eqref{eq:hallDDrel} depend only on
differences of shifts. For nonzero determinant the transpose
is injective, so $\chi_\varepsilon$ is onto and the rest of
the proof of Theorem~\ref{thm:center} applies as well.

To treat the remaining cases, we may work one component at
a time. Indeed, $D_\varepsilon$ is the tensor product of the
algebras of its components. Expanding in a basis of the other
factors shows that taking a centralizer in one factor commutes
with tensoring by the others. We have already treated the
affine components under the stated hypothesis.

On a finite or indefinite component choose $b$ with $Ab<0$
coordinatewise, using invertibility in finite type and the
Perron eigenvector in indefinite type. The coefficient of $u$
in $\chi_\varepsilon(t_{b,1})$ is $Ab$ for all weights.
Let $L^\pm$ be mode lowering on the corresponding half.
On the summand of contents $d^-,d^+$ we have
$[L^\pm,\ad t_{b,1}]=\pm (d^\pm)^{\mathsf T}Ab\,\operatorname{Id}$.
If either content is nonzero, one of these scalars is nonzero.
As in Theorem~\ref{thm:center}, $\ad t_{b,1}$ is injective on
this summand. Its centralizer is therefore $\mathcal H$, and
the translation argument gives the formula for every $J$.
\end{proof}

\begin{example}
The number of central generators can decrease or become
infinite as the weights vary. Consider the Cartesian product
of the complete graphs on three and four vertices. Its vertices
are pairs, adjacent when they differ in just one coordinate.
The adjacency eigenvalues are the pairwise sums of those of
the factors, from $\{2,-1\}$ and $\{3,-1\}$. Thus the graph
is indefinite and $\ker A$ consists of the functions of the
first coordinate whose three values sum to zero.

With all weights equal to $1/2$ we have
$B(z)=A+(2\cosh(z/2)-2)\operatorname{Id}$, giving four
central generators. Change the weight of one edge joining
different first coordinates and the reverse weight accordingly.
The two coordinate evaluations at the ends of this edge are
independent on $\ker A$. As a bilinear form on $\ker A$,
$B'(0)$ is a nonzero multiple of their exterior product and
hence nondegenerate. In the decomposition
$\ker A\oplus\operatorname{im} A$ the second diagonal
submatrix is invertible at zero and the off-diagonal terms
vanish there. The linear term of the Schur complement is therefore
the restriction of $B'(0)$ to $\ker A$. Thus $\det B(z)$ has
order two and there are two central generators.

Finally, in each copy of the complete graph on four vertices
choose a directed four-cycle. Give its arrows weight zero and
their reverses weight one, with every other weight $1/2$.
On a function constant along such a cycle, the two neighbors
on the cycle contribute $-2\cosh(z/2)$ times its value. This
cancels the diagonal term. On $\ker A$ the contributions
from the other three neighbors sum to zero, one for each
first coordinate. Thus $B(z)$ and $B(-z)=B(z)^{\mathsf T}$
annihilate $\ker A$.
On $\operatorname{im} A$ the matrix is still invertible at zero.
Thus the center is freely generated by $t_{b,r}$ for
$b\in\mathcal B$ and every $r\ge0$.
\end{example}

\subsection{Two derivations on a cycle}\label{sec:cyclicderivations}

Suppose the underlying graph is a cycle of length $n\ge2$.
For $n=2$ the cycle consists of two vertices joined by two
edges. Choose a cyclic direction. For each edge write
$a_i:i\to i+1$ for its arrow in this direction in $\overline Q$,
with indices taken modulo $n$. We work over the full parameter
ring $R=\C[\hbar,\varepsilon_{a_1},\ldots,\varepsilon_{a_n}]$.
We shall use the sum $\sigma$ and mean $\rho$ of the cyclic
weights and the polynomial $p$ given by
\[ \sigma=\sum_i\varepsilon_{a_i},\qquad \rho=\sigma/n,\qquad p=n\rho(\hbar-\rho). \]
Reversing the direction replaces $\rho$ by $\hbar-\rho$ and
leaves $p$ unchanged. At $\hbar=1$ we call a weighted cycle
\emph{exceptional} if $p=0$, or equivalently if the weights
sum to zero in one of the two directions.

Our first step is to find an element $W$ whose commutators
are all divisible by $p$. Dividing over $R$ gives a derivation
that we can specialize even when $p=0$. The opposite algebra
gives a second derivation. On an exceptional cycle they will
produce the central generators outside the Cartan subalgebra.

Use the root grading in which $e_{i,r}$ and $f_{i,r}$ have
degrees $\alpha_i$ and $-\alpha_i$, respectively, and
$\mathcal H_R$ has degree zero. Write $\delta=\sum_i\alpha_i$
for the null root and $\omega$ for the anti-involution
interchanging $e_{i,r}$ and $f_{i,r}$ and fixing $h_{i,r}$.
Over $R$ we use the logarithmic modes
\[ \hbar^{-1}\log H_i(w)=\sum_{r\ge0}t_{i,r}w^{-r-1}. \]
These coefficients are polynomials since $H_i(w)-1$ is
divisible by $\hbar$. In particular
$t_{i,1}=h_{i,1}-\hbar h_{i,0}^2/2$.

For each $i$ let $b_i$ be the right-nested bracket of the
$f_{j,0}$ in the order $i-1,i-2,\ldots,i+1$ around the cycle,
omitting $i$. For $n=2$ this means $b_i=f_{i+1,0}$.

\begin{proposition}\label{prop:cyclederiv}
There are commuting $R$-linear derivations $\partial_\pm$ of
$\mathbf D_Q$ of root degrees $\pm\delta$ and total degree
$-1$. They kill the zero modes and are determined by
\[ \partial_- e_{i,1}=b_i,\qquad \partial_+=\omega\partial_-\omega. \]
Each $\partial_\pm$ preserves $\mathcal D_Q^\pm$ and sends
every $t_{i,r}$ into $\mathcal D_Q^\pm$. There is a homogeneous
element $W\in\mathcal D_Q^-$ of degree one and content $\delta$
such that
\begin{equation}\label{eq:cycleinner}
 p\partial_-=\ad W,\qquad p\partial_+=-\ad\omega(W).
\end{equation}
\end{proposition}
\begin{proof}
We choose $W$ to have constant shuffle image. This will let us
read off its commutators with $e_{i,0}$ and $e_{i,1}$ from
\eqref{eq:shufflecomm}. In content $\delta$ there is one
variable $x_i$ of each color. On a word, $x_i$ raises the index
of the letter of color $i$ by one. Let $u_i=x_i-x_{i+1}+\varepsilon_{a_i}$,
so $\sum_i u_i=\sigma$. For $S\subseteq I$ write
$F_S=\prod_{i\in S}u_i\prod_{i\notin S}(u_i-\hbar)$.
For every nonempty proper $S$ choose a word $W_S$ of negative
zero modes in which $i$ precedes $i+1$ exactly for $i\in S$.
Such an order exists because the edge directions so prescribed
are acyclic. This includes $n=2$, when the two edges prescribe
the same order on the two vertices.

The shuffle image of $W_S$ is $\kappa F_S$ with
$\kappa=(-1)^{\#\{i:a_i\in\Omega\}}$. Indeed, up to this sign
the factor for $a_i$ is $u_i$ in the forward order and
$u_i-\hbar$ in the reverse order. To obtain a constant, expand
\begin{align*}
 \sum_{S\subseteq I}(-1)^{|S|}(n-|S|)F_S
 &=\sum_i(u_i-\hbar)\prod_{j\ne i}\bigl((u_j-\hbar)-u_j\bigr)\\
 &=(\sigma-n\hbar)(-\hbar)^{n-1}.
\end{align*}
Only nonempty proper subsets correspond to words. The term
with $S=I$ already has coefficient zero. Multiplying by $\rho$
allows us to replace the remaining term $\sigma F_\varnothing$
by $\sum_i(u_i-\hbar)F_{\{i\}}$, since $\sum_i u_i=\sigma$.
Thus the element
\begin{equation}\label{eq:cycleW}
 W=\sum_i(u_i-\hbar)W_{\{i\}}
    +\rho\sum_{\varnothing\ne S\subsetneq I}(-1)^{|S|}(n-|S|)W_S
\end{equation}
has shuffle image $-\kappa p(-\hbar)^{n-1}$.

We claim that
\[ [W,e_{i,0}]=0,\qquad [W,e_{i,1}]=p b_i. \]
In \eqref{eq:shufflecomm} we first compute $[e_{i,r},W]$
over $R[\hbar^{-1}]$, taking $x_i=v$. Let $\kappa_i$ be the
corresponding sign for the path obtained by deleting $i$.
The denominator is the product of the factors for the two
incident edges when $i$ comes last, namely
$(\kappa/\kappa_i)(u_i-\hbar)u_{i-1}$. Its leading term is
$-(\kappa/\kappa_i)v^2$. Since $H_i(v)$ has constant term
one, the coefficient of $v^{-1}$ vanishes. The coefficient
of $v^{-2}$, including the factor $1/\hbar$, is
\[ \frac{-\kappa p(-\hbar)^{n-1}}{-\hbar\kappa/\kappa_i}=-p\kappa_i(-\hbar)^{n-2}. \]
The shuffle image of $b_i$ is $\kappa_i(-\hbar)^{n-2}$,
since each bracket along the path contributes
$(u_j-\hbar)-u_j=-\hbar$ apart from the edge sign. Shuffle
injectivity and reversal of the commutator prove the claim
after inverting $\hbar$. Freeness in Theorem~\ref{thm:fullHall}
gives the identities over $R$.

We also have $[W,f_{i,0}]=0$. Indeed, $W$ has weight zero
under $h_{i,0}$ since $A\delta=0$, and $\ad f_{i,0}$ acts
nilpotently on $W$. For the letters of other colors this
follows from the Serre relations. At color $i$ the only
indices in \eqref{eq:cycleW} are zero and one, and
$[f_{i,0},f_{i,1}]=\hbar f_{i,0}^2$ by \eqref{eq:hallquad}.
Thus $W$ is a highest weight vector of weight zero on which
the lowering operator is nilpotent. The $\mathfrak{sl}_2$
relations give $[W,f_{i,0}]=0$.

The zero modes and the $e_{i,1}$ generate $\mathbf D_Q$ over
$R$. Indeed, they give $h_{i,1}=[e_{i,1},f_{i,0}]$, and
$\ad t_{i,1}$ raises the index at $i$ with coefficient $\pm2$
by \eqref{eq:arrowcartan}. The commutator calculation on these
generators therefore gives $[W,\mathbf D_Q]\subseteq p\mathbf D_Q$.
By freeness, multiplication by $p$ is injective. Hence for
each $y\in\mathbf D_Q$ there is a unique $\partial_-(y)$ with
$p\partial_-(y)=[W,y]$. Cancelling $p$ in the identities for
$\ad W$ shows that $\partial_-$ is an $R$-linear derivation.
In particular it preserves $\mathfrak a\mathbf D_Q$ for every
ideal $\mathfrak a$ of $R$. This is why it descends to every
fiber, including those with $p=0$.

If $y\in\mathcal D_Q^-$ then $[W,y]\in\mathcal D_Q^-$,
and the same holds for $y=t_{i,r}$ by the logarithmic
commutator formula. Since $\mathcal D_Q^-$ is a direct summand
over $R$, its intersection with $p\mathbf D_Q$ is
$p\mathcal D_Q^-$. Thus $\partial_-(y)\in\mathcal D_Q^-$
in both cases.

Conjugating by $\omega$ gives $\partial_+$ and the minus sign
in \eqref{eq:cycleinner}, since $\omega$ reverses products.
The root degrees are clear from the content of $W$. Since
$W$ has total degree one and $p$ has degree two, both
derivations have degree $-1$. Their commutator has degree
$-2$, so it vanishes on the generating set of degrees zero
and one.
\end{proof}

To recover $W$ from a Cartan element, we first shift the
spectral parameter at each vertex so that all the cyclic
weights have the common value $\rho$. More precisely, take
$\lambda_1=0$ and $\lambda_{i+1}-\lambda_i=\varepsilon_{a_i}-\rho$.
Then $\lambda_{n+1}=\lambda_1$. For $r\ge0$ define
\[ T_r=\sum_i\sum_{s=0}^r\binom rs(-\lambda_i)^{r-s}t_{i,s},\qquad T(v)=\sum_{r\ge0}T_r\,v^r/r!. \]
With $S$ denoting the mode shift, we have
\begin{equation}\label{eq:cyclelog}
 [f_{j,k},T(v)]=e^{(S-\lambda_j)v}
 \frac{2\sinh(\hbar v/2)}{\hbar v}
 \left(2\cosh(\hbar v/2)-2\cosh((\hbar/2-\rho)v)\right)f_{j,k}.
\end{equation}
Indeed, the binomial formula gives
$T(v)=\sum_i e^{-\lambda_i v}\sum_{r\ge0}t_{i,r}v^r/r!$.
We now sum the logarithmic commutators from \eqref{eq:arrowcartan}
as in Proposition~\ref{prop:weightcenter}. In the parentheses
in \eqref{eq:cyclelog} the diagonal term contributes
$2\cosh(\hbar v/2)$. By the choice of the $\lambda_i$, the
two incoming arrows at $j$ contribute $-e^{(\hbar/2-\rho)v}$
and $-e^{-(\hbar/2-\rho)v}$. The factor
$2\sinh(\hbar v/2)/(\hbar v)$ lies in $R[[v]]$.

Comparing coefficients of $v^2$ in \eqref{eq:cyclelog} gives
$[f_{j,k},T_2]=2\rho(\hbar-\rho)f_{j,k}$. Since every word
in $W$ contains each color once, $[W,T_2]=2pW$. By
\eqref{eq:cycleinner} we can cancel $p$ over $R$ and obtain
\[ \partial_-T_2=2W,\qquad \partial_+T_2=2\omega(W). \]
In particular $W$ is independent of the choices in
\eqref{eq:cycleW}, since the values on the generators
determine $\partial_-$. When $p=0$, both $W$ and $\omega(W)$
are central by \eqref{eq:cycleinner}. The two hyperbolic
cosines in \eqref{eq:cyclelog} agree, so this formula and its
image under $\omega$ show that every $T_r$ is central as well.

\subsection{The full center on an exceptional cycle}\label{sec:exceptionalcenter}

For the deformed double current algebra of $\mathfrak{sl}_n$
with $n\ge4$, Guay and Yang \cite[Theorem~6.1]{GY} constructed
two infinite families of central elements at special parameters.
We now determine the center of the Yangian on an exceptional
cycle of any length $n\ge2$. Return to $\hbar=1$ and fix
complex weights with $p=0$. Write $D=D_\varepsilon$ and denote
its halves by $D^\pm$.

To determine which central elements these derivations
produce, we pass to the mode filtration. By
Theorem~\ref{thm:fullHall}, $\gr D=U(\s)$. Write
\[ P=\C[z^{\pm1},t],\qquad \mathfrak k=\mathfrak{sl}_n,\qquad L=\mathfrak k\otimes P,\qquad \mathfrak z=\Omega^1_{P/\C}/dP. \]
Here $z$ is the loop variable and $t$ records the mode degree.
The Lie algebra $\s$ is the universal central extension of $L$,
by \cite[Proposition~4.4 and Remark~4.5]{GRW} for $n\ge3$
and the proof of Proposition~\ref{prop:finitemulti} for $n=2$.
In Kassel's realization \cite{Kassel}, $\s=L\oplus\mathfrak z$
as vector spaces, with $\mathfrak z$ central and
\[ [x\otimes f,y\otimes g]=[x,y]\otimes fg+\operatorname{tr}(xy)\overline{g\,df}. \]
The bar denotes the class modulo exact forms. We will lift the
following basis of $\mathfrak z$ to the center of $D$.
\[ \bar Z_{0,0}=\overline{dz/z},\qquad \bar Z_{a,r}=\overline{z^at^r\,dz/z}\qquad(a\in\Z,\ r\ge1). \]
To see that these classes form a basis, consider bidegree
$(a,r)$. The differentials have basis $z^at^r\,dz/z$ and,
when $r>0$, $z^at^{r-1}\,dt$. The only relation in the
quotient is $d(z^at^r)=0$.

Choose $n$ as the affine vertex. In terms of the matrix
units $E_{ij}$, the images of the simple generators in $L$
are given in mode zero by
\[ e_{i,0}\mapsto E_{i,i+1},\quad f_{i,0}\mapsto E_{i+1,i}\quad(i<n),\qquad e_{n,0}\mapsto zE_{n1},\quad f_{n,0}\mapsto z^{-1}E_{1n}. \]
For mode $r$ multiply these images by $t^r$. Thus $\bar Z_{a,r}$
has root degree $a\delta$ and mode degree $r$. The mixed
brackets give $\sum_i h_{i,r}=\bar Z_{0,r}$, since
$\overline{z^{-1}d(zt^r)}=\overline{t^r\,dz/z}$. This is the
leading symbol of $T_r$. The classes $\bar Z_{a,r}$ with $\pm a>0$
form a basis of $\mathfrak z^\pm=\mathfrak z\cap\s^\pm$.

The derivations $\partial_\pm$ lower the mode filtration by
one on every fiber. To compute their associated graded maps,
take a word of mode degree $k$ over $R$. Its image has total
degree $k-1$. Every term of positive parameter degree thus
has mode degree at most $k-2$, so the map on symbols is the
specialization at zero of all the parameters. We claim that
these derivations of $U(\s)$ are induced by the lifts to $\s$ of
$X_\pm=z^{\pm1}\partial/\partial t$ on $P$. For a derivation
$X$ of $P$ the lift acts by $1\otimes X$ on $L$ and by
\[ \overline{f\,dg}\longmapsto\overline{X(f)\,dg+f\,dX(g)} \]
on $\mathfrak z$, as follows from the bracket formula.
The lift of $X_-$ kills the zero modes. It sends $e_{i,1}$
to $b_i$. Indeed, in the nested bracket for $b_i$ the matrix
units multiply in the indicated order, since every reverse
product is zero. The result is $z^{-1}$ times the image of
$e_{i,0}$ in $L$. No central term is possible in
root degree $\alpha_i-\delta$. Since the zero modes and
the $e_{i,1}$ generate, this proves the claim for $\partial_-$.
On $L$ the anti-involution acts
by transposition and $z\mapsto z^{-1}$. Thus conjugation gives
the lift of $X_+$. Such a lift is unique, since the difference
of two lifts is a central-valued derivation of the perfect
Lie algebra $\s$. In particular,
\begin{equation}\label{eq:cycleaction}
 (\gr\partial_\pm)\bar Z_{a,r}=r \bar Z_{a\pm1,r-1}\qquad(r\ge2).
\end{equation}
For $r=1$ the image is $\bar Z_{0,0}$ if $a=\mp1$ and zero
otherwise.

\begin{samepage}
\begin{theorem}\label{thm:cyclecenter}
On an exceptional cycle let
\[ Z_{0,r}=T_r\quad(r\ge0),\qquad Z_{\pm m,r}=\frac{r!}{(r+m)!}\partial_\pm^m T_{r+m}\quad(m,r\ge1). \]
Then $Z_{a,r}$ has root degree $a\delta$ and leading symbol
$\bar Z_{a,r}$. The center is the polynomial algebra
\[ Z(D)=\C[Z_{0,0},Z_{a,r}:a\in\Z,\ r\ge1],\qquad \gr Z(D)=Z(U(\s))=\operatorname{Sym}(\mathfrak z). \]
The centers of the two halves are
\[ Z(D^\pm)=Z(D)\cap D^\pm=\C[Z_{a,r}:\pm a>0,\ r\ge1]. \]
\end{theorem}
\end{samepage}
\begin{proof}
Each $T_r$ is central, and every derivation preserves the
center. By Proposition~\ref{prop:cyclederiv}, $Z_{\pm m,r}$
belongs to $D^\pm$ for $m\ge1$. Starting with the symbol
$\bar Z_{0,r+m}$ of $T_{r+m}$ and applying \eqref{eq:cycleaction}
$m$ times gives $(r+m)!\bar Z_{\pm m,r}/r!$. Hence the generators
have the stated symbols, which are algebraically independent
by PBW.

It remains to exclude further central elements. We compute
the three classical centers at once. Let $\mathfrak l$ be
$\s$, $\s^+$ or $\s^-$, and let $M$ be its image in $L$.
Filter $U(\mathfrak l)$ by the number of PBW factors outside
$\mathfrak l\cap\mathfrak z$. The degree $k$ part of the
associated graded algebra is
$\operatorname{Sym}(\mathfrak l\cap\mathfrak z)\otimes\operatorname{Sym}^k M$.
The adjoint action factors through $M$ and acts on the second
factor alone.

For $k>0$ we show that even $L^{\otimes k}$ has no nonzero
$M$-invariants. By the affine loop realization $M$ contains
$\mathfrak k\otimes z^{\epsilon j}$ for every $j>0$, with
$\epsilon=1$ for $\s$ and $\s^+$ and $\epsilon=-1$ for $\s^-$.
Write $L^{\otimes k}=\mathfrak k^{\otimes k}\otimes P^{\otimes k}$
and let $z_i$ be the loop variable in the $i$th copy of $P$.
If $v$ is invariant, then for $x\in\mathfrak k$ we have
\[ \sum_{i=1}^k z_i^{\epsilon j}\ad_i(x)v=0\qquad(1\le j\le k), \]
where $\ad_i$ acts on the $i$th factor. The coefficient matrix
is invertible over the fraction field of $P^{\otimes k}$ by
the Vandermonde formula. Hence every $\ad_i(x)$ kills $v$,
so $v=0$ since $\mathfrak k$ has zero center.

Symmetrization embeds $\operatorname{Sym}^k M$ in
$L^{\otimes k}$. Thus a nonzero central element of
$U(\mathfrak l)$ must have degree zero in this filtration.
The center is precisely
$\operatorname{Sym}(\mathfrak l\cap\mathfrak z)$. Returning
to the mode filtration, we can match the leading symbol of
any central element of $D$ or of either half by a polynomial
in the corresponding $Z_{a,r}$. Subtraction and induction on
the filtration degree prove generation.
\end{proof}

In particular $Z_{-1,1}=W$ and $Z_{1,1}=\omega(W)$.
If the chosen direction has $\sigma=0$, then
\eqref{eq:cycleW} reduces to $W=\sum_i(u_i-1)W_{\{i\}}$.
By the action on symbols in mode one,
$\partial_+W=\partial_-\omega(W)=T_0$, since there are no
terms of negative degree. Thus each derivation acts nontrivially
on the center and is outer on every exceptional cycle.
Both are inner at all other weights by \eqref{eq:cycleinner}.

\begin{corollary}\label{cor:weightedcycle}
For a finite loopless quiver the following are equivalent.
\begin{enumerate}
\item $\mathcal H$ is maximal commutative in $D_\varepsilon$.
\item $Z(D_\varepsilon)\subseteq\mathcal H$.
\item No connected component is an exceptional cycle.
\end{enumerate}
For a cycle with $\sigma\notin\{0,n\}$ we have
$Z(D_\varepsilon)=\C[T_0,T_1]$.
\end{corollary}
\begin{proof}
The first condition implies the second. By
Theorem~\ref{thm:cyclecenter} the second implies the third,
since $Z_{-1,1}$ on an exceptional component lies outside
$\mathcal H$. To see that the third implies the first,
consider an affine component. On a tree we can choose
$c_i$ successively from a fixed vertex so that conjugation by
$\operatorname{diag}(\exp(c_i z))$ removes every arrow exponent
in $B(z)$. Its determinant is then nonzero by the proof of
Lemma~\ref{lem:logshift}.
Every other affine component is a cycle. Let $M$ be the
weighted cyclic permutation matrix with
$M_{i,i+1}=\exp((1/2-\varepsilon_{a_i})v)$. Then
$B(v)=2\cosh(v/2)\operatorname{Id}-M-M^{-1}$, also for $n=2$.
Factoring this matrix as
$(e^{v/2}\operatorname{Id}-M)(\operatorname{Id}-e^{-v/2}M^{-1})$
gives
\[ \det B(v)=2\cosh(nv/2)-2\cosh((n/2-\sigma)v). \]
The coefficient of $v^2$ is $\sigma(n-\sigma)$, and the
determinant vanishes identically for $\sigma\in\{0,n\}$. This
proves the implication by Proposition~\ref{prop:weightcenter}.
For a cycle with $\sigma\ne0,n$ the determinant has order two.
Since $T_0,T_1$ are independent and central by
\eqref{eq:cyclelog}, they form a basis of $\ker\chi_\varepsilon$
and generate the center.
\end{proof}

\begin{corollary}\label{cor:cyclereduction}
On an exceptional cycle $D$ is free over $Z(D)$. For every
ideal $\mathfrak a\subseteq Z(D)$ the natural map
$Z(D)/\mathfrak a\to Z(D/\mathfrak a D)$ is an isomorphism.
\end{corollary}
\begin{proof}
Choose a homogeneous basis of $L$ and lift its ordered PBW
monomials to $D$. Their symbols form a free basis of $U(\s)$
over $\gr Z(D)$ by Theorem~\ref{thm:cyclecenter}. Thus the
lifts form a filtered free basis over $Z(D)$. Indeed, for
distinct lifts $u_i$ and nonzero central coefficients $a_i$,
independence of the symbols gives
$\deg(\sum_i a_i u_i)=\max_i(\deg a_i+\deg u_i)$.
Induction on degree gives spanning. Restricting the coefficients
to $\mathfrak a$ therefore gives, even for an inhomogeneous ideal,
\[ \gr(D/\mathfrak a D)=U(\s)/(\gr\mathfrak a)U(\s). \]
In the auxiliary filtration used in Theorem~\ref{thm:cyclecenter}
the only change is to replace $\operatorname{Sym}(\mathfrak z)$
by its quotient by $\gr\mathfrak a$. There are still no
invariants of positive auxiliary degree, so the center on the
right is precisely $\gr(Z(D)/\mathfrak a)$. Lifting leading
symbols proves the assertion.
\end{proof}

\begin{proposition}\label{prop:cyclelevi}
On an exceptional cycle, for every $J\subseteq I$ we have
\[ C_D(\Y_J)=Z(D)\operatorname{Sym}(\ker\chi_{\varepsilon,J}). \]
In particular $C_D(\mathcal H)=Z(D)\mathcal H$. For $J\ne I$
we have $Z(\Y_J)=\operatorname{Sym}(\ker\chi_{\varepsilon,J})$.
\end{proposition}
\begin{proof}
Let $\mathfrak h_0$ be the diagonal Cartan subalgebra of
$\mathfrak k$. First we show that the centralizer of
$\mathfrak h_0[t]$ in $U(\s)$ is generated by
$\mathfrak h_0[t]$ and $\mathfrak z$. Take the ordinary PBW
symbol of an element of this centralizer in
$\operatorname{Sym}(\s)$. Choose a positive integer $s$ larger
than all mode indices occurring in this polynomial. For
$H,H'\in\mathfrak h_0$
and a matrix unit $E_{ij}$ with $i\ne j$ we have
\begin{align*}
 [Ht^s,E_{ij}z^a t^r]&=(H_{ii}-H_{jj})E_{ij}z^a t^{s+r},\\
 [Ht^s,H'z^a t^r]&=-\frac{as}{s+r}\operatorname{tr}(HH')\bar Z_{a,s+r}.
\end{align*}
The variables on the right do not occur in the symbol.
Comparing their coefficients as $H$ varies shows that the
partial derivatives in every off-diagonal variable and in
every diagonal variable with $a\ne0$ vanish. Here we use the
nondegenerate trace pairing on $\mathfrak h_0$. The remaining
variables commute with $\mathfrak h_0[t]$, so induction on
PBW degree proves the claim.

The symbols of the Cartan generators span
$\mathfrak h_0[t]\oplus\bigoplus_{r\ge0}\C \bar Z_{0,r}$.
By Theorem~\ref{thm:cyclecenter}, induction on mode degree
now gives $C_D(\mathcal H)=Z(D)\mathcal H$.
This is a polynomial algebra over $\mathcal H$ in the
$Z_{a,r}$ with $a\ne0$. For fixed $j$ the modes $f_{j,s}$
remain linearly independent over $Z(D)\mathcal H$ on the
right, since their symbols have this property by PBW.
We may therefore apply the translation argument in
Theorem~\ref{thm:center} with the $Z_{a,r}$ for $a\ne0$ as
central coefficients. This proves the formula for $C_D(\Y_J)$.
For $J\ne I$ the triangular decomposition of $\Y_J$ uses
only contents supported on $J$ in each half. Every ordered
monomial involving a $Z_{a,r}$ with $a\ne0$ has full support
in at least one half. Intersecting with $\Y_J$ therefore gives
the stated center.
\end{proof}

Together with Proposition~\ref{prop:weightcenter}, these results
determine the center of $D_\varepsilon$ for every finite loopless
quiver by taking tensor products over the connected components.

\section{The Yangian double and its central extension}\label{sec:double}

Let $\Gamma$ be a finite simple graph and $Q$ an orientation
of $\Gamma$. At level zero we use the shift homomorphism to
compare the Yangian double with the Yangian. For arbitrary
charge we prove a triangular decomposition modulo each power
of $\hbar$.

\subsection{The double at level zero}\label{sec:levelzero}

In the relations of Section~\ref{sec:pair} let the indices
range over $\Z$, keeping the index of $h_{i,0}$ fixed in the
relation for its action. The $\hbar$-adic completion of the
resulting algebra is Wendlandt's \emph{Yangian double}
$DY_\hbar$ of the derived algebra \cite[Definition~3.3]{Wen}.
At $\hbar=0$ the relations define a Lie algebra $\mathfrak t$
\cite[Definition~3.5]{Wen}. Write $\mathfrak t^\pm_{d,k}$
for the span of Lie words of the indicated sign with content
$d$ and mode degree $k$. For the classical loop presentation,
Moody, Rao and Yokonuma \cite{MRY} proved that the kernel of
the map to the centrally extended loop algebra is supported
on imaginary roots and computed the multiplicities in affine
type. See also \cite[\S1.3]{Sch}.

Write $\widehat Y_\hbar=\prod_{k\ge0}Y_\hbar[k]$ for the degree
completion, with $\deg\hbar=1$. For $c\in\C^\times$ we use
Wendlandt's \emph{shift homomorphism}
$\Phi_c:DY_\hbar\to\widehat Y_\hbar$ \cite[Theorem~4.3]{Wen}.
It applies componentwise since generators from different
components commute. For $X_r=x^\pm_{i,r}$ or $h_{i,r}$ we have
\[ \Phi_c(X_r)=\sum_{j\ge0}\binom rj c^{r-j}X_j. \]

\begin{theorem}\label{thm:double}
For each $d\ne0$ and $k\in\Z$ we have
\[ \dim\mathfrak t^+_{d,k}=\dim\mathfrak t^-_{d,k}=A_{Q,d}(1). \]
The map $\Phi_c$ is injective for every $c\ne0$, and
$DY_\hbar$ is a flat deformation of $U(\mathfrak t)$.
\end{theorem}
\begin{proof}
Let $\phi_c:\mathfrak t\to\widehat{\s}=\prod_{k\ge0}\s[k]$
be the classical shift. The composite
$\s\to\mathfrak t\xrightarrow{\phi_c}\widehat{\s}$ is the
translation $\sigma_c$, with inverse $\sigma_{-c}$ on $\s$.
Thus we may regard $\s$ as a subalgebra of $\mathfrak t$.

For $m\in\Z$ let $\rho_m$ fix the Cartan generators and send
$x^\pm_{i,r}$ to $x^\pm_{i,r\pm m}$. This is an automorphism
of $\mathfrak t$ since the shifts cancel in mixed brackets
and preserve the relations in each half. A finite sum of
Lie words of one sign can be moved into $\s$ by raising all
indices sufficiently far. Each word of content $d$ has
$n=|d|$ letters, so we obtain increasing unions
\[ \mathfrak t^\pm_{d,k}=\bigcup_{m\ge0}\rho_{\mp m}\bigl(\s^\pm_{d,k+mn}\bigr), \]
where negative degrees in $\s$ are zero. By
Theorem~\ref{thm:char} and symmetry the dimensions in each
union stabilize at $A_{Q,d}(1)$.

The same shifts prove injectivity of $\phi_c$. On each
completed half $\widehat{\s}^\pm$ the substitution
$\tau_c(x^\pm_{i,r})=c x^\pm_{i,r}+x^\pm_{i,r+1}$ defines
a continuous endomorphism. It commutes with index shifts,
preserves the quadratic and Serre relations by multilinearity
and never lowers degree. The coefficients of
$\phi_c(x^\pm_{i,r})$ are those of $(c+u)^r$ in powers of $u$,
and $\tau_c$ multiplies this series by $c+u$. Thus
\[ \phi_c\rho_{\pm m}=\tau_c^m\phi_c\quad\text{on }\mathfrak t^\pm\qquad(m\ge0). \]
If $x\in\mathfrak t^\pm$ lies in the kernel, then for large $m$
we have $\rho_{\pm m}x\in\s\cap\ker\phi_c=\{0\}$, so $x=0$.

By Jacobi and the mixed relations, the two halves and the
Cartan generators span $\mathfrak t$. Their images are
separated by the root lattice grading. On the Cartan span,
injectivity follows from independence of the $h_{i,j}$ for
$j\ge0$, since a Laurent polynomial is determined by its
expansion at $c\ne0$.

Together with Theorem~\ref{thm:pbw}, this verifies Wendlandt's
criterion \cite[Theorem~6.2]{Wen}, which he applied in finite
and simply laced affine type. We recall how the argument
works for any number of components. Modulo $\hbar$ the shift
induces $U(\mathfrak t)\to\widehat{U(\s)}$, with the degree
completion on the right. Any finite set of independent elements
of $\mathfrak t$ has independent images under $\phi_c$ after
projection to $\s/\bigoplus_{j\ge N}\s[j]$ for all large $N$.
By PBW the corresponding ordered monomials remain independent
in the enveloping algebra of this quotient, hence also in its
degree completion. Thus $\Phi_c$ is injective modulo $\hbar$.
Since $\widehat Y_\hbar$ has no $\hbar$-torsion by
Theorem~\ref{thm:pbw}, we get $\ker\Phi_c=\hbar\ker\Phi_c$.
The double is $\hbar$-adically separated, so $\Phi_c$ is
injective and $DY_\hbar$ is torsion-free and flat over
$\C[[\hbar]]$.
\end{proof}

\subsection{The central extension}\label{sec:centraldouble}

Let $D$ be the \emph{centrally extended Yangian double} of
Guay, Regelskis and Wendlandt \cite[Definition~3.1]{GRW}
over $\C[\hbar]$, with central charge $C$. The level-zero
double of Section~\ref{sec:levelzero} is the $\hbar$-adic
completion of $D/CD$. We form $D_1=D/(\hbar-1)D$ before
completion.

At $\hbar=0$ we have $D/\hbar D=U(\widetilde{\mathfrak t})$
\cite[Definition~3.5 and Proposition~3.6]{GRW}. We obtain
$\widetilde{\mathfrak t}$ from $\mathfrak t$ by adjoining
$C$ and adding the central terms $2r c_{ij}C\delta_{r,-s}$
to $[h_{i,r},h_{j,s}]$ and $r\delta_{ij}C\delta_{r,-s}$ to
$[x_{i,r}^+,x_{j,s}^-]$, where $c_{ij}=A_{ij}/2$. Each mode has degree
equal to its index. With $\deg C=0$ and $\deg\hbar=1$ we get
a $\Z$-grading on $D$ and a filtration on $D_1$.

The following theorem answers the PBW question in
\cite[discussion after Proposition~3.7]{GRW}. For earlier
finite-type results, see \cite[Proposition~5.4]{EnrCurve}
for a related completed algebra and \cite[Theorem~2.2]{JKMY}
and \cite[\S3]{JYL} for the $R$-matrix approach in classical
types.

\begin{theorem}\label{thm:centraldouble}
The canonical map $U(\widetilde{\mathfrak t})\to\gr_{\Z}D_1$
is an isomorphism. The $\hbar$-adic completion of $D$ is a
flat deformation of $U(\widetilde{\mathfrak t})$. Both
statements hold at every fixed charge $C=\kappa\in\C$,
with classical algebra $U(\widetilde{\mathfrak t})/(C-\kappa)$.
\end{theorem}

The mode filtration has no lowest degree. We therefore order
words modulo each power of $\hbar$ and use homogeneity to
compare the specializations at zero and one.

We identify the signs $+,-$ with $1,-1$ in scalar expressions.
For $\epsilon,\eta\in\{+,-\}$ we use the currents
\begin{align*}
 X_i^\epsilon(u)&=\sum_{r\in\Z}x^\epsilon_{i,r}u^{-r-1},\\
 H_i^+(z)&=1+\hbar\sum_{r\ge0}h_{i,r}z^{-r-1},
 &H_i^-(z)&=1-\hbar\sum_{r<0}h_{i,r}z^{-r-1}.
\end{align*}
Write $E_i=X_i^+$, $F_i=X_i^-$ and
$\delta(u,v)=\sum_{r\in\Z}u^{-r-1}v^r$.
Set $a=\hbar C/2$, $a_+=a$, $a_-=0$ and
\[ R_{ij}(z)=\frac{z+\hbar c_{ij}}{z-\hbar c_{ij}},\qquad \Xi_{ij}(z)=\frac{R_{ij}(z+a)}{R_{ij}(z-a)}=\frac{z^2-(\hbar c_{ij}+a)^2}{z^2-(\hbar c_{ij}-a)^2}. \]
Cartan currents of the same sign commute. The exchanges
involving Cartan currents or root currents of opposite signs are
\begin{align*}
 H_i^+(z)H_j^-(w)&=\Xi_{ij}(z-w)H_j^-(w)H_i^+(z),\\
 H_i^\eta(z)X_j^\epsilon(u)
 &=R_{ij}(z-u+\epsilon a_\eta)^\epsilon
     X_j^\epsilon(u)H_i^\eta(z),\\
 [E_i(u),F_j(v)]
 &=\frac{\delta_{ij}}{\hbar}
   \bigl(\delta(u,v+2a)H_i^+(v+a)-\delta(u,v)H_i^-(v)\bigr).
\end{align*}
As in \cite[Definition~3.1 and Remark~3.2]{GRW}, we divide
the difference of the two sides of the first relation by
$\hbar^2$ and of the second by $\hbar$ before imposing them.
These divisions are exact in the free algebra since
$H_i^\eta-1$ and $R_{ij}-1$ are divisible by $\hbar$, and
$\Xi_{ij}-1$ by $\hbar^2$. The numerator of the mixed
commutator is also divisible by $\hbar$.

After division we work modulo $\hbar^N$ for $N\ge1$. In the
first exchange and in the second with $\eta=+$ we expand in
$z^{-1}$. For $\eta=-$ in the second exchange we expand in
$u^{-1}$. For $b$ a multiple of $\hbar$ the two expansions
of $(z-u-b)^{-1}$ are
\[ \sum_{k\ge0}(u+b)^k z^{-k-1},\qquad -\sum_{k\ge0}(z-b)^k u^{-k-1}, \]
respectively. In the first expansion the exponent of $z^{-1}$
bounds $k$. In the second, $k$ is bounded by the exponent of
$z$ plus the degree in $\hbar$. The bounds persist in products
at the same Cartan variable. Thus the first two exchanges are
equivalent to the divided polynomial relations of \cite{GRW}.
In $\delta(u,v+2a)$ we expand in $a$. Each coefficient in $u$
is then a Laurent polynomial in $v$ modulo $\hbar^N$.
Substitution on the support of this delta function follows
from $(u-v-2a)\delta(u,v+2a)=0$,
since $v+2a$ is invertible in $\C[C,v^{\pm1},\hbar]/(\hbar^N)$.

For letters $X=X_i^\epsilon(x)$ and $Y=X_j^\epsilon(y)$ write
\[ P_\epsilon(X,Y)=(x-y)[X,Y]-\epsilon\hbar c_{ij}\{X,Y\}. \]
The internal relations for each sign are $P_\epsilon(X,Y)=0$,
commutation for distinct nonadjacent colors and the Serre
relation \eqref{eq:Serre}, all with arbitrary integer indices.

Let $D^\pm$ be the abstract halves over $\C[\hbar,C]$ defined
by the internal relations. Fix a total order on the Cartan
modes with the negative indices before the nonnegative ones.
Let $L$ be the free $\C[\hbar,C]$-module on ordered Cartan
monomials and set $M=D^-\otimes L\otimes D^+$, with tensor
products over $\C[\hbar,C]$.

\begin{lemma}\label{lem:doubletri}
For every $N\ge1$ multiplication induces an isomorphism of
$\C[\hbar,C]$-modules $M/\hbar^N M\to D/\hbar^N D$.
\end{lemma}
\begin{proof}
First omit the internal relations. We place the negative root
modes first, then the Cartan modes in the chosen order and
finally the positive root modes. Counting the Cartan modes of
negative and nonnegative index as two separate classes gives
four classes of letters. Compare words
lexicographically by length, the number of inversions between
classes and the number of inversions within the Cartan classes.
Every reduction decreases this triple. Indeed, whenever a
Cartan index changes, the word shortens or an inversion between
classes disappears.

We check overlaps by induction on this triple. For full
currents we compare the two reductions as formal series in
$\hbar$ with coefficients in the free $\C[C]$-module on
ordered words. To recover the individual modes, subtract
the terms in which a Cartan current contributes its identity
summand. These shorter words reduce uniquely by induction.
In particular, at $z^0$ in $H_i^-(z)$ we subtract $1$ from
$1-\hbar h_{i,-1}$. We can now cancel one factor of $\hbar$
per Cartan letter in the free module before truncating.

Overlaps with two or three Cartan currents resolve because the
scalar exchange factors commute. In $E_j(u)H_i^\eta(z)F_k(v)$
the terms containing both root letters agree for the same reason.
Only $j=k$ contributes a commutator. With $H=H_i^\eta(z)$ and
$W=[E_j(u),F_j(v)]$, we must check
\[ HW=\frac{R_{ij}(z-u+a_\eta)}{R_{ij}(z-v-a_\eta)}WH. \]
At $u=v+2a$ the ratio is one for $\eta=+$ and
$\Xi_{ji}(v+a-z)^{-1}$ for $\eta=-$, precisely the exchanges with
$H_j^+(v+a)$. At $u=v$ it is $\Xi_{ij}(z-v)$ and one,
respectively, as required for $H_j^-(v)$. Both substitutions
are valid since at fixed powers of $z$ and $\hbar$ the scalar
factor is a Laurent polynomial in $u,v$. The diamond lemma
therefore gives the decomposition with the two free halves.

It suffices to check the internal relations on the negative
side. With $C$ still indeterminate, the algebra with free
halves has a $\C[\hbar]$-linear anti-involution fixing the
Cartan modes, interchanging $E_i$ and $F_i$ and sending
$C$ to $-C$. Negating $C$ inverts $\Xi_{ij}$ and changes the
sign of $a_\eta$, as required for the reversed exchanges.
For the mixed commutator we use
\[ \delta(u,v-2a)H_i^+(v-a)=\delta(v,u+2a)H_i^+(u+a). \]
Here $\delta$ is symmetric and invariant under simultaneous
translation, since $(\partial_u+\partial_v)\delta(u,v)=0$.
The unshifted term is symmetric as well. Reversal interchanges
the internal ideals of the two signs.

Moving a Cartan current to the right through a negative relation
preserves its ideal. Every ordering of the labeled letters
acquires the same product of scalar factors. For one Cartan
mode subtract the identity term of the current and use that
the product is one modulo $\hbar$.

Taking the coefficient of $u^{-r-1}$ in the mixed commutator
gives, for $r\in\Z$,
\[ [x^+_{i,r},F_j(x)]=\frac{\delta_{ij}}{\hbar}\bigl((x+2a)^r H_j^+(x+a)-x^r H_j^-(x)\bigr). \]
In a negative word we replace each matching letter in turn
by this expression. Moving either Cartan current to the right
through $F_k(y)$ contributes $R_{jk}(x-y)^{-1}$, expanded in
$x^{-1}$ or $y^{-1}$, respectively. Indeed, for $H_j^+(x+a)$
the shift $a$ cancels. We may therefore use the same rational
identities for both terms.

In $P_-(X,Y)$ replacement of the first letter gives zero by
$(t+\hbar c_{ij})R_{ij}(t)^{-1}=t-\hbar c_{ij}$, and similarly
for the second. Distinct nonadjacent colors have exchange
factor one. For the Serre relation write $X=F_i(x)$, $Y=F_i(y)$
and $Z=F_j(z)$ with $i\sim j$. In $[X,[Y,Z]]+[Y,[X,Z]]$
replace $Z$ or $X$ by the corresponding Cartan current and
move that current to the right. The factors on its left are,
respectively,
\[ \frac{\hbar P_-(X,Y)}{(z-x-\hbar/2)(z-y-\hbar/2)},\qquad \frac{-2\hbar P_-(Y,Z)}{(x-y+\hbar)(x-z-\hbar/2)}. \]
These are the two identities in the proof of
Proposition~\ref{prop:tri} with $\hbar$ restored. For example,
in the first one the coefficient of $XY$ is $1-2r_y+r_xr_y$
with $r_b=R_{ji}(z-b)^{-1}$. Interchanging $X,Y$ handles the
remaining replacement.

Both numerators supply the factor of $\hbar$ needed for
division. For a replacement at $x$, the exponents of $x$
in $(x+2a)^r H_i^+(x+a)$ are at most $r$, and those in
$x^r H_i^-(x)$ are at least $r$. By the expansion bounds
above, only finitely many terms of the denominators contribute
at fixed powers of $x$ and $\hbar$. Hence every coefficient
belongs to the ideal of negative quadratic relations.
Together with the Cartan exchanges, this proves that ordering
preserves the negative ideal. The anti-involution gives the
same assertion for the positive ideal, so we can pass to
both quotients as in Proposition~\ref{prop:tri}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:centraldouble}]
Each $D^\pm$ is the direct limit of copies of the corresponding
nonnegative half over $\C[\hbar,C]$ under the map raising each
generator index by one. Indeed, any finite set of words and
defining relations has a common lower bound on its indices.
Each nonnegative half is free by the Rees argument of
Theorem~\ref{thm:pbw}. Thus $M$ is flat over $\C[\hbar,C]$.

For $r,N\ge1$, Lemma~\ref{lem:doubletri} and flatness of $M$
give
\begin{equation}\label{eq:doubletorsion}
 \ker\bigl(\hbar^r:D/\hbar^{r+N}D\to D/\hbar^{r+N}D\bigr)
 =\hbar^ND/\hbar^{r+N}D.
\end{equation}
Taking $r=1$ shows that an element of the $\hbar$-adic
completion $\widehat D$ killed by $\hbar$ vanishes modulo
$\hbar^N$ for every $N$. Hence $\widehat D$ is torsion-free
and flat over $\C[[\hbar]]$. Moreover,
$\widehat D/\hbar\widehat D=D/\hbar D=U(\widetilde{\mathfrak t})$.
Indeed, by successive lifting, an element with zero first
coordinate has an expansion $\sum_{j\ge1}\hbar^j d_j$ with
$d_j\in D$, so is divisible by $\hbar$ in $\widehat D$.

It remains to prove injectivity of $D/\hbar D\to\gr_{\Z}D_1$.
Suppose the image of a homogeneous $x\in D$ of degree $k$
lies in $F_{k-1}D_1$. Choose a representative of this image
in degrees at most $k-1$. Multiplying its terms by suitable
powers of $\hbar$ gives a homogeneous $y$ of degree $k-1$ with
$w=x-\hbar y\in(\hbar-1)D$.

Write $w=(1-\hbar)\sum_j z_j$ with $z_j$ homogeneous of
degree $j$. Comparing degrees gives $z_j=0$ for $j<k$ and
$z_{k+i}=\hbar^i w$ for $i\ge0$. Since the sum is finite,
$\hbar^r w=0$ for some $r\ge1$. Taking $N=1$ in
\eqref{eq:doubletorsion} gives $w\in\hbar D$, and hence
$x\in\hbar D$.

For a fixed charge we first specialize Lemma~\ref{lem:doubletri}
at $C=\kappa$. The module $M/(C-\kappa)M$ remains flat over
$\C[\hbar]$ by base change, so the same proof applies.
\end{proof}

For indeterminate $C$ and $\hbar$ the Yangian embeds in the
double by projection to level zero and \cite[Corollary~4.4]{Wen}.
The PBW theorem gives injectivity at every charge.

\begin{corollary}\label{cor:doubleembedding}
The homomorphisms $Y_\hbar\to D$ and $Y_1\to D_1$ of
\cite[Proposition~3.8]{GRW} are injective and remain so
after specializing $C$ to any scalar.
\end{corollary}
\begin{proof}
The map in \cite[(3.33)]{GRW} translates the spectral variables
and preserves the Cartan modes. At $\hbar=1$ it is filtered.
By Theorems~\ref{thm:pbw} and~\ref{thm:centraldouble} the
associated graded map is induced by the homomorphism
$\s\to\widetilde{\mathfrak t}$ on nonnegative modes. Its
composite with the projection to $\mathfrak t$ is injective
by the proof of Theorem~\ref{thm:double}. Since $C$ projects
to zero and is nonzero by Lemma~\ref{lem:doubletri} with $N=1$,
we can extend a basis of $\s$ to one of $\widetilde{\mathfrak t}$
with $C$ ordered last. PBW gives injectivity even after fixing
$C$. This proves the assertion at $\hbar=1$.

The map over $\C[\hbar]$ is graded. By Theorem~\ref{thm:pbw},
evaluation at $\hbar=1$ is injective on each homogeneous
component of $Y_\hbar$, so the first assertion follows as well.
\end{proof}

\appendix
\section{Stabilization of absolutely cuspidal polynomials}\label{sec:stability}

Hennecart observed that for a loopless quiver the first
coefficients of the cuspidal and absolutely cuspidal polynomials
stabilize as arrow multiplicities grow \cite[\S3.6]{Hen}.
We give explicit bounds, allowing both arrows and loops to
vary. Recall the shifts $\nu_Q(d)$ and $\omega_Q(d)$ from
Section~\ref{sec:residue}.

\begin{proposition}\label{prop:cuslimit}
Fix a nonzero dimension vector $d$, the set of vertices with
loops and an integer $h\ge1$. Let $r_i=d_i$ at a real vertex
and $r_i=0$ at an imaginary vertex. The coefficients of
$q^{-\nu_Q(d)}C^{\rm abs}_{Q,d}(q)$ through degree $h$ are
unchanged under either of the following operations.
\begin{enumerate}
\item Increase $m_{ij}$ once $m_{ij}\ge h+\max(1,r_i,r_j)$.
It suffices to have $m_{ij}\ge h+\max(1,r_i,r_j)-1$ if the
support of $d$ has at least three vertices or if both
$d_i,d_j\ge2$.
\item Increase $g_i$ at an imaginary vertex once $2(g_i-1)\ge h$.
It suffices to have $2(g_i-1)\ge h-1$ if the support of $d$
has at least two vertices. For $h=1$ any $g_i\ge1$ suffices.
\end{enumerate}
\end{proposition}
\begin{proof}
Fix a tuple $\lambda$ with $n=n_\lambda$ labels. The difference
\[ e_\lambda=\beta_\lambda-\nu_Q(d)=\sum_{i:\,g_i d_i>0}\bigl(\ell(\lambda_i)-1\bigr) \]
is independent of the multiplicities. By Corollary~\ref{cor:cusmono}
the original space of fractions embeds in the enlarged space
$\mathcal I_\lambda$. To prove equality through normalized
degree $h$, we need only verify the original pole bounds on
the larger space. Let $R$ be a nonzero homogeneous fraction
there, of degree $k\le h+\nu_Q(d)$ in \eqref{eq:graphdegree}.
Its ordinary degree is $1-n-l$, where $l=k-\beta_\lambda$
satisfies $0\le l\le h-e_\lambda$.

We first bound the pole order when $s\ge2$ labels coalesce.
Replace their variables by $X+t z_p$, with independent $z_p$,
and write $t^{-b}H$ for the leading term at $t=0$. Over the
field of rational functions in the $z_p$, the coefficient $H$
is homogeneous of degree $1-n-l+b$ in the remaining $n-s+1$
variables, including $X$. It is translation invariant, has
poles only on pair diagonals and is $O(u^{-2})$ at every
nontrivial cut. Indeed, translating $X$ moves all $s$ labels
together. Each crossing difference divided by $u$ is a unit
at $(t,u^{-1})=(0,0)$, so the two expansions commute.
For $s<n$ the degree bound in Section~\ref{sec:cuts} gives
$1-n-l+b\le -(n-s+1)$. For $s=n$ the coefficient $H$ is
constant in $X$. Hence
\[
 b\le
 \begin{cases}
 s-2+l&\text{if }s<n,\\
 s-1+l&\text{if }s=n.
 \end{cases}
\]

For two imaginary colors the pairwise pole order is therefore
at most $1+h$. For a real color $i$ we must bound the pole
after setting $a$ of its variables equal, against a label of
type $(j,c)$. Since variables of color $i$ have no mutual
poles, we may set the corresponding $a$ parameters $z_p$
equal to one another and distinct from the last parameter.
With $s=a+1$ we get $b\le a+h\le m_{ij}\min(a,c)$ under
the first bound in (1).

Both estimates improve by one when $s<n$. This always holds
if the support has at least three vertices. Suppose $s=n$ and
both $d_i,d_j\ge2$. If $i$ is real, then $a=d_i$ and $c=d_j$.
Even at the reduced bound,
$m_{ij}\min(a,c)\ge2(h+a-1)\ge h+a$. For two imaginary colors
both parts have size at least two, so the allowed pole order
is at least $2h\ge h+1$.

Finally, increasing $g_i$ changes only the pole bounds between
two labels at $i$. Such a pair forces $e_\lambda\ge1$, so
$b\le1+l\le h$. If another vertex occurs, the pair is proper
and $b\le h-1$. For $h=1$ a pair would force $l=0$, whereas
$\mathcal I_\lambda$ requires $l\ge1$ for $n>1$.
\end{proof}

We give families in which the bounds are sharp. First take
two real vertices with $d=(r,1)$. Every fraction is a Laurent
polynomial in the $x_a-y$. Translating $x_a$ alone forces the
exponent of $x_a-y$ to be at most $-2$ in each monomial.
Thus all normalized coefficients below degree $r$ vanish,
regardless of the multiplicity. For $h\ge r$ take $m_{12}=r+h$.
The fraction
\[ \left(\prod_{a=1}^r(x_a-y)^{-2}\right)\sum_{a=1}^r(x_a-y)^{r-h} \]
has normalized degree $h$. Each term decays at
least quadratically across every cut, and its total pole order
is $r+h$, so the wheel conditions hold. Setting all $x_a=X$
gives $r(X-y)^{-r-h}$, which rules out multiplicity $r+h-1$.

For the reduced edge bound let $r,h\ge2$. Join a real vertex
of dimension $r$ to two real vertices of dimension one by
$m=r+h-1$ and $r$ edges, respectively. Consider
\[ \frac{(y-z)^{r-2}}{\prod_{a=1}^r (x_a-y)(x_a-z)}\sum_{a=1}^r(x_a-y)^{1-h}. \]
This has normalized degree $h$. A cut separating $y,z$ crosses
all $r$ paths through the $x_a$, so the fraction decays at least
quadratically. Every other proper cut crosses both edges of
some path. The total pole orders against $y,z$ are at most
$m,r$, and the order at $X=y$ after setting all $x_a=X$ is
exactly $m$. For dimensions $(r,2)$ give $y,z$ the same color,
take multiplicity $m$ and symmetrize in $y,z$. At $y=z$ the
pole against any $x_a$ has order at most $h+1\le m$.
The exchanged term has order $r<m$ at $X=y$, so the pole of
order $m$ survives.

For a single vertex with $g\ge1$ loops, take $d=3$ and the
partition $(2,1)$. For $h\ge2$ the fraction $(x-y)^{-h}$ has
normalized degree $h$ and belongs to $\mathcal I_\lambda$
exactly when $2(g-1)\ge h$. To see the improvement for larger
support, add a real vertex of dimension one with variable $z$
and join it to the first by two edges. For $h\ge3$ use
$(x-y)^{1-h}(y-z)^{-2}$, and for $h=2$ use
$1/((x-y)(x-z)(y-z))$. Each has normalized degree $h$ and
satisfies all the conditions exactly when $2(g-1)\ge h-1$.

\begin{corollary}
Fix a nonzero dimension vector $d$. Let any subset of the
arrow multiplicities, including loop multiplicities, tend
independently to infinity and keep the others fixed. Then
$q^{-\nu_Q(d)}C^{\rm abs}_{Q,d}(q)$ converges coefficientwise
to the expansion of a rational function whose finite poles
are roots of unity. The same holds with $C^{\rm abs}_{Q,d}$
replaced by the \emph{cuspidal polynomial} $C_{Q,d}$, whose
value at $q$ is the dimension of the space of cuspidal functions
of degree $d$ in the Hall algebra over $\F_q$ \cite[\S4]{BS}.
\end{corollary}
\begin{proof}
The set of imaginary vertices is eventually fixed, so convergence
for $C^{\rm abs}_{Q,d}$ follows from Proposition~\ref{prop:cuslimit}.
To prove rationality we replace $\nu_Q$ by the additive shift
$\omega_Q$. The difference is eventually constant for each
content. By \cite[Theorem~7.1]{FeiLow} the series
$q^{-\omega_Q(d)}A_{Q,d}(q)$ has a rational limit with the
stated pole property.

We argue by induction on $|d|$. By Theorem~\ref{thm:cuspidal},
the difference between the normalized Kac and absolutely
cuspidal polynomials is the graded dimension of the span of
brackets of length at least two, with the same shift.
For such a bracket, list each distinct simple generator by
its content $e$ and its number of occurrences. There are
finitely many such lists up to permutation and $|e|<|d|$ for
each entry. For any realization of a fixed list, the relations
among brackets of that multidegree eventually have constant
rank. Indeed, the presentation is homogeneous in each generator.
Orthogonality of two given contents is eventually constant,
and each Serre exponent either stabilizes or exceeds $|d|$.

We sum over choices of distinct generators of each content $e$
by inclusion and exclusion. If several choices of content $e$
coincide and have combined multiplicity $j$, summing over the
common generator gives the factor
$q^{-j\omega_Q(e)}C^{\rm abs}_{Q,e}(q^j)$. We divide by the
factorial of the multiplicity of each repeated pair in the
list. This expresses the contribution of all brackets as a
rational linear combination of products of these factors.
By induction each factor has a rational limit with poles only
at roots of unity. Subtracting proves the assertion.

If a varying arrow has both ends in the support of $d$, then
$(d,d)$ is eventually negative and $C_{Q,d}=C^{\rm abs}_{Q,d}$
by \cite[\S4]{BS}. Otherwise the quiver on the support is fixed.
\end{proof}

\vspace{.5cm}
\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT pro 6.0 and Astra 6.2 to explore arguments, check proofs and references, and edit the manuscript. 
The author takes responsibility for its content.

\end{document}